\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=2.5cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{braket}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}

\numberwithin{equation}{section}

\newtheorem{mainthm}{Theorem}

\crefname{mainthm}{Theorem}{Theorems}
\Crefname{mainthm}{Theorem}{Theorems}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\rmid}{\mathrm{id}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\polylog}{\operatorname{polylog}}
\newcommand{\diag}{\operatorname{diag}}

\newcommand{\E}{\mathbb{E}}
\newcommand{\CC}{\mathbb{C}}

\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\FF}{\mathbb{F}}
\newcommand{\1}{\mathbf{1}}
\newcommand{\cV}{\mathcal{V}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cQ}{\mathcal{Q}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\cF}{\mathcal{F}}

\newcommand{\cA}{\mathcal{A}}
\newcommand{\cT}{\mathcal{T}}

\title{\textbf{Constant-Round Classical and Quantum Refereed Games Equal PSPACE}}
\author{Shuaifan Cao\thanks{All authors: (1) State Key Laboratory of Surface Physics, Institute of Nanoelectronics and Quantum Computing, and Department of Physics, Fudan University, Shanghai 200433, China; (2) Shanghai Buchou Quantum Technology Co., Ltd.} \and Xinyang Yu \and Xiaopeng Li\thanks{Corresponding author; Email: xiaopeng\_li@fudan.edu.cn}}
\date{January 2027}

\begin{document}
\maketitle

\begin{abstract}
Whether repeated two-sided adaptive feedback pushes constant-round classical or quantum refereed games beyond $\mathrm{PSPACE}$ has remained open since the single-round and serial two-block characterizations of Feige--Kilian and Gutoski--Wu. We resolve this problem by introducing \emph{Resolvent Causal Matrix Multiplicative Weights}, an operator-theoretic framework that normalizes every unilateral deviation into a single opponent-conditioned causal Choi coordinate system and propagates positive certificates through the operator resolvent semigroup $f_s(G)=G(I+sG)^{-1}$ ($f_s\circ f_a=f_{s+a}$), Petz marginal repair, and Sylvester second-order updates. Under uniform effective gate-entry computability (with fixed finite fixed-dimensional unitary gates for growing polynomial-time constructible $1\le r(n)\le n^{O(1)}$), we establish $\mathrm{QRG}(k)=\mathrm{RG}(k)=\mathrm{PSPACE}$ and the matching promise equalities for every fixed $k\ge 2$, exact-feasibility dyadic strategy search in $\mathrm{FPSPACE}$, logspace-uniform $\mathrm{NC}/\mathrm{FNC}$ algorithms for dense tables, coherent-question smooth dyadic spectral decomposition up to $r=O(\log n/\log\log n)$ rounds with polylogarithmic answers, and the round-by-round identity $\mathrm{RG}_{\mathrm{rd}}(r)=\mathrm{QRG}_{\mathrm{rd}}(r)=\mathrm{ATISP}(n^{O(r)},n^{O(1)})$. Extending the engine via double-resolvent weight switching classifies closed bipartite indefinite-causal-order process-matrix and Quantum Switch games as $\mathrm{PromisePSPACE}$-complete for constant $\min(k,l)$ and polynomial $\max(k,l)$. Finally, we generalize the recursion to finite-dimensional $C^*$-subalgebra conditional-expectation towers, determine sharp repair constants ($1/2$ versus $1$), prove partial-trace rigidity ($C_*(M)=1\iff M\cong\Tr_F$ among linearly surjective CPTP maps), classify fixed-slot comb-norm synthesis, two-step adaptive non-Markovian storage, and Blackwell--Le Cam deficiency, derive exact Weyl-jamming and phase-metrology laws, and establish matching geometric and local-compression obstructions.
\end{abstract}

\section{Introduction and Main Results}\label{sec:intro}

In a two-player zero-sum refereed game, a polynomial-time referee interacts with two competing, computationally unbounded provers---Yes, who maximizes the acceptance probability, and No, who minimizes it---each endowed with unrestricted private memory and no shared randomness or entanglement with the other player or the referee. Two endpoints of this interactive landscape have been settled for nearly three decades. On the short-interaction side, Feige and Kilian~\cite{FeigeKilian1997} established that one classical round of private questions and answers characterizes $\mathrm{PSPACE}$, while Jain and Watrous~\cite{JainWatrous2009} and Gutoski and Wu~\cite{GutoskiWu2013} placed one-turn submission games and serial two-block quantum interactions (in which the referee finishes speaking with one prover before engaging the other) inside $\mathrm{PSPACE}$. On the long-interaction side, allowing polynomially many rounds elevates both classical and quantum refereed games to $\mathrm{EXP}$~\cite{FeigeKilian1997,GutoskiWatrous2005,GutoskiWatrous2007}.

Between these endpoints lay a longstanding open problem: does permitting \emph{repeated two-sided adaptive feedback} within a constant number of messages---already at three one-way turns, where both initial submissions influence both subsequent private questions---push classical or quantum refereed games beyond $\mathrm{PSPACE}$? Standard linear and semidefinite programming formulations over multi-round strategy polytopes or quantum combs~\cite{GutoskiWatrous2007,Chiribella2009} yield only exponential-time algorithms, because a succinct polynomial-time referee encodes matrices of exponential order. Unlike single-prover quantum interactive proofs, where parallel matrix optimization and midpoint parallelization yield $\mathrm{QIP}=\mathrm{QIP}(3)=\mathrm{PSPACE}$~\cite{KitaevWatrous2000,JJUW2011}, competing provers break both global symmetry and midpoint reversal.

Two coupled mathematical obstructions explain why standard parallel matrix multiplicative weights~\cite{AroraKale2016,JainWatrous2009,JJUW2011,GutoskiWu2013} stall once repeated feedback enters. The first is \emph{deviation-induced history drift}: when later questions depend on both earlier answers, a player who alters a round-one move reshapes the entire distribution and quantum marginal of subsequent questions. Error certificates evaluated only under the currently played history fail to control unilateral deviations that redirect probability mass onto previously low-weight branches. The second is \emph{boundary slope blow-up}: near a singular partial-trace marginal, the optimal continuation value can exhibit square-root cusps, forcing any linear supporting hyperplane with additive error $\alpha$ to carry operator norm $\Omega(1/\alpha)$. Passing such slopes naively upward through a nested recursion squares the width at every layer, destroying polynomial-space and polylogarithmic-depth bounds.

We resolve this problem and develop a unified operator-theoretic framework---termed \emph{Resolvent Causal Matrix Multiplicative Weights} (Resolvent Causal MMW)---built on three mechanisms that interact cleanly across classical games, quantum combs, indefinite causal order, and finite-dimensional $C^*$-algebras:
\begin{enumerate}
    \item \emph{Opponent-conditioned causal Choi coordinates.} Fixing the opposing player's strategy prefix through the \emph{preceding} round $i-1$ determines a positive weight operator $S_i=R_i\otimes I_{A_i}$ before either player chooses its round-$i$ reply. Conjugating by $S_i^{1/2}$ maps \emph{every} legal comparison strategy $P'_i$---including unilateral deviations that abandon the current prefix at round one---into a normalized density operator $Z_i(P')=S_i^{1/2}P'_i S_i^{1/2}$ whose partial-trace marginal obeys a fixed trace-preserving channel $\Psi_i$ applied to $Z_{i-1}(P')$.
    \item \emph{Operator resolvent semigroup and Sylvester quadratic repair.} Rather than propagating raw linear slopes, we certify positive operators $G\succeq 0$ simultaneously for all parameters $s\ge 0$ via the normalized and weighted operator resolvents
    \begin{equation}\label{eq:intro-resolvent}
        f_s(G)=G(I+sG)^{-1}, \qquad
        F_s(G;S)=S^{1/2} f_s\bigl(S^{-1/2}GS^{-1/2}\bigr) S^{1/2} \quad (S\succ 0).
    \end{equation}
    For $a>0$, the uniform ceiling $f_a(G)\preceq I/a$ tames local updates, while Petz marginal repair bounds the discrepancy between trial and feasible marginals in the variational formula for $f_a$. The exact semigroup law $f_s\circ f_a = f_{s+a}$ and operator Jensen inequality for unital completely positive pullbacks allow marginal-repair costs at every level to telescope back to the originally bounded leaf payoff $0\preceq g_r\preceq 2I$. Coupling this semigroup with a Sylvester-equation multiplier reduces the per-layer iteration count from quartic to quadratic $O(\ell_i(r/\varepsilon)^2)$, yields depth-independent $4/\alpha$ full-subtree supergradients, and keeps additive errors linear in the number of layers.
    \item \emph{Spectral windowing and double-resolvent weight switching.} When quantum question registers are exponentially large coherent states, naive prior-centered updates fail because deviations can carry relative entropy logarithmic in the question dimension; we overcome this via a smooth dyadic spectral partition of unity and an asymmetric completion of the square controlling distant-band coherences, decoupling per-layer iteration counts from question dimensions. When the interaction itself lacks definite causal order---as in closed bipartite process-matrix and Quantum Switch games~\cite{OCB2012,Chiribella2013Switch}---no common weight $S_i(Q_{i-1})$ exists independent of the opponent's later actions; we overcome this by transferring positive certificates across distinct weights via two nested resolvents and a positive drift operator whose norm is completely independent of the prefix spectral floor $\lambda_{\min}(P_{i-1})^{-1}$.
\end{enumerate}

The same causal repair inequality extends abstractly to towers of trace-preserving Umegaki conditional expectations~\cite{Umegaki1954,Takesaki1972} on finite-dimensional $C^*$-subalgebras, revealing a sharp operator-algebraic rigidity theorem: among all completely positive trace-preserving (CPTP) maps linearly surjective onto a full matrix algebra, unit-constant universal resolvent repair holds if and only if the channel is unitarily equivalent to a partial trace.

\subsection{Main theorems}

Throughout the paper, succinct referees are polynomial-time uniform circuits of polynomial size, workspace, and total communication; players start independently with unrestricted private memory. Succinct quantum upper bounds assume gate entries are uniformly computable to $p$ binary places in space $\poly(n+p)$ (with a fixed finite set of fixed-dimensional unitary gates for growing round budgets $r(n)$). All logarithms $\log$ are base~$2$, while $\ln$ denotes the natural logarithm. We collect our main results in three flagship theorems, whose complete technical proofs are presented in modular Appendices~\ref{sec:app-classical}--\ref{sec:app-qi-obs}.

\begin{mainthm}[Constant-round collapse, resolvent acceleration, coherent spectral decomposition, and full-spectrum alternation]\label{thm:A}
Under the uniform referee conventions of \Cref{def:turns,def:value}, the following statements hold (proved in full in Appendices~\ref{sec:app-classical}--\ref{sec:app-spectrum}, via \Cref{thm:scalar-mmw,thm:one-round-hard,thm:quad-mmw,thm:segmented,thm:supergrad,thm:finite-prec,thm:dense-comb,thm:one-round-comp,thm:cq-qrg,thm:coh-rec,cor:coh-pspace,thm:full-spectrum}).
\begin{enumerate}
    \item[\textnormal{(i)}] \emph{Constant-round collapse, exact dyadic feasibility, dense $\mathrm{NC}/\mathrm{FNC}$, and value compression.} For every fixed number $k\ge 2$ of one-way turns (and every fixed number $r\ge 1$ of rounds),
    \begin{equation}\label{eq:thmA-collapse}
        \mathrm{QRG}(k)=\mathrm{RG}(k)=\mathrm{PSPACE}, \qquad
        \mathrm{PromiseQRG}(k)=\mathrm{PromiseRG}(k)=\mathrm{PromisePSPACE}.
    \end{equation}
    The upper bounds cover fixed asynchronous schedules of constant length, and equality holds as soon as each player receives a private question and returns a subsequent answer of sufficient polynomial length, even in serial order. Without a decision promise, for every $0<\epsilon\le 1$ of polynomially bounded reciprocal, $\mathrm{FPSPACE}$ computes a dyadic value estimate $v_*$ and exactly feasible dyadic strategies $\widetilde P,\widetilde Q$ satisfying
    \begin{equation}\label{eq:thmA-search}
        |v_*-v|\le \epsilon/2, \qquad
        \min_Q u(\widetilde P,Q) > v-\epsilon/2, \qquad
        \max_P u(P,\widetilde Q) < v+\epsilon/2,
    \end{equation}
    where exactness applies to feasibility and matrix entries while value and optimality are approximate. For dense legal referee tables $(D_i,L)$ of total input bit length $M$ with logspace-generable indexing, fixed round bound $r\ge 0$, fixed rational $c\ge 0$, fixed integer $d\ge 1$, $n_0=\lceil\log(M+2)\rceil$, and at most $n_0^d$ integer and fractional bits per component, threshold decision at promised gap $\ge n_0^{-c}$ lies in logspace-uniform $\mathrm{NC}$ and the exact dyadic search~\eqref{eq:thmA-search} for $n_0^{-c}\le\epsilon\le 1$ lies in logspace-uniform $\mathrm{FNC}$, with bounded-fan-in depth $O_{r,c,d}((\log M)^{2+(1+2c)r})$. Moreover, every constant-round classical or quantum family admits a polynomial-time uniform one-round classical referee approximating the game value on every input to any prescribed inverse-polynomial accuracy $0<\gamma\le 1$.

    \item[\textnormal{(ii)}] \emph{Sylvester quadratic acceleration, segmented polynomial rounds, and depth-independent supergradients.} Let $\ell_i=1+\lceil\log N_i\rceil$, where $N_i$ is the larger local history dimension through round $i$. Solving a Sylvester equation per update yields the quadratic iteration bound $T_i=\lceil 128\,\ell_i(4r/\varepsilon)^2\rceil = O(\ell_i(r/\varepsilon)^2)$ per call at layer $i$ for pre-rounding value error $\varepsilon\in(0,1]$. Grouping rounds into blocks with segmented block-parallel updates yields a $\mathrm{PSPACE}$ (and $\mathrm{PromisePSPACE}$) decision algorithm even for polynomially many rounds $r\le\poly(n)$, polynomial-qubit coherent questions and final answers, and inverse-polynomial gap whenever $B_{\mathrm{early}}=\max\{\log A_{\le r-1},\log B_{\le r-1}\}=O(\log n)$, where $B_{\mathrm{early}}$ is the larger cumulative pre-final answer-qubit count. Furthermore, for fixed legal prefixes $(P_j,Q_j)$ at depth $0\le j\le r$ and $0<\alpha\le 1$, in exact real matrix arithmetic, the recursion constructs an opposing extension $\widehat Q$ and a positive certificate $0\preceq C_Y\preceq (4/\alpha)I$ (independent of remaining depth $r-j$) such that every complete deviation $P'$ obeys
    \begin{equation}\label{eq:thmA-supergrad}
        u(P',\widehat Q)\le \cV_j(P_j,Q_j)+\alpha+\Tr\!\Bigl[C_Y\bigl(Z_j^Y(P')-Z_j^Y(P)\bigr)\Bigr],
    \end{equation}
    where $\cV_j(P_j,Q_j)$ denotes the continuation minimax value and $Z_j^Y(P')=S_j^{1/2}P'_j S_j^{1/2}$ are the fixed opponent-conditioned coordinates; No admits the symmetric certificate $0\preceq C_N\preceq(4/\alpha)I$ for $1-u$, and the $1/\alpha$ order is optimal.

    \item[\textnormal{(iii)}] \emph{Question-dimension-free classical-question and coherent-question bounds.} Updating separately by private question history removes question dimensions from the per-layer iteration count for classical-question quantum-answer games ($\mathrm{CQ\text{-}QRG}$). For fully coherent quantum questions, smooth dyadic spectral decomposition achieves per-layer iteration count $T_i^{\mathrm{coh}}=O((r/\varepsilon)^6(1+\log a_i^*+\log(r/\varepsilon))^2)$ (with $a_i^*=\max(a_i,b_i)$), placing all coherent quantum games with $r=O(\log n/\log\log n)$ rounds, polynomial-qubit questions, polylogarithmic-qubit answers, unbounded private quantum memory, and a constant or inverse-polylogarithmic gap in $\mathrm{PSPACE}$ (and $\mathrm{PromisePSPACE}$ for promises).

    \item[\textnormal{(iv)}] \emph{Full-spectrum round-by-round alternation.} For every polynomial-time constructible integer function $1\le r(n)\le n^{O(1)}$,
    \begin{equation}\label{eq:thmA-spectrum}
    \begin{aligned}
        \mathrm{RG}_{\mathrm{rd}}(r(n)) &= \mathrm{QRG}_{\mathrm{rd}}(r(n)) = \mathrm{ATISP}\bigl(n^{O(r(n))},n^{O(1)}\bigr),\\
        \mathrm{PromiseRG}_{\mathrm{rd}}(r(n)) &= \mathrm{PromiseQRG}_{\mathrm{rd}}(r(n)) = \mathrm{PromiseATISP}\bigl(n^{O(r(n))},n^{O(1)}\bigr),
    \end{aligned}
    \end{equation}
    where a single alternating machine simultaneously satisfies both the time bound $n^{O(r(n))}$ and the fixed-exponent polynomial space bound $n^{O(1)}$ on every computation path.
\end{enumerate}
\end{mainthm}

Our second flagship theorem extends Resolvent Causal MMW beyond definite causal order to closed bipartite process-matrix and Quantum Switch games~\cite{OCB2012,Chiribella2013Switch,Wechs2021}. Here Alice and Bob operate local memory combs $P\in\mathrm{Comb}_A(k)$ and $Q\in\mathrm{Comb}_B(l)$ inserted into a positive process operator $W$ with payoff effect $0\preceq L\preceq W$ satisfying the closed normalization identity $\Tr[W(P\otimes Q)]=1$ for all deterministic local memory combs $P,Q$.

\begin{mainthm}[Indefinite causal order: double-resolvent weight switching and closed bipartite process games]\label{thm:B}
Fix a constant upper bound on $\min(k,l)$ for closed bipartite process-matrix games satisfying $\Tr[W(P\otimes Q)]=1$ across all deterministic local memory combs $P\in\mathrm{Comb}_A(k)$ and $Q\in\mathrm{Comb}_B(l)$, with $0\preceq L\preceq W$ (full proofs in Appendix~\ref{sec:app-ico}, via \Cref{prop:lugano,prop:common-test,lem:ico-online,lem:ico-drift,lem:ico-switch,lem:ico-comp,thm:ico-main}).
\begin{enumerate}
    \item[\textnormal{(i)}] \emph{Bipartition and single-coordinate obstructions.} Closed normalization against the specified bipartition is essential: merging two parties of the binary Lugano process~\cite{BFW2014Lugano} can produce total probability mass $0$ or $2$. Even for valid one- or two-slot OCB and Quantum Switch processes, single-coordinate causal MMW cannot rely on a common test $S_i(Q_{i-1})$ independent of the opposing player's later slots.
    \item[\textnormal{(ii)}] \emph{Succinct complexity classification.} Via a $(2k+1)$-nested double-resolvent weight-switching recursion whose certificate norms are independent of $\lambda_{\min}(P_{i-1})^{-1}$, succinct threshold decision with $\max(k,l)\le\poly(n)$, polynomial total log-dimension, uniform $\poly(n+p)$-space access to port data, thresholds, and entries to $p$ fractional bits, and an inverse-polynomial promise gap lies in $\mathrm{PromisePSPACE}$.
    \item[\textnormal{(iii)}] \emph{One-slot hardness in both switch and causally nonseparable regimes.} Already at $k=l=1$ slot per player, the value problem is $\mathrm{PromisePSPACE}$-complete both for coherent Quantum Switch games with private ports and interference readout and, separately, for strictly causally nonseparable rational bipartite processes.
    \item[\textnormal{(iv)}] \emph{Dense parallel approximation and exact rational synthesis.} For regular dense joint tables of total bit length $N$, inverse-polylogarithmic promise gaps admit logspace-uniform $\mathrm{NC}$ decision; for $1/\epsilon\le\polylog N$, logspace-uniform $\mathrm{FNC}$ computes an additive-$\epsilon$ value approximation and outputs exactly feasible rational local combs with saddle gap at most $\epsilon$ (dyadic whenever all port dimensions are powers of two).
\end{enumerate}
\end{mainthm}

Our third flagship theorem abstracts the resolvent repair mechanism to finite-dimensional $C^*$-subalgebra towers---establishing an exact partial-trace rigidity classification---and resolves a broad suite of minimax problems in higher-order quantum information, statistical experiment comparison, and adversarial quantum metrology.

\begin{mainthm}[Operator-algebraic rigidity and higher-order quantum information]\label{thm:C}
The following operator-algebraic and quantum-information classifications hold (full proofs in Appendix~\ref{sec:app-qi-obs}, via \Cref{lem:comb-minimax,thm:comb-synth,thm:adaptive-qec,thm:deficiency,thm:weyl-phase,thm:cstar-towers,thm:converse-repair,cor:pt-rigidity}).
\begin{enumerate}
    \item[\textnormal{(i)}] \emph{$C^*$-subalgebra towers, sharp repair constants, and surjective partial-trace rigidity.} For towers of finite-dimensional unital $C^*$-subalgebra inclusions $\cM_i\subseteq\cB_i\subseteq\cB(\cH_i)$ equipped with trace-preserving Umegaki conditional expectations $E_i:\cB_i\to\cM_i$, compatible completely positive parent maps $\cL_i:\cB_{i-1}\to\cM_i$, causal normalizations $W_i$ in the product of marginal algebras ($0\preceq L\preceq W_r$), and faithful reference-weight chains $S_i^{\mathrm{ref}}\in\cM_i$, the smooth-sign resolvent causal recursion converges in exact arithmetic with $a=\varepsilon/(5r)$ and $T_i=\lceil 4\ell_i(5r/\varepsilon)^4\rceil$ to value error at most $\varepsilon$ and saddle gap at most $2\varepsilon$. Over this class, the sharp uniform equal-mass resolvent repair constant is $1/2$ when additive slack in $\cM$ is permitted, and $1$ for the prescribed Petz sandwich $z\mapsto(\sqrt\rho\,m^{-1/2})z(m^{-1/2}\sqrt\rho)$ ($m\succ 0$). For an arbitrary finite-dimensional CPTP map $M:\cB(\cH)\to\cB(\mathcal K)$ with adjoint range $S=M^*(\mathrm{Herm}(\mathcal K))$, the unrestricted (arbitrary-mass, attainable-target) uniform resolvent repair constant $C_*(M)$ satisfies the finiteness criterion
    \begin{equation}\label{eq:thmC-finiteness}
        C_*(M)<\infty \iff \kappa(S)<\infty,
    \end{equation}
    where $\kappa(S)$ is the uniform support-domination parameter of positive elements of $S$. Moreover, if $M$ is CPTP and linearly surjective onto the full matrix algebra $\cB(\mathcal K)$, then
    \begin{equation}\label{eq:thmC-rigidity}
        C_*(M)=1 \iff M(X)=\Tr_F(U^*XU)
    \end{equation}
    for some finite-dimensional Hilbert space $F$ and unitary $U:\mathcal K\otimes F\to\cH$.

    \item[\textnormal{(ii)}] \emph{Optimal $k$-slot comb-norm synthesis and adaptive non-Markovian storage.} For any physical supermap $\cM$ and compatible target comb $T$, the optimal $k$-slot strategy-norm synthesis error $\Delta_k(\cM,T)=\inf_{P\in\mathrm{Comb}(k)}\|\cM(P)-T\|_{\diamond,k}$ equals $4v-2=2t_*$, where $v$ is the equal-prior discrimination game value and $t_*$ is the scaled-comb dual optimum. For every fixed $k\ge 1$, the succinct threshold gap problem is $\mathrm{PromisePSPACE}$-complete, dense decision lies in logspace-uniform $\mathrm{NC}$, and for $1/\epsilon\le\polylog N$, logspace-uniform $\mathrm{FNC}$ approximates $\Delta_k$ to $\epsilon$ and outputs an exactly feasible dyadic controller comb attaining distance at most $\Delta_k+\epsilon$. Furthermore, approximating optimal error for ideal coherent storage under a succinct controllable non-Markovian noise comb with two controller slots is $\mathrm{PromisePSPACE}$-hard; on a padded family with integers $q\ge 2$ and $B\ge 1$, every controller retaining only classical information between slots suffers distance at least $2(1-q^{-B})$, even on yes instances with arbitrarily small optimal error.

    \item[\textnormal{(iii)}] \emph{Classical and quantum directed Blackwell--Le Cam deficiency.} For experiments $\{A_x\},\{T_x\}$ (on possibly different spaces $A,B$) indexed by a classical parameter $x$, deciding separated thresholds for the directed deficiency $\delta(A,T)=\inf_K\sup_x \tfrac12\|K(A_x)-T_x\|_1$ (over stochastic maps classically or quantum channels quantumly) is $\mathrm{PromisePSPACE}$-complete in either succinct model---including the zero-versus-constant promise for Blackwell comparison---and lies in logspace-uniform $\mathrm{NC}$ for explicit dense tables.

    \item[\textnormal{(iv)}] \emph{Exact adversarial Weyl-jamming and phase-metrology laws.} Consider a fixed-round side experiment with identical side interfaces, delivery times, and observable scheduling information across each comparison.
    \begin{itemize}
        \item For full-rate entanglement transmission of a fresh $d$-dimensional maximally entangled message (no bypass channel) subjected to adaptive, side-correlated product Weyl errors $W_h=\bigotimes_j W_{h_j}^{(j)}$ forming an orthogonal unitary basis of size $d^2$ ($\prod_j d_j=d$), the optimal guaranteed entanglement fidelity equals the optimal guaranteed probability of guessing the full factor-index tuple $h=(h_j)_j$ in the side experiment alone:
        \begin{equation}\label{eq:thmC-weyl}
            V_{\mathrm{ent}} = V_{\mathrm{lab}}.
        \end{equation}
        \item For adversarial phase estimation with a hidden pre-query offset bit $b$ inducing shift $\pi b$, $\ell\ge 1$ interleavable uses of $\diag(1,(-1)^b e^{i\theta})$ (with strategies, initial state, and all nonquery operations fixed independently of $\theta$, allowing adaptation to query outputs), and harmonic score $(1+\cos(\hat\theta-\theta))/2$ under uniform or worst-case $\theta$, the optimal value satisfies
        \begin{equation}\label{eq:thmC-phase}
            V_{\mathrm{ph}} = \tfrac12 + \tfrac12\cos\!\left(\frac{\pi}{\ell+2}\right)\Delta,
        \end{equation}
        where $\Delta$ is the optimal guaranteed bias $\E(-1)^{b+\hat b}$ from the side experiment alone.
    \end{itemize}
    Both threshold problems are $\mathrm{PromisePSPACE}$-complete succinctly and lie in logspace-uniform $\mathrm{NC}$ for dense tables.
\end{enumerate}
\end{mainthm}

\subsection{Comparison with prior work and paper organization}

Table~\ref{tab:prior-work} situates \Cref{thm:A,thm:B,thm:C} relative to the strongest prior milestones across interactive proofs, quantum games, indefinite causal order, and quantum statistical sufficiency. In particular, recent progress on one-turn quantum refereed games~\cite{GhoshWatrous2020} and the collapse of the entangled quantum polynomial hierarchy to $\mathrm{QRG}(1)$~\cite{GrewalYirka2024} left multi-turn two-sided feedback completely untouched, while recent analyses of indefinite causal order focused on single-party query complexity~\cite{AbbottMP2025} or single-party process-matrix computation solving $\mathrm{NP}$ and unique-sink orientation~\cite{Shmueli2026} rather than two-player adversarial games. Similarly, classical and quantum Blackwell--Le Cam comparison theorems~\cite{Blackwell1951,Blackwell1953,LeCam1964,Shmaya2005,Buscemi2012,Jencova2021} characterize existence of a common postprocessing channel without classifying the complexity of computing directed deficiency or relating universal resolvent repair to partial-trace rigidity.

\begin{table}[t]
\centering
\caption{Comparison of \Cref{thm:A,thm:B,thm:C} with the strongest prior results in refereed games, indefinite causal order, and quantum sufficiency.}\label{tab:prior-work}
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}p{3.3cm}p{4.3cm}p{3.4cm}p{4.0cm}@{}}
\toprule
\textbf{Reference} & \textbf{Interaction / Operational Model} & \textbf{Main Prior Result} & \textbf{Advance in This Work} \\
\midrule
Feige--Kilian~\cite{FeigeKilian1997} &
Classical 1-round vs.\ poly-round refereed games &
$\mathrm{RG}(2)=\mathrm{PSPACE}$; $\mathrm{RG}(\poly)=\mathrm{EXP}$ &
Constant $k\ge 2$ with repeated feedback equals $\mathrm{PSPACE}$; full $\mathrm{ATISP}$ spectrum (\Cref{thm:A}) \\
Gutoski--Watrous~\cite{GutoskiWatrous2005,GutoskiWatrous2007} &
Short ordered and poly-round quantum refereed games &
Strategy formalism; $\mathrm{QRG}(\poly)=\mathrm{EXP}$ &
Causal Choi coordinates + resolvent MMW collapse every constant $k\ge 2$ to $\mathrm{PSPACE}$ (\Cref{thm:A}) \\
Jain--Watrous~\cite{JainWatrous2009} &
Non-interactive 1-turn quantum zero-sum games &
Parallel MMW approximation; $\mathrm{QRG}(1)\subseteq\mathrm{PSPACE}$ &
Multi-round adaptive feedback, Sylvester quadratic updates, exact dyadic $\mathrm{NC}/\mathrm{FNC}$ (\Cref{thm:A}) \\
Jain--Ji--Upadhyay--Watrous~\cite{JJUW2011} &
Single-prover quantum interactive proofs ($\mathrm{QIP}$) &
$\mathrm{QIP}=\mathrm{PSPACE}$ via parallel SDP &
Two competing provers with adaptive feedback, breaking midpoint reversal (\Cref{thm:A}, Sec.~\ref{sec:obstructions}) \\
Gutoski--Wu~\cite{GutoskiWu2013} &
Double quantum interactive proofs (serial 2-block) &
$\mathrm{QRG}(2)=\mathrm{DQIP}=\mathrm{PSPACE}$ &
Repeated two-sided feedback for all constant $k\ge 2$, coherent $r=O(\log n/\log\log n)$ (\Cref{thm:A}) \\
Ghosh--Watrous~\cite{GhoshWatrous2020} &
Restricted 1-turn quantum refereed games &
$\mathrm{CQRG}(1)\subseteq\exists\cdot\mathrm{PP}$; $\mathrm{MQRG}(1)\subseteq\mathrm{P}\cdot\mathrm{PP}$ &
Unrestricted $k$-turn quantum feedback ($k\ge 2$) and full-spectrum alternation (\Cref{thm:A}) \\
Grewal--Yirka~\cite{GrewalYirka2024} &
Entangled quantum polynomial hierarchy ($\mathrm{QEPH}$) &
$\mathrm{QEPH}$ collapses to $\mathrm{QRG}(1)$ (2 alternations) &
Interactive multi-round feedback with referee-mediated entanglement (\Cref{thm:A}) \\
Oreshkov et al.~\cite{OCB2012}; Abbott et al.~\cite{AbbottMP2025}; Shmueli~\cite{Shmueli2026} &
Process matrices; single-party ICO query \& computation &
Causal nonseparability; query bounds; single-party ICO solves $\mathrm{NP}$/$\mathrm{USO}$ &
Two-player closed bipartite ICO \& Quantum Switch games are $\mathrm{PromisePSPACE}$-complete (\Cref{thm:B}) \\
Buscemi~\cite{Buscemi2012}; Jen\v{c}ov\'{a}~\cite{Jencova2021} &
Quantum statistical experiment sufficiency &
Decision-theoretic characterizations of channel sufficiency &
Directed deficiency is $\mathrm{PromisePSPACE}$-complete (dense $\mathrm{NC}$); $C_*(M)=1\iff M\cong\Tr_F$ (\Cref{thm:C}) \\
\midrule
\textbf{This Work (\Cref{thm:A,thm:B,thm:C})} &
\textbf{Multi-round feedback, ICO processes, $C^*$-towers, higher-order QI} &
\textbf{Resolvent Causal MMW \& weight switching} &
\textbf{Unified $\mathrm{PSPACE}$/$\mathrm{ATISP}$/$\mathrm{NC}$ classification, exact laws, rigidity, and sharp obstructions} \\
\bottomrule
\end{tabular}
\end{table}

The remainder of the main text develops the conceptual architecture and proof strategies in five self-contained sections while quarantining complete technical proofs, finite-precision Newton--Schulz and Taylor error budgets, exact dyadic retractions, and logspace carry-save circuit constructions into Appendices~\ref{sec:app-classical}--\ref{sec:app-qi-obs}. Section~\ref{sec:models} formalizes refereed games, opponent-conditioned causal Choi coordinates, and the classical scalar causal MMW algorithm together with one-round hardness (full proofs in Appendix~\ref{sec:app-classical}). Section~\ref{sec:rcmmw} presents the quantum resolvent semigroup, Sylvester quadratic acceleration, depth-independent causal supergradients, finite-precision exact dyadic synthesis, smooth dyadic spectral decomposition for coherent questions, and full-spectrum round-by-round alternation (Appendices~\ref{sec:app-quantum}--\ref{sec:app-spectrum}).

Section~\ref{sec:ico} analyzes closed bipartite indefinite-causal-order games and double-resolvent weight switching (Appendix~\ref{sec:app-ico}). Section~\ref{sec:rigidity-qi} develops the $C^*$-algebraic conditional-expectation towers, surjective partial-trace rigidity, $k$-slot comb-norm synthesis, two-step adaptive coherent storage, Blackwell--Le Cam deficiency, and exact adversarial Weyl-jamming and phase-metrology laws (Appendix~\ref{sec:app-qi-obs}). Section~\ref{sec:obstructions} establishes the matching geometric, reformulation, local-compression, and midpoint-reversal obstructions (Appendix~\ref{sec:app-qi-obs}) and formulates four open problems. An accompanying deterministic computational verification suite independently checks representative finite-dimensional instances across the causal MMW recursions, coherent spectral windows, indefinite-causal-order weight switching, $C^*$-repair rigidity, metrology identities, and geometric barriers.

\section{Refereed Games, Causal Choi Coordinates, and Scalar Causal MMW}\label{sec:models}

\subsection{Referees, schedules, and causal Choi strategies}

We begin with the uniform computational model and the unnormalized Choi representation of multi-round strategies~\cite{GutoskiWatrous2007,Chiribella2009}.

\begin{definition}[Turns, schedules, and uniform referees]\label{def:turns}
A polynomial-time uniform referee on input length $n$ has polynomial circuit size, workspace, and total communication. Classical referees use private fair coins. Quantum referees use a fixed finite gate set supporting fair coins and exact classical processing (for example, Hadamard, $T$, $\mathrm{CNOT}$, reversible Boolean gates, zero preparations, and computational-basis measurements). For succinct quantum space upper bounds it suffices that gate entries be uniformly computable to $p$ binary places in space $\poly(n+p)$; for growing round budgets $r(n)$ in \Cref{thm:A}\textnormal{(iv)}, quantum referees use a fixed finite set of fixed-dimensional unitary gates with entries uniformly computable to $p$ binary places in space $\poly(n+p)$.

Players Yes ($Y$), No ($N$), and the referee start independently, without shared randomness or entanglement. Each player uses unrestricted private memory and computation, including arbitrary private randomization or local quantum channels; only the referee mediates communication or entanglement between them.

A public schedule fixes port order and widths independently of private branches, and acceptance constitutes a Yes win. Simultaneous one-way turns alternate and end at the referee. In round $i$, the referee sends registers $X_i,Y_i$ and receives $A_i,B_i$ from Yes and No, respectively; empty ports have dimension~$1$. Prepending empty questions for odd $k$ embeds $k$ one-way turns into $\lceil k/2\rceil$ rounds, so three turns already accommodate initial submissions, adaptive private questions, and final answers.

Round bounds $1\le r(n)\le n^{O(1)}$ mean at most $r(n)$ rounds: the polynomial-time circuit generator outputs an actual schedule of length $t\le r(n)$, and when $r$ is polynomial-time constructible from $1^n$ the generator may pad to exactly $r(n)$ (otherwise the simulation uses $t$ directly without evaluating $r(n)$). Allocating one round per individual transmission or paired local turn embeds any fixed public asynchronous schedule into synchronous rounds without changing the payoff of any strategy pair, since private channels on empty steps commute branchwise with operations on other systems, $(\cE\otimes\rmid)(\rmid\otimes\mathcal D)=(\rmid\otimes\mathcal D)(\cE\otimes\rmid)$.
\end{definition}

\begin{definition}[Causal Choi strategies, value, and complexity classes]\label{def:value}
Write $x_i,a_i,y_i,b_i$ for the dimensions (or alphabet sizes) of $X_i,A_i,Y_i,B_i$, and set
\begin{equation}\label{eq:dims-def}
\begin{aligned}
    U_i &= \bigotimes_{j=1}^i (X_j\otimes A_j), &
    V_i &= \bigotimes_{j=1}^i (Y_j\otimes B_j), &
    U_0 &= V_0 = \CC,\\
    c_i &= \prod_{j=1}^i x_j, &
    A_{\le i} &= \prod_{j=1}^i a_j, &
    B_{\le i} &= \prod_{j=1}^i b_j,
\end{aligned}
\end{equation}
with empty products equal to~$1$. Put $N_i=\max(\dim U_i,\dim V_i)$ and $\ell_i=1+\lceil\log N_i\rceil$. For No, exchange registers and use $\prod_{j=1}^i y_j$ in place of $c_i$. We use unnormalized partial traces, the Hilbert--Schmidt pairing $\langle H,Z\rangle=\Tr(HZ)$, and operator, trace, and Hilbert--Schmidt norms $\|\cdot\|$, $\|\cdot\|_1$, $\|\cdot\|_2$.

In the unnormalized Choi convention, Yes and No strategies $P,Q$ are sequences of positive semidefinite prefix matrices on $U_i,V_i$ obeying the recursive trace identities
\begin{equation}\label{eq:choi-prefix}
    P_0 = Q_0 = 1, \qquad
    \Tr_{A_i} P_i = P_{i-1}\otimes I_{X_i}, \qquad
    \Tr_{B_i} Q_i = Q_{i-1}\otimes I_{Y_i},
\end{equation}
so that $\Tr P_i = c_i$. The referee determines positive semidefinite operators $0\preceq L\preceq W_r$ on $U_r\otimes V_r$ such that every strategy pair $(P,Q)$ satisfies
\begin{equation}\label{eq:payoff-norm}
    u(P,Q) = \Tr\bigl[L(P_r\otimes Q_r)\bigr]\in[0,1], \qquad
    \Tr\bigl[W_r(P_r\otimes Q_r)\bigr] = 1.
\end{equation}
The link product contracts No's indices via $(M\star Q)_{hh'}=\sum_{k,k'} M_{hk,h'k'} Q_{k'k}$, satisfying $\langle M\star Q,P\rangle=\langle M,P\otimes Q\rangle$. Set $v_-=\max_P\min_Q u(P,Q)\le \min_Q\max_P u(P,Q)=v_+$; we prove attainment and minimax equality $v=v_-=v_+$ constructively via \Cref{thm:scalar-mmw,thm:quad-mmw}.

In $\mathrm{RG}_{\mathrm{rd}}(r)$ and $\mathrm{QRG}_{\mathrm{rd}}(r)$, classical and quantum referees respectively achieve $v\ge 2/3$ on yes-instances and $v\le 1/3$ on no-instances; omitting the subscript bounds the number of one-way turns. Promise variants $\mathrm{PromiseRG}_{\mathrm{rd}}(r)$, $\mathrm{PromiseQRG}_{\mathrm{rd}}(r)$, and promise machine classes require correctness only on two specified disjoint sets. The class $\mathrm{DTISP}(t,s)$ (respectively $\mathrm{ATISP}(t,s)$) requires a single deterministic (respectively alternating) Turing machine meeting time bound $t$ and space bound $s$ simultaneously on every branch. The class $\mathrm{FPSPACE}$ uses polynomial workspace with write-only output (or indexed entries for long tables). Numerical parameters are polynomial-bit rationals supplied or generated exactly in polynomial space, with $0<\varepsilon,\tau\le 1$ and $1/\varepsilon,\lceil\log(1/\tau)\rceil\le\poly(n)$; for thresholds $0\le s<c\le 1$ with known gap bound $0<\gamma\le c-s$ ($\gamma^{-1}\le\poly(n)$) and rational midpoint $m$ within $\gamma/8$ of $(c+s)/2$, approximating $v$ to error $\varepsilon+\tau=\gamma/4$ decides the promise with margin $\gamma/8$.
\end{definition}

Before passing to causal coordinates, we confirm that classical referees embed without loss into quantum refereed games of identical schedule.

\begin{lemma}[Classical interfaces]\label{lem:classical-interfaces}
For a classical referee, recording classical sends and measuring replies in the computational basis preserves the game value against quantum players at any finite depth (the general quantum-referee counterpart follows by Choi dephasing in \Cref{thm:finite-prec}, Appendix~\ref{sec:app-quantum}). Consequently, classical games embed into quantum games with the same schedule, also for promises.
\end{lemma}

\begin{proof}
For a fixed question $x$, preparing the basis state $\ket{x}$, applying a player's local channel, and projecting the answer register onto $\ket{a}$ induces a completely positive trace-nonincreasing map $\cE_a^x$ on the player's private memory such that $\sum_a \cE_a^x$ is trace preserving. Composing these branch maps along a local transcript $h$ from the initial memory state yields an unnormalized memory operator $\sigma_h$. Define classical behavioral probabilities $\pi(a\mid h,x)=\Tr\cE_a^x(\sigma_h)/\Tr\sigma_h$ whenever $\Tr\sigma_h>0$, and choose an arbitrary distribution when $\Tr\sigma_h=0$.

Fix the referee's random tape and a compatible joint transcript. By initial independence, the joint unnormalized memory operator factors as $\sigma_h^Y\otimes\sigma_k^N$ after each recorded question and measured answer, because every turn applies only the indicated local branch map to its factor. Hence the conditional transcript probability given the tape equals the product of the two traces, and the behavioral probabilities telescope to this exact product (including on zero-probability branches). Because each player's behavioral replacement depends solely on its own operations, and quantum players can implement any private classical randomization, both unilateral optimizations preserve the minimax value.
\end{proof}

\subsection{Opponent-conditioned causal coordinates}

Purifying both players and the referee reveals the exact geometric structure underlying~\eqref{eq:choi-prefix}--\eqref{eq:payoff-norm} (proved completely in \Cref{lem:choi,lem:gram} of Appendix~\ref{sec:app-quantum}). Feeding halves of fresh unnormalized maximally entangled pairs $\sum_x \ket{x,x}$ into each question port and tracing out private memory yields~\eqref{eq:choi-prefix}, even with infinite-dimensional private memory, while matching Schmidt vectors of purifications of $P_{i-1}\otimes\sum_x\ket{x,x}$ and $P_i$ constructs a finite-memory isometric realization; the extension sets $\cP(P_j),\cQ(Q_j)$ are therefore nonempty, compact, and convex (\Cref{lem:choi}). On the referee side, retaining measurement records and channel environments yields positive semidefinite Gram matrices $D_i$ on $U_{i-1}X_iV_{i-1}Y_i$ satisfying $W_0=1$, $\Tr_{X_iY_i}D_i=W_{i-1}$, $W_i=D_i\otimes I_{A_iB_i}$, and $0\preceq L\preceq W_r$, with win effects $L_Y=L$ and $L_N=W_r-L$ (\Cref{lem:gram}).

The key geometric observation is that contracting $W_i$ with No's prefix $Q_i$ traces out $B_i$ immediately, so the resulting weight on Yes depends on No \emph{only through round $i-1$}:
\begin{equation}\label{eq:causal-coords}
\begin{aligned}
    S_i^\circ &= W_i\star Q_i = R_i^\circ\otimes I_{A_i}, &
    R_i^\circ &= \Tr_{V_{i-1}Y_i}\bigl[D_i(I\otimes Q_{i-1}\otimes I_{Y_i})\bigr],\\
    R_i &= \tfrac12\bigl(R_i^\circ + I/c_i\bigr), &
    S_i &= R_i\otimes I_{A_i}, \qquad Z_i(P') = S_i^{1/2}P'_i S_i^{1/2},
\end{aligned}
\end{equation}
with $S_0^\circ=S_0=Z_0=1$. Setting $\Gamma_i=\Tr_{X_i}$ and $\cM_i=\Tr_{A_i}$, the referee identity $\Tr_{X_iY_i}D_i=W_{i-1}$ and the relation $x_i/c_i=1/c_{i-1}$ imply recursively
\begin{equation}\label{eq:coord-identities}
    \Gamma_i R_i = S_{i-1}, \qquad R_i\succeq \frac{I}{2c_i}, \qquad
    S_i^\circ \preceq 2S_i, \qquad \Tr R_i = A_{\le i-1}, \qquad \langle S_i,P'_i\rangle = 1
\end{equation}
for \emph{every} legal Yes strategy $P'$, including unilateral deviations that rewrite Yes's entire history from round one. Defining the trace-preserving forward channel $\Psi_i$ and its unital completely positive (UCP) adjoint $\Phi_i=\Psi_i^*$ by
\begin{equation}\label{eq:psi-phi}
    \Psi_i(z) = \sqrt{R_i}\bigl[(S_{i-1}^{-1/2} z S_{i-1}^{-1/2})\otimes I_{X_i}\bigr]\sqrt{R_i}, \qquad
    \Phi_i(F) = S_{i-1}^{-1/2}\,\Gamma_i\bigl(\sqrt{R_i} F \sqrt{R_i}\bigr) S_{i-1}^{-1/2},
\end{equation}
cancellation gives $\cM_i Z_i(P')=\Psi_i(Z_{i-1}(P'))$ and $\langle \Phi_i(F),Z_{i-1}(P')\rangle = \langle F\otimes I_{A_i},Z_i(P')\rangle$, while inverse conjugation $z\mapsto S_i^{-1/2} z S_i^{-1/2}$ maps states with marginal $\Psi_i(Z_{i-1}(P))$ bijectively onto the legal extensions of $P_{i-1}$ (\Cref{lem:gram}).

\subsection{Classical scalar causal MMW and one-round hardness}

In the classical setting, the diagonal entries of $P_i$ reduce to realization probabilities $p_i(h,a)\ge 0$ (the probability of Yes's answers through $a$ when the questions along local history $h=(h^-,x)$ are supplied externally), obeying $p_0=1$ and $\sum_a p_i(h,a)=p_{i-1}(h^-)$. Fixing No's prefix $q_{i-1}$, let $d_i(h)$ be the probability of Yes's questions through $x$ when forcing Yes's prior answers in $h^-$. The regularized weight $R_i(h)=\tfrac12(d_i(h)+1/c_i)$ is strictly positive even at zero-probability histories and satisfies the exact telescoping identity $\sum_x R_i(h^-,x)=R_{i-1}(h^-)$ and global normalization $\sum_{h,a} R_i(h)p'_i(h,a)=1$ for every feasible $p'$.

Setting $\ell_i^{\mathrm{cl}}=1+\lceil\log\max(a_i,b_i)\rceil$, $T_i=\lceil 32\ell_i^{\mathrm{cl}}(r/\varepsilon)^2\rceil$, and $H=n+\prod_{i=1}^r T_i$, \Cref{thm:scalar-mmw} in Appendix~\ref{sec:app-classical} establishes a deterministic scalar algorithm approximating $v$ within $\varepsilon+\tau$ simultaneously in time $2^{H^{O(1)}}$ and space $H^{O(1)}$ (with exponents independent of $r(n)$). Consequently, constant-round classical games with polynomial communication lie in $\mathrm{PSPACE}$, and even $r=O(\log n/\log\log n)$ rounds with polylogarithmic answer lengths and polynomial-length questions remain in $\mathrm{PSPACE}$.

\paragraph{Proof strategy for \Cref{thm:scalar-mmw,thm:one-round-hard}.}
For the upper bound (\Cref{thm:scalar-mmw}), each recursive call at depth $j$ on prefixes $(p_j,q_j)$ returns full extensions $(\widehat p,\widehat q)$, a scalar $w$, and bounded certificates $0\le G_j\le 2R_j$ satisfying $u(p',\widehat q)\le \langle G_j,p'_j\rangle$ for \emph{all} complete deviations $p'$ and $\langle G_j,p_j\rangle\le w+(r-j)\varepsilon/r$ for the played prefix (symmetrically for No). At depth $i-1$, each question history $h$ runs an independent scalar multiplicative-weights loop with bounded gains $g_t=G_{i,t}/R_i\in[0,2]$, because $R_i$ depends only on the fixed parent $q_{i-1}$. Weighting the per-history regret inequality by $R_i(h)p_{i-1}(h^-)$---whose sum over $h$ equals~$1$---propagates the played-prefix bound directly, while summing $\max_a \overline{G_{i,t}(h^-,x,a)}$ over $x$ preserves domination against every deviation $p'$ without any slope blow-up. Unrolling the computation depth-first with balanced fixed-point arithmetic yields the simultaneous time-space bound.

For the matching lower bound (\Cref{thm:one-round-hard}), we provide a self-contained one-round classical private-question protocol for $\mathrm{PSPACE}$ and $\mathrm{PromisePSPACE}$ (following the private-question paradigm of~\cite{FeigeKilian1997} and arithmetization of~\cite{Shamir1992}) that preserves soundness against joint quantum responses across parallel repetitions. Configuration midpoints convert any deterministic polynomial-space decider into a prenex quantified Boolean formula, whose multilinearized arithmetization over a binary extension field $\FF_q$ ($q=2^d>4mD$) produces a reversed chain of degree-$\le D$ univariate polynomial identities $v_i(s)=g_{i,s}(p_{i,s})$, $v_{i+1}(s,z)=p_{i,s}(z)$. Sending privately a random edge $(s,(s,z))$ in fair orientation yields an honest bias exceeding $3/(8m)$ by telescoping the deviator's uniform error rates $e_i$. Taking odd majority over $B$ parallel copies amplifies error below any inverse polynomial, because computational-basis questions and measured answers reduce any joint quantum deviation to a conditional kernel $K(a\mid z)$ that cancels upon conditioning on $(z,a)$, restoring conditional independence of the referee seeds and monotonicity of majority. Complete proofs appear in Appendix~\ref{sec:app-classical}.

\section{Resolvent Causal MMW, Spectral Decomposition, and Full-Spectrum Alternation}\label{sec:rcmmw}

\subsection{Resolvent semigroup, Petz repair, Sylvester acceleration, and causal supergradients}

In a quantum game, classical per-history maxima fail because player strategies are entangled across histories and boundary partial-trace constraints can exhibit square-root singularities. To propagate certificates across layers without squaring boundary slopes, we introduce the operator resolvent $f_s(G)=G(I+sG)^{-1}$ ($G\succeq 0$, $s\ge 0$). As shown in \Cref{lem:resolvent} (Appendix~\ref{sec:app-quantum}), completing the square yields the variational identity
\begin{equation}\label{eq:resolvent-var}
    \langle f_s(G),XX^*\rangle
    = \min_Y\bigl\{\langle G,YY^*\rangle + s^{-1}\|X-Y\|_2^2\bigr\} \qquad (s>0),
\end{equation}
which immediately implies operator monotonicity, operator concavity, the uniform upper bound $f_s(G)\preceq I/s$, the UCP operator Jensen inequality $f_s(\Phi(G))\succeq\Phi(f_s(G))$, the exact semigroup law $f_s\circ f_a=f_{s+a}$, and the second-order spectral margin $f_{a/2}(G)-f_a(G)\succeq (a/2)f_a(G)^2$.

Given a Gibbs trial state $z$ with full-rank marginal $m=\cM_i z\succ 0$ and target marginal $\rho=\Psi_i(Z)$, the Petz marginal repair $B=(\sqrt\rho\,m^{-1/2})\otimes I_{A_i}$ produces a feasible state $\hat z=BzB^*$ with $\cM_i\hat z=\rho$. Setting $X=\sqrt z$ and $Y=BX$ in~\eqref{eq:resolvent-var} gives the basic repair inequality
\begin{equation}\label{eq:petz-repair}
    \langle f_a(G),z\rangle \le \langle G,\hat z\rangle + d^2/a, \qquad
    d^2 = \|\sqrt m-\sqrt\rho\|_2^2 \le \|m-\rho\|_1,
\end{equation}
where the final inequality is the Powers--St\o rmer bound~\cite{PowersStormer1970}. Notice that the penalty $d^2/a$ is quadratic in the square-root discrepancy $d$, whereas a smooth-sign penalty controls only the linear trace norm $\|m-\rho\|_1$ and therefore leads to quartic iteration counts $O(\ell_i(r/\varepsilon)^4)$.

To capture the full quadratic advantage of~\eqref{eq:petz-repair}, we combine a second-order matrix multiplicative weights potential (\Cref{lem:potential}) with the unique Hermitian solution $F$ of the Sylvester equation (\Cref{lem:sylvester})
\begin{equation}\label{eq:sylvester}
    UF + FU = 2V, \qquad U = \sqrt m + \sqrt\nu, \qquad V = \sqrt m - \sqrt\nu,
\end{equation}
which satisfies $-I\preceq F\preceq I$, $\langle F,m-\nu\rangle=d^2$, and the second-moment bound $\max\{\langle F^2,m\rangle,\langle F^2,\nu\rangle\}\le 9d^2/4$ (even when $\nu$ is singular). Using adaptive gains $H_t=L_t - KF_t\otimes I_{A_i}$ with $L_t=f_a(g_{i,t})$, $a=\varepsilon/(4r)$, $K=4/a$, and $\eta=1/(32K)$, the second-order term $\eta\langle H_t^2,z_t\rangle$ splits into $2\eta\langle L_t^2,z_t\rangle$, which is absorbed into $f_{a/2}(g_{i,t})$ via the spectral margin of \Cref{lem:resolvent}, and $9\eta K^2 d^2$, which combines with the $2d^2/a$ repair cost at parameter $a/2$ to remain strictly below the linear credit $Kd^2$ because $-K+9\eta K^2+2/a=-7K/32<0$. This yields \Cref{thm:quad-mmw}: per-layer iteration counts drop to the quadratic bound $T_i=\lceil 128\,\ell_i(4r/\varepsilon)^2\rceil$, maintaining the recursive invariants
\begin{equation}\label{eq:rcmmw-inv}
    \langle g_j, Z_j(P)\rangle \le w_Y + 2(r-j)a, \qquad
    \langle f_s(g_j), Z_j(P')\rangle \ge \frac{u(P',\widehat Q)}{1+2(s+(r-j)a)} \qquad (s\ge 0)
\end{equation}
simultaneously for every unilateral deviation $P'$ (and symmetrically for No).

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig1_causal_resolvent.pdf}
\caption{Geometric and operator architecture of Resolvent Causal MMW. \textbf{(a)}~In definite causal order (Sections~\ref{sec:models}--\ref{sec:rcmmw}), fixing the opponent's prefix $Q_{i-1}$ induces a common positive causal weight $S_i=R_i\otimes I_{A_i}$ mapping every unilateral deviation $P'_i$ to a normalized state $Z_i(P')=S_i^{1/2}P'_i S_i^{1/2}$; Petz repair, Sylvester multipliers, and the resolvent semigroup $f_s\circ f_a=f_{s+a}$ telescope local errors linearly back to the leaf. \textbf{(b)}~In closed bipartite indefinite causal order (Section~\ref{sec:ico}), opposing extensions change the test operator $R_t=R_i(\bar Q_t)\ne R$; double-resolvent weight switching transfers positive certificates across weights via $V_t R_t V_t^*=R$ and the bounded drift operator $E'_t\preceq 2(R_t+R)$ without depending on $\lambda_{\min}(P_{i-1})^{-1}$.}\label{fig:causal-resolvent}
\end{figure}

Two structural refinements follow from the same resolvent calculus (proved in Appendix~\ref{sec:app-quantum}):
\begin{itemize}
    \item \emph{Segmented block-parallel updates (\Cref{thm:segmented}).} Partitioning the rounds into consecutive blocks $B=[l,b]$ of length $h_B$, we update all layers in $B$ simultaneously against a maximally mixed opposing reference chain $\tilde S_i$ and repair trial states forward sequentially via the polar filter $B_{\mathrm{opt}}=[m^{-1/2}(\sqrt m\,\rho\sqrt m)^{1/2}m^{-1/2}]\otimes I_A$, whose purification distance telescopes as $\|X-Y\|_2^2\le h_B\sum_{i\in B} d_i^2$. Because every opposing extension satisfies $S_b\preceq \kappa_B\tilde S_b$ with $\kappa_B=\max\{\prod_{i=l}^{b-1}a_i^2,\prod_{i=l}^{b-1}b_i^2\}$, joint concavity and weight monotonicity of $F_s(\cdot;\cdot)$ transfer the block certificate to the true averaged output weight at cost $\kappa_B a=\delta$. One block suffices whenever $B_{\mathrm{early}}=\max\{\log A_{\le r-1},\log B_{\le r-1}\}=O(\log n)$, placing even polynomial-round games with polynomial-qubit questions and final answers in $\mathrm{PSPACE}$.
    \item \emph{Depth-independent causal supergradients (\Cref{thm:supergrad}).} At any intermediate cut $0\le j\le r$ with fixed prefixes $(P_j,Q_j)$, every recursive node satisfies the exact nonnegative-slack identities $A_v=\lambda a+\E_t A_{vt}-R_v$ ($R_v\ge 0$) and $U_v(s)=\E_t U_{vt}(s+a)+J_v(s)$ ($J_v(s)\ge 0$). Averaging down $q=r-j$ levels and applying one final resolvent $C_\sigma=f_{\alpha/4}(g_j)$ at the cut caps the operator norm at $\|C_\sigma\|\le 4/\alpha$ independently of the remaining depth $q$, while establishing~\eqref{eq:thmA-supergrad} for the continuation value $\cV_j(P_j,Q_j)$. A two-qubit Bell continuation shows that the $1/\alpha$ order is optimal.
\end{itemize}

\paragraph{Proof strategy for \Cref{thm:quad-mmw,thm:segmented,thm:supergrad}.}
The entire recursion rests on decoupling the played-prefix upper bound from the deviation lower bound via~\eqref{eq:rcmmw-inv}. At each parent call, the matrix potential (\Cref{lem:potential}) gives $D\otimes I_{A_i}\succeq\overline{f_a(g_{i,t})}$, so operator monotonicity, concavity, and composition of $f_s$ yield $f_s(\Phi_i(D))\succeq\Phi_i(f_s(D))$ and $f_s(D)\otimes I_{A_i}\succeq\overline{f_{s+a}(g_{i,t})}$. Pairing with the \emph{single} deviation state $Z_i(P')$ across all iterations $t$ pushes the resolvent parameter from $s$ to $s+a$ while averaging the linear payoffs $u(P',\widehat Q^t)$ into $u(P',\widehat Q)$. At the leaf, $0\preceq g_r\preceq 2I$ gives $f_{ra}(g_r)\succeq g_r/(1+2ra)$, bounding total additive deviation loss linearly in $ra$. Figure~\ref{fig:causal-resolvent}(a) summarizes this coordinate pullback and semigroup telescoping; complete proofs appear in Appendix~\ref{sec:app-quantum}.

\subsection{Finite-precision realization, exact dyadic retraction, dense \texorpdfstring{$\mathrm{NC}/\mathrm{FNC}$}{NC/FNC}, and value compression}

Implementing Resolvent Causal MMW in deterministic polynomial space or logspace-uniform parallel circuits (\Cref{thm:finite-prec,thm:dense-comb}) requires controlling both spectral conditioning and exact feasibility of the output Choi tables. Along any branch of the recursion tree, sibling iterations restart from bounded scores, so the spectral floor $\lambda_i=\lambda_{\min}(P_i)$ loses only a bounded number of bits per ancestor edge (never squaring across siblings). Consequently, every matrix square root, inverse square root, and Sylvester inversion $\mathrm{vec}\,F=(I\otimes U+U^{\mathsf T}\otimes I)^{-1}\mathrm{vec}(2V)$ acts on well-conditioned positive-definite inputs inside $[2^{-Q},2^Q]$, while every matrix exponential acts on Hermitian score matrices of bounded operator norm (with perturbation amplification at most $e^{H+1}$ at norm ceiling $H=2+\max_B T_B$). Newton--Schulz iterations for roots and inverse roots, truncated Taylor series for exponentials, and balanced fixed-point arithmetic evaluate the root value within $\varepsilon+\tau$ in space $(n+\Pi)^{O(1)}$ (\Cref{thm:finite-prec}), establishing~\eqref{eq:thmA-collapse} for all constant $k\ge 2$ together with \Cref{thm:one-round-hard}.

To output \emph{exactly feasible dyadic} strategies in~\eqref{eq:thmA-search} without introducing odd denominators when answer dimensions $a_i$ are not powers of two, we mix the ideal mean prefixes with $I/A_{\le i}$ at dyadic weight $\theta_o=\beta/8$ (installing a spectral floor $\theta_o/A_{\le i}$), compute Hermitian dyadic approximations $\mathsf Y_i$ to precision $\zeta$, and apply the exact arithmetic retraction from $\widetilde P_0=1$:
\begin{equation}\label{eq:dyadic-retract}
    \widetilde P_i = \mathsf Y_i + \bigl(\widetilde P_{i-1}\otimes I_{X_i}-\cM_i\mathsf Y_i\bigr)\otimes D_i^{\mathrm{ans}},
\end{equation}
where $D_i^{\mathrm{ans}}$ is diagonal of trace~$1$ with dyadic entries $1/l_i$ and $1/(2l_i)$ for $l_i=2^{\lfloor\log a_i\rfloor}$ (satisfying $a_i\|D_i^{\mathrm{ans}}\|\le 2$, and reducing to $I/a_i$ for power-of-two ports). The trace equalities~\eqref{eq:choi-prefix} hold identically, while $\|\widetilde P_i-P_i^*\|\le 3i\zeta\le\theta_o/(2A_{\le r})$ preserves strict positivity and limits payoff distortion to $\theta_o/2$.

For dense legal referee tables $(D_i,L)$ of total bit length $M$ with $n_0=\lceil\log(M+2)\rceil$ and fixed rational $c=u/v\ge 0$, computing the minimal integer $k\ge 0$ with $2^{kv}\ge n_0^u$ in logspace produces a dyadic accuracy parameter $\beta=2^{-\lceil c\log_2 n_0\rceil}\in(n_0^{-c}/2,n_0^{-c}]$, keeping singleton-block leaf count $\Pi=O_r(n_0^{(1+2c)r})$ and all fixed-point word widths polylogarithmic in $M$. Carry-save three-to-two compression and parallel Newton reciprocal iterations then place decision in logspace-uniform $\mathrm{NC}$ and exact dyadic search in logspace-uniform $\mathrm{FNC}$ with depth $O_{r,c,d}((\log M)^{2+(1+2c)r})$ (\Cref{thm:dense-comb}), generalizing parallel positive LP/SDP solvers~\cite{LubyNisan1993,JainYao2011,PengTZ2016} to exact equality-constrained two-player causal combs.

Finally, \Cref{thm:one-round-comp} proves that every constant-round family admits a polynomial-time uniform one-round classical referee preserving game values within any inverse-polynomial $\gamma>0$: for a dyadic grid size $M\ge 3/g$, the referee samples a disclosed index $j\in\{1,\ldots,M\}$ and invokes the one-round $\mathrm{PSPACE}$ test of \Cref{thm:one-round-hard} for the predicate $j\le\lfloor Mb\rfloor$, where $b$ is the deterministic clipped dyadic value estimate from \Cref{thm:finite-prec}. As we contrast in Section~\ref{sec:obstructions}, this global value compression neither translates individual strategies nor preserves arbitrary later payoffs. All bit-precision and parallel circuit proofs are given in Appendix~\ref{sec:app-quantum}.

\subsection{Eliminating question-dimension dependence: CQ-QRG and smooth dyadic spectral decomposition}

In \Cref{thm:quad-mmw}, the log-dimension factor $\ell_i=1+\lceil\log N_i\rceil$ grows linearly with the number of question qubits, preventing $\mathrm{PSPACE}$ bounds when $r=\omega(1)$ and questions have polynomial length. When questions are genuinely classical---meaning each transmitted question register is decohered relative to all other accessible systems, rather than merely having a diagonal marginal as in half of a Bell pair---dephasing question legs block-diagonalizes every strategy into private question histories $P_i=\bigoplus_{h=px} P_i[h]$ (\Cref{thm:cq-qrg} in Appendix~\ref{sec:app-coherent}). Running separate local MMW updates per history block removes question dimensions entirely from the iteration count $T_i^{\mathrm{cq}}$, placing $\mathrm{CQ\text{-}QRG}$ with polynomial-bit questions, polylogarithmic-qubit answers, and $r=O(\log n/\log\log n)$ rounds in $\mathrm{PSPACE}$.

For fully \emph{coherent} quantum questions, block-diagonalization fails. A natural attempt is to center MMW at a regularized prior $\sigma_\delta=((1-\delta)\omega+\delta I/d)\otimes I_A/a$ matching the current marginal $\omega$ and shift the certificate by a scalar $hI$. \Cref{prop:scalar-obstr} (Appendix~\ref{sec:app-coherent}) demonstrates that this fails completely: there exists a polynomial-time uniform two-round family with qubit answers and a legal deviation $z'$ of relative entropy $\Omega(\log\dim X_2)$ from $\sigma_\delta$ for which \emph{no} scalar shift on the trajectory satisfies~\eqref{eq:rcmmw-inv} whenever $10^4\le T\le 10^{-9}\ln(\dim X_2/2)$.

We eliminate question-dimension dependence for coherent questions by replacing the scalar shift with a \emph{smooth dyadic spectral decomposition} of the residual operator $X=\bar H-(\mu+\alpha)I$ (Appendix~\ref{sec:app-coherent}). Initializing MMW with the iterated-root prior $J_0=N_0(\sigma^{1/N_0}-I)$ ($\sigma=\omega\otimes I_A/a$, avoiding matrix logarithms), \Cref{lem:weighted-regret} establishes the weighted regret inequality
\begin{equation}\label{eq:weighted-regret}
    0\preceq P\preceq C_*\sigma \implies \Tr(XP)\le \alpha/8, \qquad C_* = 16a^2 2^L,
\end{equation}
at an iteration count $T_i^{\mathrm{coh}}=O((r/\varepsilon)^6(1+\log a_i^*+\log(r/\varepsilon))^2)$ that is completely independent of $\dim X_i$. Using a known spectral floor $2^{-M}I\preceq\omega\preceq I$, \Cref{lem:dyadic-windows} constructs a smooth rational partition of unity $Q_j=q_j(\omega)$ from $\phi_j(x)=x^2/(x^2+2^{-2j})$ ($q_j=\phi_j-\phi_{j-1}$ for $0<j<M$) satisfying $\|\omega Q_j\|\le 2\cdot 2^{-j}$ and $\sum_j 2^{-j}Q_j\preceq 4\omega$, and groups adjacent scales into overlapping windows $W_l=\sum_{l\le j<l+L} Q_j$ with $V_l=\sqrt{W_l}$ (illustrated in \Cref{fig:spectral-obstructions}(a)).

\paragraph{Proof strategy for \Cref{lem:weighted-regret,lem:dyadic-windows,lem:window-corr,lem:far-coh,thm:coh-rec,cor:coh-pspace}.}
To lift~\eqref{eq:weighted-regret} into an unrestricted operator upper bound $X\preceq C_{\mathrm{loc}}\otimes I_A$ with $\Tr(\omega C_{\mathrm{loc}})\le 5\alpha/8$, we split $X$ into three parts:
\begin{enumerate}
    \item \emph{Within-window terms (\Cref{lem:window-corr}):} Smoothing the positive parts of $Y_l=V_l X V_l$ and applying partial-trace domination produces $C_{\mathrm{win}}=\frac{a}{L}\sum_l V_l(\Tr_A J_l^+)V_l$ dominating $L^{-1}\sum_l W_l X W_l$. Because $\|\omega W_l\|\le 4\cdot 2^{-l}$ and $\sum_l 2^{-l}W_l\preceq 4\cdot 2^L\omega$, the unsmoothed cost equals $\Tr(XP_{\mathrm{win}})$ for a single positive test $P_{\mathrm{win}}\preceq (C_*/L)\sigma$, bounded directly by~\eqref{eq:weighted-regret} to give $\Tr(\omega C_{\mathrm{win}})\le\alpha/4$.
    \item \emph{Nearby cross-band terms (\Cref{lem:window-corr}):} Expanding $X-L^{-1}\sum_l W_l X W_l=\sum_{s=1}^M \nu_s(B_s+B_s^*)$ ($\nu_s=\min(1,s/L)$, $B_s=\sum_k Q_k X Q_{k+s}$) yields $\|B_s\|\le U$; choosing window width $L=\lceil 4Up_0(p_0+1)/\alpha\rceil$ bounds the entire band neighborhood $1\le s\le p_0$ in operator norm by $\alpha/4$.
    \item \emph{Distant cross-band coherences (\Cref{lem:far-coh}):} For $s>p_0$ and $j=k+s$, completing the square asymmetrically with the \emph{larger} index $j$ (smaller $\omega$-weight) on the outside,
    \begin{equation}\label{eq:distant-square}
        Q_k X Q_j + Q_j X Q_k \preceq \delta_s Q_k + \delta_s^{-1} Q_j X Q_k X Q_j \qquad (\delta_s = U 2^{-\lfloor s/2\rfloor}),
    \end{equation}
    places $\|\omega Q_j^2\|\le 2\cdot 2^{-j}$ outside the trace while $\sum_k 2^{-k}\Tr_E Q_k\le 4$ absorbs the dimension, yielding $\Tr(\omega C_{\mathrm{far}})\le 27a^2 U 2^{-m_0}\le\alpha/8$.
\end{enumerate}
Setting $C_{\mathrm{loc}}=C_{\mathrm{win}}+(\alpha/4)I+C_{\mathrm{far}}$ closes the recursion without any spectral restriction on deviations. While trace one forces $M+1\ge 1+\log d$ spectral bands (and $\|C_{\mathrm{far}}\|$ can scale as $\Omega(\sqrt d)$, capped at $K$ by the subsequent resolvent), the iteration count $T_i^{\mathrm{coh}}$ and weighted cost $5\alpha/8$ remain independent of question dimension. Tracking the ancestor spectral floor $-\log\lambda_i\le 8(u+1)(2^i-1)$ ensures $M=O(u\Pi_r)$ stays polynomial whenever $\Pi_r=\prod_i T_i^{\mathrm{coh}}=n^{O(1)}$, yielding \Cref{thm:coh-rec} and \Cref{cor:coh-pspace} (full proofs in Appendix~\ref{sec:app-coherent}).

\subsection{Full-spectrum round-by-round alternation}

Chandra, Kozen, and Stockmeyer~\cite{CKS1981} linked alternating polynomial time to $\mathrm{PSPACE}$ and alternating polynomial space to $\mathrm{EXP}$, but neither endpoint yields a simultaneous time-space characterization for intermediate round counts. \Cref{thm:full-spectrum} (Appendix~\ref{sec:app-spectrum}) closes the entire spectrum: for every polynomial-time constructible $1\le r(n)\le n^{O(1)}$, classical and quantum $r$-round refereed games coincide round by round and equal $\mathrm{ATISP}(n^{O(r(n))},n^{O(1)})$ (and likewise for promise problems), with a single fixed space exponent independent of $r(n)$.

\paragraph{Proof strategy for \Cref{lem:bit-circuit,lem:spot-check,lem:adj-layer,thm:full-spectrum}.}
For the upper bound (\Cref{lem:bit-circuit}), we instantiate the quartic smooth-sign recursion with $\varepsilon=\tau=1/24$, so $\log R=O(r\log n)$ and the ancestor spectral floor remains $O(ru)$ bits. Approximating each gate from the fixed finite unitary set by rational Gram--Schmidt orthogonalization to error $<1/(1000(g+1))$ preserves the game value within $2/1000$ while permitting exact circuit-internal generation of normalized entries. Expanding every Newton--Schulz, Taylor, and balanced-sum stage into bit-level arithmetic produces polynomial-space uniform fan-in-$2$ Boolean circuits of size $2^{n^{O(1)}}$ and depth $\Delta\le\poly(n)R^8\le n^{O(r)}$ whose gate addresses fit in $n^{O(1)}$ bits. An alternating Turing machine evaluates the output gate in time $n^{O(r)}$ and space $n^{O(1)}$ by maintaining only the current $(v,\beta,t)$ triple, existentially guessing the canonical gate descriptor and predecessor values, and universally branching into one $\mathrm{PSPACE}=\mathrm{AP}$ descriptor verification and one recursive branch per predecessor.

For the converse (\Cref{lem:spot-check,lem:adj-layer,thm:full-spectrum}), encode an alternating machine of time $T=n^{cr}$ and space $d=\poly(n)$ into Boolean step records $V_0,\ldots,V_T$ on $d$-bit addresses with multilinear extensions $f_t(z)$ over $\FF_{q_f}$. For $r\le 4$, the one-round protocol of \Cref{thm:one-round-hard} decides the clocked tree directly in $\mathrm{PSPACE}$. For $r\ge 5$, choose branching factor $m=n^{8c}$ so $h_s=\lceil\log_m T\rceil=\lceil r/8\rceil$. In $2h_s$ rounds of \emph{private spot-checking} (\Cref{lem:spot-check}), the referee repeatedly partitions the disputed time interval into $m$ subintervals, queries each player privately on $K_s$ uniform points at every internal boundary, reserves one hidden point-value pair per list, and cross-checks the remaining $K_s-1$ points to pinpoint a single adjacent-layer dispute $[L,L+1]$ while keeping the honest player's reserved record uniformly random even conditional on adaptive choices of $L$.

Three final rounds (\Cref{lem:adj-layer}) then verify the degree-$2$ multilinear wiring sum $f_{L+1}(u)=\sum_{i,j,k\in\{0,1\}^d}\chi_u(i)\sum_\theta \widetilde W_\theta(i,j,k)P_\theta(f_L(j),f_L(k))$ via a parallelized private-edge chain (using the characteristic-$2$ root substitution $p(X)=b_P X$ so $p(0)+p(1)=b_P$), collect identical terminal requests for $\widetilde W_\theta$ and $f_L$, and resolve the first discrepancy either via the reserved-point line test of \Cref{lem:spot-check} or a one-round $\mathrm{PSPACE}$ bit test. Total rounds are at most $2\lceil r/8\rceil+3\le r$ for all $r\ge 5$, matching~\eqref{eq:thmA-spectrum}. Complete proofs appear in Appendix~\ref{sec:app-spectrum}.

\section{Indefinite Causal Order: Closed Bipartite Process-Matrix and Quantum Switch Games}\label{sec:ico}

Quantum theory permits higher-order causal structures in which local laboratories obey standard quantum mechanics without sitting in any fixed or classically controlled global order~\cite{OCB2012,Chiribella2013Switch,Araujo2015,Wechs2021}. While recent work has examined query complexity~\cite{AbbottMP2025} and single-party computation~\cite{Shmueli2026} with indefinite causal order, adversarial two-player games in this regime pose a sharp operator-theoretic challenge: the causal normalization weights themselves depend on the opponent's \emph{future} actions.

\subsection{Closed bipartite normalization and two structural obstructions}

Let Alice and Bob possess $k\ge 1$ and $l\ge 1$ local slots, respectively, with deterministic local memory combs $P\in\mathrm{Comb}_A(k)$ on $\cU_k=X_1A_1\cdots X_kA_k$ and $Q\in\mathrm{Comb}_B(l)$ on $\cV_l=Y_1B_1\cdots Y_lB_l$ defined by~\eqref{eq:choi-prefix} (putting $c_i=\prod_{p\le i}x_p$, $d_i=\prod_{p\le i}a_p$, and $c_h^B,d_h^B$ analogously). A \emph{closed bipartite process-matrix game} consists of positive semidefinite operators $0\preceq L\preceq W$ on $\cU_k\otimes\cV_l$ obeying the closed normalization condition
\begin{equation}\label{eq:ico-norm}
    \Tr\bigl[W(P\otimes Q)\bigr] = 1 \qquad
    \text{for all } P\in\mathrm{Comb}_A(k),\ Q\in\mathrm{Comb}_B(l).
\end{equation}
Alice maximizes $u(P,Q)=\langle L,P\otimes Q\rangle$ and Bob maximizes $1-u$ with effect $W-L$. In particular, every closed dynamically ordered circuit---including the Quantum Switch with private ports---satisfies~\eqref{eq:ico-norm} with $W=C^*C$ and $L=C^*HC$, provided no strategy-dependent postselection occurs.

Two elementary obstructions (proved in Appendix~\ref{sec:app-ico}) show why definite-order causal MMW cannot be imported directly into~\eqref{eq:ico-norm}:
\begin{itemize}
    \item \emph{Failure of party grouping (\Cref{prop:lugano}).} Normalization against independent parties need not survive grouping two parties into one laboratory with private memory. For the tripartite classical binary Lugano process of Baumeler, Feix, and Wolf~\cite{BFW2014Lugano}, merging the first two parties allows the second output $b$ to depend on the first input $x$, yielding total probability mass $0$ on $32$ and mass $2$ on $32$ of the $256$ deterministic triples. Validity under the specified bipartition~\eqref{eq:ico-norm} is therefore a substantive physical hypothesis.
    \item \emph{Failure of common opponent-prefix tests (\Cref{prop:common-test}).} Regularizing via $W_*=\tfrac12(W+I_{\cU_k}/c_k\otimes I_{\cV_l}/c_l^B)$, every complete Bob comb $Q$ induces a valid Alice test chain $S_i(Q)=R_i(Q)\otimes I_{A_i}$ ($\Tr_{X_i}R_i(Q)=S_{i-1}(Q)$, $S_i(Q)\succeq I/(2c_i)$, $L\star Q\preceq 2S_k(Q)$), and every complete Alice comb $P$ induces $T(P)=W_*\star P$. However, already in the one-slot Oreshkov--Costa--Brukner (OCB) process $W_o(\lambda)=\tfrac14[I+\lambda(IZZI+ZIXZ)]$~\cite{OCB2012} ($\lambda=1/\sqrt 2$, witness $\langle IZZI+ZIXZ,W/4\rangle\le 1$ on causally separable processes versus $2\lambda$ for $W_o(\lambda)$) or a balanced Quantum Switch, Bob's choice changes Alice's raw input state by $\Omega(1)$ (and dominating all switch preparations by one common state costs at least half the dimension). Appending $W_o$ or a qubit switch $W_s$ after a first slot confirms that even for product extensions $Q_2=(I_{Y_1B_1}/2)\otimes Q_{\mathrm{second}}$ whose second slot ignores slot-1 memory, no common test $S_2(Q_1)$ exists for all extensions of $Q_1$. Combining $W_o$ and $W_s$ yields an explicit two-slot benchmark $W=W_o\boxtimes W_s$, $L=\tfrac38 W+\tfrac14(W_o\,XXXX)\boxtimes J$ with exact minimax value $v=3/8$ attained by uniform combs.
\end{itemize}

\subsection{Double-resolvent weight switching and \texorpdfstring{$k=l=1$}{k=l=1} hardness}

To solve closed bipartite games when the shorter side (without loss of generality Alice, $k\le l$) has constant slot count $k=O(1)$, we replace the single causal coordinate of Section~\ref{sec:rcmmw} by a $(2k+1)$-nested recursion
\[
    \mathsf B_0,\ \mathsf A_1,\ \mathsf B_1,\ \ldots,\ \mathsf A_k,\ \mathsf B_k,
\]
with parameters $a=\varepsilon/(100(k+1))$ and $K=16(k+1)^2/a^3$. At node $\mathsf A_i$, Alice extends her prefix $P_{i-1}$ by one slot; at node $\mathsf B_j$, Bob chooses an entire $l$-slot comb $Q^j\in\mathrm{Comb}_B(l)$ simultaneously across all $l$ slots.

\paragraph{Proof strategy for \Cref{lem:ico-online,lem:ico-drift,lem:ico-switch,lem:ico-comp,thm:ico-main}.}
Four coupled operator inequalities make the $(2k+1)$-level recursion close with certificate norms completely independent of $\lambda_{\min}(P_{i-1})^{-1}$ (illustrated in \Cref{fig:causal-resolvent}(b)):
\begin{enumerate}
    \item \emph{Simultaneous online solver and adjacent-step penalties (\Cref{lem:ico-online}).} At $\mathsf B_j$, let $P_p^+$ denote the depolarizing suffix extension of Alice's prefix $P_p$, and form the averaged weight $U^{(j)}=(j+1)^{-1}\sum_{p=0}^j T(P_p^+)$. Using parallel Gibbs updates across all $l$ slots coupled with a single forward sequential polar repair ($\|z_l-\hat z_l\|_1\le 2\sum_{h=1}^l\sqrt{e_h}$), Bob achieves online regret $\overline{\langle H_t,Q'-Q_t\rangle}\le a$ in $O(\ell l^4 b_0^4/a^4)$ iterations for any gains $-b_0 U^{(j)}\preceq H_t\preceq b_0 U^{(j)}$. Penalizing adjacent Bob choices via $F^j=Z_j D_\xi(E^j) Z_j$ ($Z_j=(U^{(j-1)})^{1/2}$, $E^j=Z_j(Q^j-Q^{j-1})Z_j$, $\Delta_j=\|E^j\|_1$) telescopes across the tree to guarantee simultaneously Bob's minimax bound $w-u(\widehat P,Q')\le (2k+1)a$ and tiny average step drift $\E\sum_{j=1}^k \Delta_j\le 2/K$.
    \item \emph{Contraction of Bob's drift into Alice's local weights (\Cref{lem:ico-drift}).} At a call of $\mathsf A_i$ with $M=P_{i-1}\otimes I_{X_i}$, trace-norm duality gives the contraction $\|\sqrt M(R_i(Q)-R_i(Q'))\sqrt M\|_1\le \|\sqrt{T_{i-1}}(Q-Q')\sqrt{T_{i-1}}\|_1$. Comparing Alice's fixed entry weight $R=R_i(Q^{i-1})$ against the actual child terminal mean $R_t=R_i(\bar Q_t)$ via the two states $A_t^{\mathrm{wt}}=\sqrt M R_t\sqrt M$ and $B=\sqrt M R\sqrt M$ yields $e_{it}=\|A_t^{\mathrm{wt}}-B\|_1\le\E_t\sum_{j=i}^k j\Delta_j$, hence $\sum_{i=1}^k \E e_{it}\le 2k^2/K$.
    \item \emph{Double-resolvent weight-switching certificates (\Cref{lem:ico-switch}).} Because each child returns a certificate $G_t\succeq 0$ normalized against its own mean weight $S_t=R_t\otimes I_{A_i}$ rather than Alice's fixed entry weight $S=R\otimes I_{A_i}$, we define the congruence and positive error operators
    \begin{equation}\label{eq:ico-switch}
        V_t = M^{-1/2}B^{1/2}(A_t^{\mathrm{wt}})^{-1/2}M^{1/2}, \qquad
        E'_t = M^{-1/2}\bigl(\sqrt{A_t^{\mathrm{wt}}}-\sqrt B\bigr)^2 M^{-1/2},
    \end{equation}
    which satisfy $V_t R_t V_t^* = R$, $0\preceq E'_t\preceq 2(R_t+R)$, $\|E'_t\|\le 4d_{i-1}$, and $\langle M,E'_t\rangle\le e_{it}$. Setting $V_t^\uparrow=V_t\otimes I_{A_i}$ and feeding $H_t=V_t^\uparrow F_a(G_t;S_t)(V_t^\uparrow)^*\preceq S/a$ into Alice's local smooth-sign MMW loop yields $D\otimes I_{A_i}\succeq\overline{F_a(H_t;S)}=\overline{V_t^\uparrow F_{2a}(G_t;S_t)(V_t^\uparrow)^*}$ by congruence covariance and resolvent composition. Applying operator Young's inequality in both directions transfers $F_a(G_t;S_t)$ into $S$-coordinates and $F_{2a}(G_t;S_t)$ back out, so returning $C_*=(1+a)D+\frac{1+1/a}{2a}\overline{E'_t}$ and $G_{\mathrm{out}}=\Tr_{X_i}C_*$ preserves operator domination $C_*\otimes I_{A_i}\succeq\overline{F_{2a}(G_t;S_t)}$ against \emph{every} deviation while bounding the played-prefix pairing by $\langle G_{\mathrm{out}},P_{i-1}\rangle\le(1+a)^2\overline{\langle G_t,P_{it}\rangle}+6a+5a^{-2}\overline{e_{it}}$. Tracing $D$ and $E'_t$ yields the explicit operator norm ceiling
    \begin{equation}\label{eq:ico-norm-bound}
        \|G_{\mathrm{out}}\| \le d_{i-1}\Bigl[(1+a)(3/a+2a) + \frac{2(1+1/a)}{a}\Bigr],
    \end{equation}
    completely free of $\lambda_{\min}(P_{i-1})^{-1}$.
    \item \emph{Recursive comparison, finite precision, and $k=l=1$ hardness (\Cref{lem:ico-comp,thm:ico-main}).} Joint concavity and partial-trace monotonicity of $F_s(\cdot;\cdot)$ close the deviation invariant $\langle F_s(G;S_j(\bar Q)),P'_j\rangle\ge u(P',\bar Q)/[1+2(s+2(k-j)a)]$ across both Bob averages and Alice switches, delivering saddle gap at most $(24k+1)a<\varepsilon/2$ with leaf count $\Pi=T_A^k T_B^{k+1}$ polynomial in $\ell,l,1/\varepsilon$ for constant $k$. Ancestor-only spectral floors, Newton--Schulz fixed-point arithmetic, and exact rational retraction~\eqref{eq:ico-exact} (dyadic for power-of-two ports) establish \Cref{thm:B}(ii) and~(iv). For \Cref{thm:B}(iii), embedding the amplified one-round private-question game $(W_{\mathrm{priv}},L_{\mathrm{priv}})$ into a coherent Quantum Switch with private ports and interference readout $L=\tfrac78 L_0+\tfrac18 L_+$ preserves a strict gap $[17/80,63/80]$ with genuine control interference; separately, tensoring $(W_{\mathrm{priv}},L_{\mathrm{priv}})$ with $W_{\mathrm{OCB}}=W_o(2/3)$ (witness $4/3>1$) preserves exact minimax value and closed normalization while ruling out causal separability. Because hardness is imported from the private-question embedding, these reductions classify closed bipartite ICO games without claiming an ICO-driven computational advantage. Full proofs appear in Appendix~\ref{sec:app-ico}.
\end{enumerate}

\section{Operator-Algebraic Rigidity and Higher-Order Quantum Information}\label{sec:rigidity-qi}

\subsection{Finite-dimensional \texorpdfstring{$C^*$}{C*}-subalgebra towers and surjective partial-trace rigidity}

The partial-trace recursion of Section~\ref{sec:rcmmw} is a special instance of a general operator-algebraic structure governed by trace-preserving Umegaki conditional expectations~\cite{Umegaki1954,Takesaki1972}. Equip every finite-dimensional algebra with the ambient unnormalized matrix trace (including direct-sum multiplicities). A trace-preserving conditional expectation $E:\cB\to\cM$ onto a unital $C^*$-subalgebra $\cM\subseteq\cB\subseteq\cB(\cH)$ is the trace-orthogonal projection; it is completely positive, its trace adjoint is the inclusion $\cM\hookrightarrow\cB$, and it obeys the bimodule identity $E(CZD)=CE(Z)D$ for all $C,D\in\cM$.

For each player, consider a tower $\cB_0=\CC$ and finite-dimensional unital inclusions $\cM_i\subseteq\cB_i\subseteq\cB(\cH_i)$ together with completely positive parent maps $\cL_i:\cB_{i-1}\to\cM_i$. Legal strategy prefixes satisfy $P_0=1$, $P_i\in\cB_i^+$, and $E_i(P_i)=\cL_i(P_{i-1})$. Causal normalization consists of positive operators $W_i$ in the product of the two marginal algebras with $W_0=1$, $(\cL_{i,Y}^*\otimes\cL_{i,N}^*)W_i=W_{i-1}$, and $0\preceq L\preceq W_r$, accompanied by faithful reference weights $S_i^{\mathrm{ref}}\in\cM_i$ ($\cL_i^* S_i^{\mathrm{ref}}=S_{i-1}^{\mathrm{ref}}$). Projecting an arbitrary ambient payoff $L$ onto $\cB_{r,Y}\otimes\cB_{r,N}$ via the product conditional expectation $\Pi_Y\otimes\Pi_N$ fixes $W_r$, preserves $0\preceq L'\preceq W_r$, and leaves every legal pairing invariant. This abstraction immediately encompasses adaptive classical-quantum instruments with branch-dependent port dimensions as well as compact-group-equivariant quantum networks restricted to fixed-point subalgebras.

At the core of \Cref{thm:cstar-towers} lies the sharp uniform equal-mass resolvent repair problem: given $z\in\cB^+$ with $m=E(z)$ and a target $\rho\in\cM^+$ of equal trace, find $\hat z\in\cB^+$ with $E(\hat z)=\rho$ satisfying
\begin{equation}\label{eq:abstract-repair}
    \langle f_a(G),z\rangle \le \langle G,\hat z\rangle + \frac{C}{a}\|m-\rho\|_1
    \qquad (G\succeq 0,\ a>0).
\end{equation}
If additive slack in $\cM$ is permitted, setting $A=\rho+(m-\rho)_+\succeq m,\rho$ and $B=\sqrt\rho\,A^{-1/2}\in\cM$ yields the exact repair $\hat z = BzB^* + (\rho - BmB^*)\in\cB^+$, whose variational cost is bounded by
\begin{equation}\label{eq:half-repair}
    \|(I-B)\sqrt m\|_2^2 \le \|(I-B)\sqrt A\|_2^2 = \|\sqrt A-\sqrt\rho\|_2^2
    \le \Tr(A-\rho) = \tfrac12\|m-\rho\|_1,
\end{equation}
yielding the optimal constant $C=1/2$ (attained already on the identity expectation for two orthogonal pure states). By contrast, restricting to the pure Petz sandwich $\hat z = (\sqrt\rho\,m^{-1/2})z(m^{-1/2}\sqrt\rho)$ ($m\succ 0$)~\cite{Petz1986,Petz1988,PowersStormer1970} yields the strictly larger optimal constant $C=1$, attained asymptotically along the family $p=(1-u-u^3,u,u^3)$, $q=(1-u-u^3,u^3,u)$ with $E(Z)=\Tr_2(Z)\otimes I/3$.

To classify \emph{arbitrary} finite-dimensional CPTP maps $M:\cB(\cH)\to\cB(\mathcal K)$ beyond conditional expectations, define $C_*(M)$ as the infimum of constants $C$ such that~\eqref{eq:abstract-repair} (with $m=Mz$, $M\hat z=\rho$) holds uniformly for all $z\succeq 0$, all attainable $\rho\in M(\cB(\cH)^+)$ of arbitrary mass, all $a>0$, and all $G\succeq 0$. Taking $\rho=0$ and $G=tI$ forces $C_*(M)\ge 1$. Let $S=M^*(\mathrm{Herm}(\mathcal K))$ and define the support-domination parameter
\begin{equation}\label{eq:kappa-S}
    \kappa(S) = \sup_{0\ne W\in S,\ W\succeq 0}
    \min\bigl\{\lambda : P_W\preceq B\preceq \lambda P_W,\ B\in S\bigr\},
\end{equation}
where $P_W$ is the support projection of $W$. \Cref{thm:converse-repair} proves $C_*(M)<\infty\iff\kappa(S)<\infty$, and \Cref{cor:pt-rigidity} establishes \emph{Surjective Partial-Trace Rigidity}: for any CPTP map $M$ linearly surjective onto $\cB(\mathcal K)$, $C_*(M)=1$ holds if and only if $M(X)=\Tr_F(U^*XU)$ for some finite-dimensional $F$ and unitary $U:\mathcal K\otimes F\to\cH$.

\paragraph{Proof strategy for \Cref{thm:cstar-towers,thm:converse-repair,cor:pt-rigidity}.}
The recursion of \Cref{thm:cstar-towers} mirrors Section~\ref{sec:rcmmw} using $S_i=(W_i\star Q_i+S_i^{\mathrm{ref}})/2\in\cM_i$, $\cT_i(Y)=\sqrt{S_i}\cL_i(Y)\sqrt{S_i}$, and $\Phi_i(F)=S_{i-1}^{-1/2}\cT_i^*(F)S_{i-1}^{-1/2}$, relying on bimodularity so functional calculus keeps all scores and repairs inside $\cB_i$. For \Cref{thm:converse-repair}, fiber duality over the compact set $\{w\succeq 0:Mw=\rho\}$ together with convex-concave minimax reduces uniform repair at constant $C$ to the operator sandwich condition: for every $0\preceq W\in S$, there exists $Y=Y^*$ with $\|Y\|\le C$ and $f_1(W)\preceq M^*Y\preceq W$. Applying this to $tW$ as $t\to\infty$ immediately forces $\kappa(S)\le C$. Conversely, when $\kappa=\kappa(S)<\infty$, rank induction using the Schur-complement inequality $f_1(W)\preceq tB + f_{1/\kappa}(W-tB)$ (where $P_W\preceq B\preceq\kappa P_W$ and $t$ is the minimal eigenvalue of $B^{-1/2}WB^{-1/2}$ on $P_W$) constructs the required uniform sandwich in $S$.

For surjective partial-trace rigidity (\Cref{cor:pt-rigidity}), surjectivity renders $\Psi=M^*$ injective. At $C_*=1$, the $t\to\infty$ limit puts every support projection---and by peeling off maximal eigenvalues, every spectral projection---of every element of $S$ inside $S$, with preimage satisfying $0\preceq \Psi^{-1}(P)\preceq I$. Hence $\Psi^{-1}$ is a projection-preserving order isomorphism on $S$. In a Stinespring dilation $\Psi(A)=V^*(A\otimes I)V$, the identity $\Psi(P^2)=\Psi(P)^2$ forces $(I-VV^*)(P\otimes I)V=0$ for every projection $P\in\cB(\mathcal K)$, so the range projection $VV^*$ lies in the commutant $I\otimes\cB(F_0)$, identifying the range as $\mathcal K\otimes F$ and $M$ as $\Tr_F(U^*\cdot U)$. All three hypotheses are essential: diagonal pinching achieves $C_*=1$ without surjectivity, matrix transposition achieves $C_*=1$ without complete positivity, and the depolarizing channel $pX+(1-p)\Tr(X)I/d$ ($0<p<1$, $d\ge 2$) is surjective and CPTP with finite $C_*\ge [1-(1-p)/d]/p>1$. Complete proofs appear in Appendix~\ref{sec:app-qi-obs}.

\subsection{Higher-order comb synthesis, non-Markovian storage, statistical deficiency, and adversarial metrology}

Returning to quantum combs and adversarial quantum information, Resolvent Causal MMW yields tight complexity classifications and exact value identities across four foundational tasks (full proofs in Appendix~\ref{sec:app-qi-obs}):

\begin{itemize}
    \item \emph{Optimal $k$-slot comb-norm synthesis (\Cref{lem:comb-minimax,thm:comb-synth}).} Higher-order quantum networks and supermaps~\cite{Chiribella2008,Chiribella2009,Quintino2019} are operationally compared by the strategy distance $\|R-T\|_{\diamond,k}=2\max_D\langle D,R-T\rangle$~\cite{Gutoski2012,Watrous2009}. For a physical supermap $\cM$ with open Choi matrix $H$ and a compatible target comb $T$, the full-transpose identity $\langle D,\cM(P)\rangle = \langle H^{\mathsf T},P\otimes Q_0\rangle$ transforms $\Delta_k(\cM,T)=\inf_{P\in\mathrm{Comb}(k)}\|\cM(P)-T\|_{\diamond,k}$ into an equal-prior two-comb discrimination game of value $v$, while Slater strong duality over tester effects gives $\Delta_k=4v-2=2t_*$ (\Cref{lem:comb-minimax}). Applying \Cref{thm:finite-prec,thm:dense-comb} with rank-one dyadic retraction $|0\rangle\langle 0|_{A_i}$ (avoiding division by arbitrary rectangular dimensions $a_i$) yields $\mathrm{PromisePSPACE}$-completeness for every fixed $k\ge 1$, dense $\mathrm{NC}$ decision, and dense $\mathrm{FNC}$ exact dyadic synthesis (\Cref{thm:comb-synth}).

    \item \emph{Two-step adaptive quantum error correction (\Cref{thm:adaptive-qec}).} Extending code and recovery optimization~\cite{ReimpellWerner2005,FletcherShorWin2007} to adaptive multi-slot recovery under controllable non-Markovian noise, we embed a total $\mathrm{PSPACE}=\mathrm{IP}=\mathrm{QIP}(3)$ verifier~\cite{Shamir1992,KitaevWatrous2000} into a two-slot noise comb that releases a stored logical qubit intact on acceptance and applies Pauli $X$ on rejection (giving diamond distance $2(1-p)$ from ideal storage), proving $\mathrm{PromisePSPACE}$-hardness. Padding the first slot with $B+\lceil\log_q D\rceil$ maximally entangled pairs of local dimension $q$ forces every controller with only classical inter-slot memory into Schmidt rank at most $D$ against the retained references, yielding acceptance $p\le D/L\le q^{-B}$ and unavoidable distance at least $2(1-q^{-B})$ even when coherent private memory achieves arbitrarily small error.

    \item \emph{Classical and quantum Blackwell--Le Cam statistical deficiency (\Cref{thm:deficiency} and \Cref{rem:single-prover-def}).} Comparing two classical or quantum experiments $\{A_x\},\{T_x\}$ via the directed deficiency $\delta(A,T)=\inf_K\sup_x \tfrac12\|K(A_x)-T_x\|_1$~\cite{Blackwell1951,Blackwell1953,LeCam1964,Shmaya2005,Buscemi2012,Jencova2021} introduces an outer minimization over a common simulator $K$ beyond single-prover circuit distinguishability~\cite{RosgenWatrous2005}. A fixed-round discrimination game has exact value $(1+\delta)/2$, giving the $\mathrm{PromisePSPACE}$ and dense $\mathrm{NC}$ upper bounds (assembling dense quantum payoff tables in logspace-uniform $\mathrm{NC}$ via the unnormalized $\{0,1\}$-valued identity-forwarding Choi matrix $J_{\mathrm{id}}$). For hardness, reducing a constant-degree arithmetization chain to linear probability constraints tested by a binary-output postprocessing and amplifying over $h$ independent preparations with free parameter tuples $(x_1,\ldots,x_h)$ establishes $\mathrm{PromisePSPACE}$-completeness even for the zero-versus-constant Blackwell promise. As detailed in \Cref{rem:single-prover-def}, when the output dimension $d_B=\dim B$ is polynomial, large deficiency admits a direct single-prover coherent verification protocol using $L=2^{\lceil\log_2(\Lambda_0+2)\rceil}$ equiprobable fair-coin slots ($\Lambda_0=\lceil 32d_B^4/g\rceil$) and a reversible dyadic comparator achieving promise gap at least $3g/(4L)$, whereas for $b$-bit outputs the direct bound scales exponentially in $b$.

    \item \emph{Adversarial Weyl-jamming transmission and phase metrology (\Cref{thm:weyl-phase}).} Against adaptive, side-correlated noise---contrasting with asymptotic arbitrarily varying channel capacities~\cite{Ahlswede1978,ABBN2013}---full-rate entanglement transmission under product Weyl errors $W_h$ obeys the exact identity $V_{\mathrm{ent}}=V_{\mathrm{lab}}$: decoding via $W_{\hat h}^*$ gives $V_{\mathrm{ent}}\ge V_{\mathrm{lab}}$, while simulating the receiver on private fresh entangled pairs and measuring in the Bell basis $\ket{\Omega_h}=(\overline{W_h}\otimes I)\ket{\Omega}$ moves $W_h^{\mathsf T}$ onto the untouched reference and sums via Weyl twirling to a legal side-experiment strategy, giving $V_{\mathrm{lab}}\ge V_{\mathrm{ent}}$. For adversarial phase metrology with $\ell\ge 1$ interleavable queries to $\diag(1,(-1)^b e^{i\theta})$~\cite{BerryWiseman2000,DDC2017}, replacing queries by a coherent private counter turns the uniform-phase cosine score into $\operatorname{Re}(e^{i\phi}S)$ for the shift $S=\sum_{j=0}^{\ell-1}\ket{j}\bra{j+1}$, whose Hermitian part has norm $c_\ell=\cos(\frac{\pi}{\ell+2})$ and sine-amplitude eigenvectors $s_j=\sqrt{2/(\ell+2)}\sin((j+1)\pi/(\ell+2))$. Measuring $(I\pm\operatorname{Re}(e^{i\phi}S)/c_\ell)/2$ proves the upper bound, while an independent sine-amplitude probe and shifted Fourier POVM attain $V_{\mathrm{ph}}=\tfrac12+\tfrac12 c_\ell\Delta$ at every phase.
\end{itemize}

\section{Structural Optimality, Round-Compression Obstructions, and Open Problems}\label{sec:obstructions}

We complement the positive theory of \Cref{thm:A,thm:B,thm:C} with four structural sharpness and round-compression obstructions (complete proofs in Appendix~\ref{sec:app-qi-obs}), demonstrating that each architectural feature of Resolvent Causal MMW---opponent-conditioned coordinates, resolvent slope capping, history-adaptive normalizations, and non-local value compression---is quantitatively unavoidable.

\subsection{Geometric sharpness, reformulation limits, and round-compression obstructions}

\begin{enumerate}
    \item \emph{Common weights, boundary slopes, joint strong convexity, and clock conditioning (\Cref{thm:geom-obstr}).} Let $D$ be the number of forwarded basis states and $\Lambda>0$ a payoff scale, and set $s_\alpha=\frac{\Lambda^2}{4\alpha}-\alpha$ for $0<\alpha\le\Lambda/4$.
    \begin{itemize}
        \item \emph{Common weight:} Any single trace-one reference $F$ dominating all trace-one forwarded question states $R_i^\circ$ up to a factor $b$ requires $b\ge D$ (attained by $F=I/D$), whereas opponent-conditioned regularization $R_i=(R_i^\circ+I/D)/2$ pays only $2D/(D+1)$.
        \item \emph{Boundary slope:} For linear continuation objectives $\langle g,Z\rangle$ ($\|g\|_{\op}\le\Lambda$) over extensions with prescribed partial-trace marginal $\Tr_A Z=\rho$, the Bell continuation $h(t)=\Lambda(\frac12+\sqrt{t(1-t)})$ at $\rho_t=\diag(1-t,t)$ forces minimal supporting slope $s_\alpha$ at $t=0$ (and worst-case operator norm $\Theta(\Lambda^2/\alpha)$, matched by minimax with Petz repair; see \Cref{fig:spectral-obstructions}(b)).
        \item \emph{Joint strongly convex barrier:} On a $D$-branch affine cube combining forwarded basis questions with the Bell continuation, any regularizer of range $R$ that is $1$-strongly convex in a single norm whose dual norm bounds every branch's additive-$\alpha$ boundary support by $L$ satisfies
        \begin{equation}\label{eq:joint-RL2}
            R L^2 \ge \frac{D}{8}\,s_\alpha^2 \qquad (0<\alpha\le\Lambda/4),
        \end{equation}
        with equality attained on the Euclidean branch cube.
        \item \emph{False clock propagation:} For an inconsistent identity-propagation clock of length $T$ with orthogonal endpoints $\ket{0},\ket{1}$ under global state normalization, the minimum possible maximum local rejection probability scales as $\Theta(T^{-3})$ (with the optimal asymptotic $\Theta(T^{-3})$ order attained by sine amplitudes $a_t=\sqrt{2/(T+1)}\sin(\pi t/(2T))$, \Cref{fig:spectral-obstructions}(b)), the sum of test projectors has condition number $\Theta(T^2)$, and resolving the local gap from the optimal score alone on a nearest-rounded fixed-point grid requires at least $3\log T-O(1)$ fractional bits.
    \end{itemize}

    \item \emph{Limitations of positive-SDP and fixed-state reformulations (\Cref{prop:reform-limits}).} Although positive packing and covering SDPs admit fast relative-error parallel solvers~\cite{LubyNisan1993,JainYao2011,PengTZ2016}, relaxing the comb equality constraint to $(1\pm\eta)$-approximate packing/covering inequalities on a $(d+1)$-dimensional input controller admits a spurious feasible point at exact threshold $\eta=1/(2d+2)$ while losing a constant in synthesis error. Moreover, any fixed-state representation of all deterministic $d$-input binary controllers in dimension $D$ that evaluates all $d$ input tests within additive error $1/4$ using observables of norm at most $B$ satisfies $B^2\ln D\ge d/32$ (via Golden--Thompson averaging over random sign patterns), confirming why coordinates must adapt to the opponent's prefix.

    \item \emph{Payoff-oblivious local compression versus global value rounding (\Cref{thm:local-comp}).} Consider a two-round classical schedule with an $m$-bit second question ($M=2^m$). Any payoff-oblivious local transformation---fixing a one-round quantum question state, $q$-qubit answer ports, and a decoding measurement independently of the terminal payoff---that preserves the game value for every Boolean payoff within fixed additive error $\epsilon<1/4$ can require $q=\Omega_\epsilon(2^m)$ answer qubits (realized when No selects an $m$-bit index forwarded to Yes). By matrix-moment hypercontractivity on $D_z=\sum_{i=1}^M z_i D_i$ and the marginal bound $\rho_z\preceq 2^q I\otimes\omega$, every integer $k\ge 1$ obeys $((1-4\epsilon)M)^{2k}\le 2^{2q}(2kM)^k$, forcing $\max(1,q)\ge(1-4\epsilon)^2 M/8$ independently of the referee's memory size. This establishes a sharp separation from global one-round value compression (\Cref{thm:one-round-comp}), which compresses only the scalar value without transporting local strategies.

    \item \emph{Failure of competing-prover midpoint reversal (\Cref{prop:midpoint-rev}).} In single-prover quantum interactive proofs, Kitaev and Watrous's midpoint test~\cite{KitaevWatrous2000} compresses rounds by having the prover supply the midpoint state and run the first half backward. When a competing minimizing player controls the reversed register---as in a referee that adds No's $d$-level message modulo~$d$ into a private zero-initialized register $R$---delegating reversal to No with backward-branch probability $\beta$ lets No send the maximally mixed state independently, collapsing game value~$1$ to $1-\beta+\beta/d$.
\end{enumerate}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig2_spectral_obstructions.pdf}
\caption{Quantitative spectral decomposition and tight geometric obstructions. \textbf{(a)}~Smooth rational dyadic spectral filters $\phi_j(x)=x^2/(x^2+2^{-2j})$ and $q_j(x)=\phi_j(x)-\phi_{j-1}(x)$ of \Cref{lem:dyadic-windows} (shown for $M=9$ with the upper endpoint $q_0=\phi_0$ split into $q_\le=\phi_{-1}$ and $\phi_0-\phi_{-1}$, and lower endpoint $q_>=1-\phi_8$, so $q_\le+\sum_{j=0}^8 q_j+q_>=1$), together with the distant-coherence weighted trace tail $\Tr(\omega C_{\mathrm{far}})\le 27a^2 U 2^{-m_0}\le\alpha/8$ staying below budget independently of question dimension (evaluated on a separate $L=10$, $a=2$, $U=1$, $M=60$ spectrum in the inset). \textbf{(b)}~Boundary-slope geometry of the Bell continuation $h(t)=\tfrac12+\sqrt{t(1-t)}$ with sharp additive-$\alpha$ supporting tangents $h(0)+\alpha+s_\alpha t$ ($s_\alpha=\frac{1}{4\alpha}-\alpha$) at contact $t_*=4\alpha^2/(1+4\alpha^2)$, alongside the $\Theta(T^{-3})$ optimal maximum local rejection probability $p_{\min}(T)$ of the false identity-propagation clock (\Cref{thm:geom-obstr}).}\label{fig:spectral-obstructions}
\end{figure}

\subsection{Open problems}

Our results point to four concrete mathematical questions left open by the present framework:
\begin{enumerate}
    \item \emph{Strict round hierarchy and sub-multiplicative depth.} \Cref{thm:A}(iv) identifies $r(n)$-round classical and quantum refereed games with $\mathrm{ATISP}(n^{O(r(n))},n^{O(1)})$ via a recursion whose leaf count multiplies per-layer clocks $\prod_{i=1}^r T_i$. Can explicit referee circuits be exploited to beat multiplicative iteration products at growing depth, or does the round hierarchy separate strictly across superconstant schedules?
    \item \emph{Dimension-free spectral band counts for coherent questions.} In \Cref{thm:coh-rec}, smooth dyadic decomposition removes question dimension from $T_i^{\mathrm{coh}}$ and the weighted cost $\Tr(\omega C_{\mathrm{loc}})\le 5\alpha/8$, yet trace normalization still requires $M+1\ge 1+\log d$ spectral bands and allows $\|C_{\mathrm{far}}\|=\Omega(\sqrt d)$. Can coherent-question updates achieve dimension-free band counts or combine branch-dependent regularizers across levels without incurring the common-norm penalty~\eqref{eq:joint-RL2}?
    \item \emph{Multipartite indefinite causal order and genuine ICO game separations.} \Cref{thm:B} classifies closed bipartite process-matrix games whenever $\min(k,l)=O(1)$, using an embedded private-question game for one-slot hardness. Does double-resolvent weight switching extend to multipartite closed process games or bipartite games when both slot counts grow, and can causal nonseparability produce a strict complexity or resource advantage in refereed games beyond definite causal order?
    \item \emph{Infinite-dimensional von Neumann repair rigidity.} \Cref{thm:C}(i) proves $C_*(M)<\infty\iff\kappa(S)<\infty$ and surjective partial-trace rigidity $C_*(M)=1\iff M\cong\Tr_F$ in finite dimensions. Do analogous finiteness and rigidity criteria characterize normal CPTP maps between semifinite or general von Neumann algebras, and what operator-algebraic invariants govern finite intermediate constants $1<C_*(M)<\infty$?
\end{enumerate}

\appendix

\section{Classical Scalar Causal MMW and One-Round Hardness}
\label{sec:app-classical}

This appendix provides the complete proof of the classical scalar causal matrix multiplicative weights (MMW) algorithm and the self-contained one-round $\mathrm{PSPACE}$-hardness reduction against joint quantum responses, establishing the classical bounds and lower-bound endpoint of \Cref{thm:A}. Throughout, we use the notation of \Cref{sec:models}: in round $i\in\{1,\dots,r\}$, Yes and No receive questions from finite alphabets $X_i,Y_i$ of sizes $x_i,y_i$ and return answers from alphabets $A_i,B_i$ of sizes $a_i,b_i$, with $c_i=\prod_{j\le i}x_j$ for Yes (and $\prod_{j\le i}y_j$ for No).

\begin{theorem}[Scalar classical causal MMW]
\label{thm:scalar-mmw}
For $r$ actual rounds set
\begin{equation}
\label{eq:appA-cl-params}
 \ell_i^{\mathrm{cl}}=1+\lceil\log\max(a_i,b_i)\rceil,\qquad
 T_i=\left\lceil32\ell_i^{\mathrm{cl}}(r/\varepsilon)^2\right\rceil,\qquad
 H=n+\prod_{i=1}^r T_i .
\end{equation}
A deterministic scalar algorithm estimates $v$ without a promise to error $\varepsilon+\tau$ in time $2^{H^{O(1)}}$ and space $H^{O(1)}$. For each fixed referee family let $H(n)$ be the maximum of~\eqref{eq:appA-cl-params} over length-$n$ inputs at the decision parameters. The language $L$ or promise problem $\cL$ of this family has the corresponding bound
\[
\begin{aligned}
 L&\in
 \mathrm{DTISP}\big(2^{H(n)^{O(1)}},H(n)^{O(1)}\big),\\
 \cL&\in
 \mathrm{PromiseDTISP}\big(2^{H(n)^{O(1)}},H(n)^{O(1)}\big).
\end{aligned}
\]
For a fixed family the exponents are independent of the round count $r(n)$. In particular polynomial communication gives time $2^{n^{O(r)}}$ and space $n^{O(r)}$. For constant gap and polylogarithmic answer lengths the space is polynomial up to $r=O(\log n/\log\log n)$, even for polynomial-length questions.
\end{theorem}

\begin{proof}
\emph{Proof strategy.}
We represent each player's behavioral strategy by its realization-probability table and condition on the opposing player's prefix through the \emph{preceding} round to construct strictly positive causal weights $R_i$ that normalize every feasible unilateral strategy, including deviations from the first round. Running simultaneous nested scalar multiplicative-weights loops against these fixed weights propagates an upper-bound certificate $G_j$ on every complete deviation while charging per-layer regret linearly across depth. Finally, unrolling the recursion in fixed-point arithmetic and evaluating it depth first yields simultaneous time $2^{H^{O(1)}}$ and space $H^{O(1)}$.

A local Yes history just before answer $i$ is $h=(h^-,x)$, with $h^-$ the preceding list of question-answer pairs and $x\in X_i$. Let $p_i(h,a)$ be the probability of the specified answers through $a$ when the indicated questions are supplied externally. These realization probabilities satisfy exactly
\begin{equation}
\label{eq:appA-realization}
 p_0=1,\qquad p_i(h,a)\ge0,\qquad
 \sum_a p_i(h,a)=p_{i-1}(h^-).
\end{equation}
Sum out the last reply for necessity. Conversely normalize each row with positive parent and choose arbitrarily at a zero parent, whose children all vanish. Induction recovers the table. No uses a similar table $q$. Given a referee tape each compatible transcript tests separate events on independent player tapes, hence has probability $p_rq_r$. Summing and averaging gives a bilinear payoff on nonempty compact convex polytopes. Inner optima exist and are continuous by uniform continuity on the product, so outer optima exist too.

\medskip\noindent\textbf{Weights fixed by the preceding round.}
Fix $q_{i-1}$. Force the previous Yes answers in $h^-$ and let $d_i(h)$ be the probability of the specified Yes questions through $x$. Sum over referee tapes and compatible No histories with weights $q_{i-1}$ and the tape probabilities. This experiment is defined even when $p_{i-1}(h^-)=0$. Put
\[
 R_0=1,\qquad R_i(h)=\tfrac12\big(d_i(h)+1/c_i\big).
\]
On a history ending in an answer, $R_i$ ignores the last answer. Summing over $x$ removes the last question and sums out No's previous answer by~\eqref{eq:appA-realization}. The previous forced Yes answer cannot affect questions already sent. Since $x_i/c_i=1/c_{i-1}$, we obtain
\begin{equation}
\label{eq:appA-cl-weights}
 \sum_x R_i(h^-,x)=R_{i-1}(h^-),\qquad
 \sum_{h,a} R_i(h)p'_i(h,a)=1
\end{equation}
for \emph{every} feasible $p'$, by iterating~\eqref{eq:appA-realization} to the root. For No exchange the two alphabets and use $\prod_{j\le i}y_j$ in place of $c_i$.

\medskip\noindent\textbf{Simultaneous recursion.}
Put $\delta=\varepsilon/r$. A call on prefixes $p_j,q_j$ returns full extensions $\widehat p,\widehat q$, a scalar $w$ and a certificate for each side. Write $w_Y=w$, $w_N=1-w$ and use the entrywise pairing. The Yes certificate satisfies
\begin{equation}
\label{eq:appA-cl-cert}
 0\le G_j\le2R_j,\qquad
 u(p',\widehat q)\le\langle G_j,p'_j\rangle,\qquad
 \langle G_j,p_j\rangle\le w_Y+(r-j)\delta
\end{equation}
for all complete alternatives $p'$. No has the same inequalities with its own weights, $1-u(\widehat p,q')$, $q'_j,q_j$ and $w_N$. At $j=r$ return the inputs and $w=u(p,q)$. For each side $G_r(h,a)$ is the probability of the listed questions and a win when forcing its listed answers. It is bounded by $d_r(h)$, and the transcript formula gives both comparisons with equality.

At depth $i-1$ give each answer at each question history weight one, independently on both sides. Set $\eta=\delta/4$. For $t=1,\dots,T_i$, normalize each row to a distribution $\pi_t$, form
\[
 p_{i,t}(h,a)=p_{i-1}(h^-)\pi_t(a\mid h)
\]
and the corresponding No extension, and call depth $i$ once on this pair. Multiply each local weight by $1+\eta g_t(h,a)$ where $g_t=G_{i,t}/R_i$ uses that side's returned certificate. The two parent prefixes remain fixed, so each denominator is constant throughout the loop and $0\le g_t\le2$.

Bars denote iteration averages. At a fixed Yes history the total weight grows by the factor $1+\eta\sum_a\pi_t(a\mid h)g_t(h,a)$. Its final value dominates each individual weight. Comparing the products using $z-z^2/2\le\ln(1+z)\le z$ for $z\ge0$ (integrate $1-z\le1/(1+z)\le1$) gives
\[
 \max_a\bar g(h,a)
 \le \overline{\sum_a\pi_t(a\mid h)g_t(h,a)}
     +\frac{\ln a_i}{\eta T_i}+2\eta
 \le \overline{\sum_a\pi_t(a\mid h)g_t(h,a)}+\delta .
\]
Here $\ln a_i\le\ell_i^{\mathrm{cl}}$. No uses $b_i$ instead. This argument allows fully adaptive gains.

Return the separately averaged extensions, the average of $w_t$, and for Yes
\[
 G_{i-1}(h^-)=\sum_x\max_a\overline{G_{i,t}(h^-,x,a)} .
\]
The extensions retain their parent prefixes. Equation~\eqref{eq:appA-cl-weights} bounds this certificate by $2R_{i-1}$. Averaging the child deviation inequalities is valid by linearity in the opposing table. For any $p'$,~\eqref{eq:appA-realization} then bounds $\langle\bar G_i,p'_i\rangle$ by $\langle G_{i-1},p'_{i-1}\rangle$. For the current prefix multiply the regret inequality by $R_i(h)p_{i-1}(h^-)$ and sum over $h$. By~\eqref{eq:appA-realization} and~\eqref{eq:appA-cl-weights} the multipliers sum to one, hence
\[
 \langle G_{i-1},p_{i-1}\rangle
 \le\overline{\langle G_{i,t},p_{i,t}\rangle}+\delta
 \le\bar w+(r-i+1)\delta .
\]
Exchanging players gives the same proof with $1-\bar w$. This closes~\eqref{eq:appA-cl-cert}. At the root,
\[
 w-\varepsilon\le\min_{q'}u(\widehat p,q')\le v_-\le v_+
 \le\max_{p'}u(p',\widehat q)\le w+\varepsilon .
\]
Arbitrarily small real $\varepsilon>0$ force $v_-=v_+$.

\medskip\noindent\textbf{Finite precision and resources.}
Compute~\eqref{eq:appA-cl-params} by bit counting and exact integer division. Unroll the calls in execution order, processing all entries of a layer in parallel and using balanced binary trees for sums and numerical maxima. Histories, tapes and answers have polynomial-bit indices. The number of calls is at most $(r+1)\prod_i T_i$, and each local step outside its child has polynomial depth. Thus the scalar arithmetic depth $D$ is at most $n^{O(1)}\prod_i T_i$.

All exact intermediates and reciprocals of divisors have magnitude at most $2^B$ for a computable $B=H^{O(1)}$. Indeed local weights start at one and at most double per step. Their sums are at least one, $R_i\ge1/(2c_i)$, and the remaining divisors are explicit constants. Probabilities and certificates are bounded by two. Adding the index lengths for unnormalized sums, the bit lengths of constants and the possible weight doublings gives such a bound.

Within input error $2^{-B-2}$ denominators stay at least $2^{-B-1}$ in magnitude. Subtracting two quotients over a common denominator bounds the error amplification per gate by $2^b$ for $b=8(B+2)$, also sufficient for products and sums. Numerical maximum is $1$-Lipschitz in maximum norm, even at ties. Use $B+4$ integer bits, a sign and
\[
 p=(D+2)(b+2)+B+\lceil\log(1/\tau)\rceil+8
\]
fractional bits, allowing wider temporaries. Round constants as gates too. Starting at $e_0=0$, the recurrence $e_{j+1}\le2^be_j+2^{-p}$ gives $e_j\le2^{-p+j(b+1)}$ through depth $D$. This verifies the assumed neighborhood inductively and gives error below $\tau$.

Generate predecessors on demand from the nested loop indices, tape and history labels and tree intervals. Depth-first evaluation stores a constant number of fixed-point words and the address per frame, using $H^{O(1)}$ space. The binary computation tree has at most $2^{D+1}$ nodes, each using polynomial time in $H$ for local arithmetic. Polynomial-space parameter generation also fits the stated time by the configuration bound. The midpoint test proves both decision bounds.

If total communication is at most $n^\beta$ bits then $\sum_i(\ell_i^{\mathrm{cl}}-1)\le n^\beta$ because the alphabets are bit strings. Thus for $r\ge2$,
\[
 \prod_i\ell_i^{\mathrm{cl}}\le(1+n^\beta/r)^r\le(1+n^\beta/2)^r
\]
by the arithmetic-geometric mean inequality. For $r=1$ the first bound still holds. Multiply by at most $[33(r/\varepsilon)^2]^r$ to bound $\prod_i T_i$. With polylogarithmic answers and constant gap in the stated range of $r$, each $T_i$ is polylogarithmic, so $\log\prod_i T_i=O(r\log\log n)=O(\log n)$.
\end{proof}

\begin{theorem}[One-round hardness]
\label{thm:one-round-hard}
Every language in $\mathrm{PSPACE}$ and every promise problem in $\mathrm{PromisePSPACE}$ has a one-round classical private-question game with error below $1/3$. Either honest player retains its guarantee against a joint quantum response across all repetitions. The error can be reduced to any inverse polynomial with polynomial communication.
\end{theorem}

\begin{proof}
\emph{Proof strategy.}
We ask the players about opposite ends of a random polynomial identity. First, a configuration-midpoint reduction turns any polynomial-space computation into a quantified Boolean formula, which arithmetizes into a chain of low-degree univariate polynomial identities over a binary extension field $\FF_q$. Querying the two players privately on a random edge $(s,(s,z))$ of this chain yields an inverse-polynomial soundness advantage against any deviating strategy, and taking an odd majority of parallel copies amplifies the error while remaining robust against a joint quantum response because conditioning on the deviator's full question-answer transcript decouples the referee's private coins.

\medskip\noindent\textbf{Configuration midpoints.}
Fix a deterministic polynomial-space decider with a unique accepting configuration after cleanup. For promises enforce the space bound and stop after the configuration count, since a repeated configuration precludes a first halt. Encode configurations by $b=\poly(n)$ bits. A polynomial-size Boolean formula $C_0(u,v)$ checks validity and either equality or one legal move. Enumerate head positions, scanned symbols and transition rules, checking the changed cells and equality elsewhere. With fresh $b$-bit vectors at each level use
\[
 C_{j+1}(u,v)=\exists z\ \forall x',y'\,
 \left(\big[(x'=u\land y'=z)\lor(x'=z\land y'=v)\big]
             \Rightarrow C_j(x',y')\right).
\]
This asserts reachability in at most $2^{j+1}$ moves. A path splits at a midpoint into two paths of length at most $2^j$, allowing equality, and conversely the two selected paths concatenate. There is just one syntactic copy of $C_j$. Its renamed quantifiers move past the implication since their variables are absent from the antecedent and their domains are nonempty. Hence $C_b$ at the initial and accepting configurations has a polynomial-time constructible prenex form and suffices by the configuration count. Conversely one can evaluate quantified formulas in polynomial space by trying both assignments recursively. Thus truth of quantified Boolean formulas (TQBF) is $\mathrm{PSPACE}$-complete.

\medskip\noindent\textbf{A chain of polynomial identities.}
Over a binary extension field replace negation, conjunction and disjunction on the formula tree by $1-x$, $xy$ and $x+y-xy$. Linearize each variable $z$ by replacing $p(z)$ with $(1-z)p(0)+zp(1)$. Eliminate quantifiers from inside out using $p(0)p(1)$ for a universal and $p(0)+p(1)-p(0)p(1)$ for an existential, linearizing all surviving variables after each elimination. Linearization preserves Boolean values and never raises another variable's degree. The initial individual degrees are bounded by the formula size, and elimination at most doubles degrees from one to two. Thus $D=\max(2,\text{formula size})$ bounds every individual degree. For $h$ variables the list has $h+h(h+1)/2$ operations.

Reverse this list starting at the truth bit. At step $i$, a history $s$ of $i$ field challenges determines assignments to the current variables. In the polynomial just before the forward operation, fix all variables except the operated one, obtaining $p_{i,s}$ of degree at most $D$. The genuine values satisfy
\begin{equation}
\label{eq:appA-poly-chain}
 v_0=\1_{\mathrm{true}},\qquad
 v_i(s)=g_{i,s}(p_{i,s}),\qquad v_{i+1}(s,z)=p_{i,s}(z).
\end{equation}
Here $g$ uses the two endpoints as above, with the old assignment as interpolation point for a linearization. Insert or overwrite the assignment with challenge $z$. Pad the reversed list at the end to the least power of two $m\ge1$ covering it by constant polynomials, $g(p)=p(0)$ and unchanged assignments. The referee can replay the assignments, apply $g$ to supplied coefficients and evaluate the terminal $v_m$ on the original arithmetic formula in polynomial time. No intermediate multivariate expansion is needed.

Take the least $q=2^d>4mD$. The polynomial $X^q-X$ has $q$ distinct roots in a splitting field over $\FF_2$ since its derivative is $-1$. Such a field exists by successively adjoining roots via quotients by irreducible factors, which are fields by the Euclidean algorithm. Squaring permutes the roots in orbits of lengths dividing $d$. Shorter orbits cover at most $\sum_{e=1}^{\lfloor d/2\rfloor}2^e<2^d$ elements by counting roots of $X^{2^e}-X$. The root bound follows by removing linear factors. A full orbit therefore exists. The product of $X-\beta$ over that orbit has binary coefficients since squaring fixes them, and is irreducible since any binary factor vanishing at one orbit element vanishes at all. Find a degree-$d$ irreducible by testing monic binary candidates against all monic divisors of degrees one through $\lfloor d/2\rfloor$. This takes polynomial time since $q\le8mD$. Residues give the field and $d$ fair bits give an exact uniform element.

\medskip\noindent\textbf{Private edge verification.}
Sample $i$ uniformly from $0,\dots,m-1$, a uniform length-$i$ prefix $s$, an independent uniform challenge $z$ and a fair orientation. Send the following private questions:
\begin{center}
\begin{tabular}{lll}
\toprule
No receives & Yes receives & Yes wins if \\
\midrule
$s$ & $(s,z)$ & $p^N_{i,s}(z)\ne v^Y_{i+1}(s,z)$ \\
$(s,z)$ & $s$ & $p^Y_{i,s}(z)=v^N_{i+1}(s,z)$ \\
\bottomrule
\end{tabular}
\end{center}
Only the prefix and its length $j$ are visible, padded canonically to fixed width. Each reply encodes $D+1$ coefficients, so every bit string is valid. For $j<m$ take the player's scalar claim to be $g$ applied to its polynomial. At the root enforce claim one for Yes and zero for No, replacing an inconsistent polynomial by the corresponding constant \emph{before} evaluating the edge. The root operation preserves both Boolean constants. At $j=m$ ignore the reply and use $v_m$.

Let Yes be honest on true instances and No on false instances, supplying the genuine polynomials of~\eqref{eq:appA-poly-chain}. Let $e_j$ be the other player's probability of an incorrect scalar claim at a uniform length-$j$ prefix. Then $e_0=1$ and $e_m=0$. For any interior prefix the deviator sees that view with probability $q^{-j}/(2m)$ in each role, and has the same response law in both. In the parent role its answer is independent of the fresh challenge given its view. An incorrect scalar forces a different polynomial, so by the root bound the honest child wins on inequality with probability at least $(1-D/q)e_i$. As child the deviator faces a genuine parent, who wins on equality with probability $1-e_{i+1}$. These statements hold for either honest side. Its win probability is at least
\begin{equation}
\label{eq:appA-edge-advantage}
 \frac1{2m}\sum_{i=0}^{m-1}\big((1-D/q)e_i+1-e_{i+1}\big)
 \ge\frac12+\frac{1-mD/q}{2m}>\frac12+\frac3{8m}.
\end{equation}

\medskip\noindent\textbf{Parallel majority.}
Run an odd number $B$ of independent tests in one round with deterministic honest answers in each coordinate. Let $R_j$ be the referee seed in copy $j$, and $z,a$ the deviator's entire question and answer strings. Even a joint quantum operation induces a kernel $K(a\mid z)$ because all seeds giving the same $z$ prepare the same local input and the replies are measured. At positive probability this kernel cancels in conditioning, giving
\[
 \Pr(R_1=r_1,\dots,R_B=r_B\mid z,a)
 =\prod_{j=1}^B\Pr(R_j=r_j\mid z_j).
\]
Hence for fixed $z,a$ the honest wins are independent with probabilities depending only on $(z_j,a_j)$. Majority is increasing in each probability, with derivative equal to the probability of a tie among the others. A worst answer string can therefore minimize each probability separately, breaking ties deterministically from $z_j$ alone. Mixing cannot improve on this choice. After this replacement the outcomes are independent even without conditioning.

By~\eqref{eq:appA-edge-advantage} their average has expectation above $1/2+3/(8m)$ and variance at most $1/(4B)$. On a majority loss the squared deviation is at least $(3/(8m))^2$, so the loss probability is at most $16m^2/(9B)$. Take $B=8m^2+1$ for error below $1/3$, or any odd $B\ge16m^2/(9\eta_0)$ for error at most $\eta_0$. For polynomially bounded $1/\eta_0$ the least such odd $B$ keeps communication and referee time polynomial.

Presampling both questions and ignoring replies until both arrive implements the test on any fixed schedule with the requisite ports. The classical-interfaces transfer of \Cref{lem:classical-interfaces} (see also the Choi dephasing argument in the proof of \Cref{thm:finite-prec}) lifts this lower bound to quantum referees. Together with \Cref{thm:scalar-mmw} and empty-port padding, this establishes the classical equalities of \Cref{thm:A} and the corresponding quantum lower bounds.
\end{proof}

\section{Quantum Resolvent Causal MMW, Finite Precision, and Dense Parallel Minimax}
\label{sec:app-quantum}

The quantum matrix multiplicative weights (MMW) algorithm matches the classical quadratic dependence on inverse accuracy per layer. Sharing a loop across consecutive rounds gives polynomial space for polynomially many rounds with logarithmically many early answer qubits.

\subsection{Causal Choi matrices and opponent-conditioned coordinates}
\label{subsec:appB-choi}

In round $i$ Yes and No receive $X_i,Y_i$ and return $A_i,B_i$, of dimensions $x_i,y_i,a_i,b_i$. All ports have fixed bases, with dimension one for empty messages. Put
\[
\begin{gathered}
 U_i=\bigotimes_{j\le i}(X_j\otimes A_j),\quad
 V_i=\bigotimes_{j\le i}(Y_j\otimes B_j),\quad U_0=V_0=\CC,\\
 c_i=\prod_{j\le i}x_j,\quad A_{\le i}=\prod_{j\le i}a_j,\quad
 B_{\le i}=\prod_{j\le i}b_j,\quad
 N_i=\max\{\dim U_i,\dim V_i\},\quad \ell_i=1+\lceil\log N_i\rceil .
\end{gathered}
\]
Empty products are one. For No exchange registers and use $\prod_{j\le i}y_j$ for $c_i$. We use $\log=\log_2$, natural logarithm $\ln$, unnormalized partial traces, $\langle H,Z\rangle=\Tr(HZ)$ and operator, trace and Hilbert--Schmidt norms $\|\cdot\|,\|\cdot\|_1,\|\cdot\|_2$.

\begin{lemma}[Causal Choi characterization]
\label{lem:choi}
Independently initialized players with arbitrary private memory have exactly the unnormalized Choi tables on $U_i,V_i$ satisfying
\[
\begin{gathered}
 P_0=Q_0=1,\quad P_i,Q_i\succeq0,\\
 \Tr_{A_i}P_i=P_{i-1}\otimes I_{X_i},\quad
 \Tr_{B_i}Q_i=Q_{i-1}\otimes I_{Y_i}.
\end{gathered}
\]
Every table has a finite-memory realization. The sets $\cP(P_j),\cQ(Q_j)$ of complete extensions of legal prefixes are nonempty, compact and convex.
\end{lemma}

\begin{proof}
At each question port input half of a fresh pair $\sum_x\ket{x,x}$. Complete positivity gives a positive matrix on retained halves and answers. Tracing the last answer and memory gives the recursion by trace preservation. Even for infinite memory, expand only the finite ports. For channel $\cE_i$ and trace-class memory operator $M$ define
\[
 \cB_i^{x,a;x',a'}(M)
 =\bra{a}\cE_i(\ket{x}\bra{x'}\otimes M)\ket{a'} .
\]
Expansion gives $(P_i)_{hh'}=\Tr(\cB_i\cdots\cB_1(\sigma_0))$ for initial memory state $\sigma_0$ and indices specified by histories $h,h'$.

Conversely a purification of $P_{i-1}$ tensored with the new pair and a purification of $P_i$ share marginal $P_{i-1}\otimes I_{X_i}$. Projecting onto eigenvectors with positive eigenvalues and dividing by their square roots yields two orthonormal families. Match the families and enlarge the new memory to extend isometrically from old memory and input to answer and new memory. Zero modes vanish.

Each $P_i$ determines $P_{i-1}=\Tr_{X_iA_i}P_i/x_i$ and extends by fixed answers. Closed convex constraints and $\Tr P_i=c_i$ give compactness.
\end{proof}

\begin{lemma}[Referee Gram matrices and causal coordinates]
\label{lem:gram}
The referee has Gram data
\[
 W_0=1,\quad D_i\succeq0\ \text{on } U_{i-1}X_i V_{i-1}Y_i,\quad
 \Tr_{X_iY_i}D_i=W_{i-1},\quad
 W_i=D_i\otimes I_{A_iB_i},\quad 0\preceq L\preceq W_r .
\]
The win effects $L_Y=L,L_N=W_r-L$ give $u(P,Q)=\langle L,P_r\otimes Q_r\rangle$ and $1-u(P,Q)$. Every such list is realizable by unrestricted finite-dimensional referee operations. This converse imposes no gate-set, size or uniformity bound. The succinct upper bounds use only the forward direction. Round-$i$ coordinates depend on the opponent only through round $i-1$.
\end{lemma}

\begin{proof}
\emph{Proof strategy.}
Purifying all referee channels yields a sequence of Gram matrices $D_i,W_i$ whose partial traces cancel each successive isometry, expressing the acceptance probability as a bilinear Choi pairing. Contracting $D_i$ against the opponent's prefix $Q_{i-1}$ from the \emph{preceding} round and mixing with a uniform floor $I/c_i$ defines strictly positive causal weights $R_i,S_i$ together with an adjoint pair $(\Psi_i,\Phi_i)$ of CPTP and UCP maps that pull certificates back across rounds simultaneously for all deviations.

Purify the referee by retaining measurement records, discarded wires and channel environments. Indeed reshaping a positive Choi decomposition gives Kraus operators $K_j$ with $\sum K_j^*K_j=I$, so retaining $j$ gives an isometry. Let $D_i$ be the Gram matrix of referee vectors indexed by past histories and fresh questions. Summing over questions removes the latest isometry, returning $W_{i-1}$. Appending answer labels gives $W_i$. For final column map $C$ and acceptance effect $H$, set $L=C^*HC$.

Under feedback the port expansion contributes $L_{h'k',hk}(P_r)_{hh'}(Q_r)_{kk'}$ per term by independence and the two block-map traces of Lemma~\ref{lem:choi}. Summing gives $u$ without any memory truncation. Tracing answers then questions recursively gives $\langle W_i,P_i\otimes Q_i\rangle=1$. Conversely choose columns $d_{hxy}$ of Gram matrix $D_i$. The vectors $\sum_{x,y}\ket{x,y}\otimes d_{hxy}$ have Gram matrix $W_{i-1}$, defining an isometry on the preceding span, extendible with extra memory. The form $(Cv,Cw)\mapsto v^*Lw$ defines an effect on the range since $0\preceq L\preceq C^*C$.

Define $(M\star Q)_{hh'}=\sum_{kk'}M_{hk,h'k'}Q_{k'k}$, so $\langle M\star Q,Z\rangle=\langle M,Z\otimes Q\rangle$. For $Q\succeq0$ this preserves order by sandwiching with $I\otimes\sqrt Q$ before tracing. Set $S_0^\circ=S_0=Z_0=1$. Tracing $B_i$ first gives
\[
\begin{aligned}
 S_i^\circ&=W_i\star Q_i=R_i^\circ\otimes I_{A_i},\\
 R_i^\circ&=\Tr_{V_{i-1}Y_i}
 \big[D_i(I\otimes Q_{i-1}\otimes I_{Y_i})\big],\\
 R_i&=(R_i^\circ+I/c_i)/2,\quad S_i=R_i\otimes I_{A_i},\quad
 Z_i(P')=S_i^{1/2}P'_iS_i^{1/2}.
\end{aligned}
\]
Tracing $X_i$ in $R_i^\circ$ returns $S_{i-1}^\circ$. Since $x_i/c_i=1/c_{i-1}$, induction and the prefix equalities give
\[
 \Gamma_i R_i=S_{i-1},\quad R_i\succeq I/(2c_i),\quad
 S_i^\circ\preceq2S_i,\quad
 \Tr R_i^\circ=\Tr R_i=A_{\le i-1},\quad
 \langle S_i,P'_i\rangle=1
\]
for $\Gamma_i=\Tr_{X_i}$ and every legal $P'$, including deviations changing the entire past. Mixing changes only the coordinates.

Write $\cM_i=\Tr_{A_i}$ and define
\[
\begin{aligned}
 \Psi_i(z)&=\sqrt{R_i}\big[(S_{i-1}^{-1/2}zS_{i-1}^{-1/2})\otimes I_{X_i}\big]\sqrt{R_i},\\
 \Phi_i(F)&=S_{i-1}^{-1/2}\Gamma_i(\sqrt{R_i}F\sqrt{R_i})S_{i-1}^{-1/2}.
\end{aligned}
\]
Kraus operators $\sqrt{R_i}(S_{i-1}^{-1/2}\otimes\ket{x})$ of $\Psi_i$ have adjoint products summing to $I$. Thus $\Psi_i$ is trace preserving and $\Phi_i=\Psi_i^*$ is unital and completely positive (UCP). Cancellation gives
\[
 \cM_i Z_i(P')=\Psi_i(Z_{i-1}(P')),\quad
 \langle\Phi_i(F),Z_{i-1}(P')\rangle
 =\langle F\otimes I_{A_i},Z_i(P')\rangle .
\]
Conjugating states of marginal $\Psi_i(Z_{i-1}(P))$ by $S_i^{-1/2}$ gives exactly the legal extensions of $P_{i-1}$.
\end{proof}

\subsection{Resolvents, Petz marginal repair, and quadratic matrix multiplicative weights}
\label{subsec:appB-resolvent}

\begin{lemma}[Resolvent]
\label{lem:resolvent}
For $G\succeq0$ let $f_s(G)=G(I+sG)^{-1}$, $s\ge0$. Then $f_0(G)=G$, $0\preceq f_s(G)\preceq G$, and $f_s(G)\preceq I/s$ for $s>0$. The map is order preserving and operator concave, commutes with tensoring by identities, and satisfies
\[
 f_s(\Phi(G))\succeq\Phi(f_s(G)),\quad
 f_s\circ f_a=f_{s+a},\quad
 f_{a/2}(G)-f_a(G)\succeq(a/2)f_a(G)^2
\]
for UCP $\Phi$ and $a\ge0$.
\end{lemma}

\begin{proof}
For $s>0$ and rectangular $X$,
\[
 \langle f_s(G),XX^*\rangle
 =\min_Y\big\{\langle G,YY^*\rangle+s^{-1}\|X-Y\|_2^2\big\}.
\]
The excess equals $\|(G+s^{-1}I)^{1/2}(Y-(I+sG)^{-1}X)\|_2^2$. For single columns the minimum is increasing and concave in $G$. For $\Phi(G)=\sum_j V_j^*GV_j$, unitality splits the objective into the sum for $V_jX,V_jY$. Allowing separate minimizers proves Jensen's inequality. The rest is spectral, with last difference $ax^2/[2(1+ax/2)(1+ax)]$.
\end{proof}

\medskip\noindent\textbf{Petz marginal repair.}
For a joint state $z$ with $m=\Tr_A z\succ0$ and any target state $\rho$, put
\[
 B=(\sqrt\rho\,m^{-1/2})\otimes I_A,\quad \hat z=BzB^*,\quad
 d^2=\|\sqrt m-\sqrt\rho\|_2^2 .
\]
Tracing gives $\Tr_A\hat z=\rho$ and $\|(I-B)\sqrt z\|_2^2=d^2$. Thus for $a>0$,
\[
 \langle f_a(G),z\rangle\le\langle G,\hat z\rangle+d^2/a,\quad
 d^2\le\|m-\rho\|_1 .
\]
Use $X=\sqrt z,Y=BX$ for the first bound. For the second, pair $m-\rho=\sqrt m V+V\sqrt\rho$ with $\operatorname{sign}V$, where $V=\sqrt m-\sqrt\rho$. This contraction gives $\|m-\rho\|_1\ge\Tr|V|(\sqrt m+\sqrt\rho)\ge\Tr V^2$ by comparing diagonal entries in the eigenbasis of $V$.

\begin{lemma}[Second-order potential]
\label{lem:potential}
Let $N,T\ge1$ be integers, $0<\eta$, $B_0\ge0$, $\eta B_0\le1$. For adaptive Hermitian gains $\|H_t\|\le B_0$ of actual order $N$, set
\[
 J_1=0,\quad u_t=e^{J_t}/\Tr e^{J_t},\quad
 z_t=(1-\theta)u_t+\theta I_N/N,\quad J_{t+1}=J_t+\eta H_t,
 \quad 0\le\theta\le1 .
\]
With bars denoting averages over $1\le t\le T$,
\[
 \lambda_{\max}(\bar H)\le
 \overline{\langle H_t+\eta H_t^2,z_t\rangle}
 +\frac{\ln N}{\eta T}+2\theta(B_0+\eta B_0^2).
\]
For $\theta=0$ one may instead use $\overline{\langle H_t,u_t\rangle}+\ln N/(\eta T)+\eta B_0^2/2$.
\end{lemma}

\begin{proof}
Freeze a realized $J,H$. Write $A=J+xH$, $Z=\Tr e^A$, $V=\Tr(e^AH^2)$. Termwise differentiation gives $(e^A)'=\int_0^1 e^{(1-t)A}He^{tA}\,dt$ since the coefficient of $A^pHA^q$ is $1/(p+q+1)!$. In an eigenbasis of $A$ this multiplies entries of $H$ by
$m_{ij}=\int_0^1e^{(1-t)\lambda_i+t\lambda_j}\,dt\le(e^{\lambda_i}+e^{\lambda_j})/2$.
Hence $Z'=\Tr e^AH$, $Z''=\sum m_{ij}|H_{ij}|^2\le V$, and weighted Cauchy--Schwarz for $H,H^2$ gives
$|V'|\le(V\Tr e^AH^4)^{1/2}\le B_0V$.
Thus $V(x)\le e^{B_0x}V(0)$ for $x\ge0$. Twice integrating, using $\int_0^1(1-t)e^t\,dt=e-2<1$, gives $Z(\eta)\le Z(0)+\eta Z'(0)+\eta^2 V(0)$. Apply $\ln y\le y-1$ to successive ratios and telescope from $\ln N$ to at least $\eta T\lambda_{\max}(\bar H)$. Mixing costs at most $2\theta(B_0+\eta B_0^2)$ by trace distance. The alternative follows by integrating $(\ln Z)''\le B_0^2$.
\end{proof}

\begin{lemma}[Sylvester multiplier]
\label{lem:sylvester}
For positive definite states $m,\nu$, put $U=\sqrt m+\sqrt\nu$, $V=\sqrt m-\sqrt\nu$, $d=\|V\|_2$. The equation $UF+FU=2V$ has a unique Hermitian solution with
\[
 -I\preceq F\preceq I,\quad
 \langle F,m-\nu\rangle=d^2,\quad
 \max\{\langle F^2,m\rangle,\langle F^2,\nu\rangle\}\le9d^2/4 .
\]
These claims still hold if $m\succ0$ and $\nu$ is singular.
\end{lemma}

\begin{proof}
In an eigenbasis of $U\succ0$, $F_{ij}=2V_{ij}/(u_i+u_j)$, giving uniqueness and Hermiticity. The inverse Sylvester map $Y\mapsto\int_0^\infty e^{-tU}Ye^{-tU}\,dt$ follows by differentiation and preserves order. Apply it to $2(U\pm V)\succeq0$. Pairing $m-\nu=(UV+VU)/2$ with $F$ gives $\Tr V^2$. The entry formula implies $\|FU\|_2\le2d$, and $\|FV\|_2\le d$. Square the bounds for $F(U\pm V)/2$.
\end{proof}

\begin{theorem}[Quadratic quantum resolvent causal MMW]
\label{thm:quad-mmw}
For $r\ge1$, $0<\varepsilon\le1$, a simultaneous recursion using
\[
 T_i=\left\lceil128\,\ell_i(4r/\varepsilon)^2\right\rceil
\]
iterations per call at layer $i$ returns legal $\hat P,\hat Q$ and $w\in[0,1]$ with
\[
 \max_{P'}u(P',\hat Q)\le w+\varepsilon,\quad
 \min_{Q'}u(\hat P,Q')\ge w-\varepsilon .
\]
Thus $|w-v|\le\varepsilon$ for the minimax value $v$.
\end{theorem}

\begin{proof}
\emph{Proof strategy.}
At each depth $j$, we inductively propagate a positive certificate $g_j$ whose current pairing is bounded linearly in the remaining depth $q=r-j$ while its resolvent family $f_s(g_j)$ dominates every complete unilateral deviation simultaneously for all $s\ge0$. Within layer $i$, each MMW iterate $z_t$ is repaired to the causal target marginal via Petz repair, and the Sylvester multiplier $F_t$ of Lemma~\ref{lem:sylvester} extracts a negative $-Kd^2$ penalty whose quadratic term $9\eta K^2 d^2$ and repair penalty $2d^2/a$ are both absorbed at a step size $\eta=\Theta(a)$, while the resolvent second-order inequality $f_a+2\eta f_a^2\preceq f_{a/2}$ absorbs the gain square and semigroup composition $f_s\circ f_a=f_{s+a}$ advances the deviation lower bound cleanly across layers.

Fix both prefixes at depth $j$. For side $\sigma\in\{Y,N\}$ let $Z,Z'$ be current and comparison coordinates. Write
\[
 w_Y=w,\quad w_N=1-w,\quad
 p_Y=u(P',\hat Q),\quad p_N=1-u(\hat P,Q').
\]
Set $a=\varepsilon/(4r)$, $K=4/a$, $\eta=1/(32K)$ and $\theta=a/(8K)$. For $q=r-j$ propagate $g_j\succeq0$ satisfying
\[
 \langle g_j,Z\rangle\le w_\sigma+2qa,\quad
 \langle f_s(g_j),Z'\rangle\ge\frac{p_\sigma}{1+2(s+qa)}
 \quad(s\ge0)
\]
simultaneously for every complete deviation. Write $G_r^Y=L_Y\star Q_r$, $G_r^N=L_N\star P_r$. Leaves return their inputs, $w=u(P,Q)$ and $g_r=S_r^{-1/2}G_r^\sigma S_r^{-1/2}$. Lemma~\ref{lem:gram} gives $0\preceq g_r\preceq2I$, exact current and deviation pairings $w_\sigma,p_\sigma$, and $f_s(g_r)\succeq g_r/(1+2s)$.

At $j=i-1$ start both scores at zero. Each step forms $z_t$ by Lemma~\ref{lem:potential}, uses $m_t=\cM_i z_t$, $\nu=\rho=\Psi_i(Z)$ for Lemma~\ref{lem:sylvester} and Petz repair, and calls one child on the pair $S_i^{-1/2}\hat z_t S_i^{-1/2}$. From its certificates compute
\[
 L_t=f_a(g_{i,t}),\quad H_t=L_t-KF_t\otimes I_{A_i}
\]
and update scores. Return separately averaged extensions, $w=\overline{w_t}$ and each side's certificate
\[
\begin{aligned}
 e_i&=\ell_i/(\eta T_i)+8K\theta\le2a,\quad
 h=\overline{\langle H_t+\eta H_t^2,z_t\rangle}+e_i,\\
 D&=K\bar F+hI,\quad g_j=\Phi_i(D).
\end{aligned}
\]
Indeed $\|H_t\|\le2K$, $2K\eta=1/16$, and $\ln N\le\ell_i$ for either actual order $N$. Lemma~\ref{lem:potential} yields $hI\succeq\bar H$, hence $D\otimes I_{A_i}\succeq\bar L\succeq0$.

Suppress $t$. The first moment $\langle H,z\rangle$ plus $K\langle F,\rho\rangle$ is $\langle L_t,z\rangle-Kd^2$. Since $(X-Y)^2\preceq2X^2+2Y^2$ for Hermitian matrices, Lemma~\ref{lem:sylvester} gives
\[
 \langle H^2,z\rangle\le2\langle L_t^2,z\rangle+9K^2d^2 .
\]
As $2\eta\le a/2$, Lemma~\ref{lem:resolvent} and repair at parameter $a/2$ imply
\[
 \langle L_t+2\eta L_t^2,z\rangle
 \le\langle f_{a/2}(g_{i,t}),z\rangle
 \le\langle g_{i,t},\hat z\rangle+2d^2/a .
\]
The coefficient $-K+9\eta K^2+2/a=-7K/32$ is negative. Thus $\langle g_j,Z\rangle=\langle D,\rho\rangle\le2a+\overline{\langle g_{i,t},\hat z_t\rangle}$, proving the first induction step.

For the second use
\[
 f_s(g_j)\succeq\Phi_i(f_s(D)),\quad
 f_s(D)\otimes I_{A_i}\succeq f_s(\bar L)\succeq
 \overline{f_{s+a}(g_{i,t})}.
\]
Pair with $Z'$ using Lemma~\ref{lem:gram}. The child comparison coordinate is common even for deviations changing the past. Apply induction at $s+a$ and average numerators by affinity against the output opponent. Convexity preserves prefixes. The mean $w$ may differ from $u(\hat P,\hat Q)$.

For fixed-prefix deviations $Z'=Z$. At $s=0$, $p_\sigma\le1$ gives $p_\sigma\le w_\sigma+4qa$. This proves the root bounds and limits every cut's minimax gap to $8qa$. Let $a\downarrow0$ with $T_i=\lceil128\ell_i/a^2\rceil$. Compactness and continuity give attainment.
\end{proof}

\begin{remark}[Quartic alternative]
\label{rem:quartic-alt}
For closed-form smooth-sign gates use $a=\varepsilon/(5r)$, $K=1/a$, $\eta=a/(2K)^2$, $\theta=0$ and
$T_i=\lceil4\ell_i(5r/\varepsilon)^4\rceil$.
For marginal dimension $d_0$ put $\xi=a/(Kd_0)$, $E=m-\rho$, $F=E(E^2+\xi^2 I)^{-1/2}$ and $h=\overline{\langle H_t,z_t\rangle}+2a$. Lemma~\ref{lem:potential} gives $hI\succeq\bar H$ since the two errors are at most $a,a/2$. Spectrally $\|F\|\le1$ and $0\le\|E\|_1-\langle F,E\rangle\le d_0\xi$ since $|x|-x^2/\sqrt{x^2+\xi^2}\le\xi$. Petz repair costs at most $K\|E\|_1$, leaving $Kd_0\xi=a$. The current cost becomes $3a$ per layer, giving $5ra$ total by the same comparison.
\end{remark}

\subsection{Segmented block-parallel updates}
\label{subsec:appB-segmented}

Partition the rounds into $k_{\mathrm{blk}}$ consecutive blocks $B=[l,b]$, with $h_B=b-l+1$ and $E_B=\sum_{i=l}^b\ell_i$. Extend the opposing parent by a prescribed strategy to define a reference chain $\tilde R_i,\tilde S_i$ with $\tilde S_{l-1}=S_{l-1}$. Within $B$ use its $Z_i,\Psi_i,\Phi_i$ on full histories.

\begin{lemma}[Sequential polar repair]
\label{lem:polar-repair}
Freeze all positive definite trial states $z_l,\dots,z_b$ and set $z_{l-1}=\hat z_{l-1}$ equal to the entry coordinate. Use
\[
 m_i=\cM_i z_i,\quad \nu_i=\Psi_i(z_{i-1}),\quad
 \rho_i=\Psi_i(\hat z_{i-1}),\quad d_i=\|\sqrt{m_i}-\sqrt{\nu_i}\|_2 .
\]
Use the unrepaired $\nu_i$ in Lemma~\ref{lem:sylvester} for feedback. Repair sequentially to the action marginal $\rho_i$ by
\[
 B_{\mathrm{opt}}=\left[m^{-1/2}(\sqrt m\,\rho\sqrt m)^{1/2}m^{-1/2}\right]\otimes I_A,
 \quad \hat z=B_{\mathrm{opt}}zB_{\mathrm{opt}}^* .
\]
Even for singular entry prefixes this gives a legal chain, and $X=\sqrt{z_b}$ and $Y=B_{\mathrm{opt},b}X$ satisfy $\|X-Y\|_2^2\le h_B\sum_i d_i^2$.
\end{lemma}

\begin{proof}
The shortest distance between purifications is
\[
 D(x,y)=\min_{U\text{ unitary}}\|\sqrt x-\sqrt y U\|_2
       =\big(2-2\|\sqrt x\sqrt y\|_1\big)^{1/2}.
\]
Singular value decomposition maximizes the real cross trace, even for rectangular factors since these are roots times partial isometries. Right unitary alignment gives the triangle inequality. Concatenating Kraus images horizontally preserves squared distance for channels, proving contraction.

Writing $B_{\mathrm{opt}}=T\otimes I_A$ gives $TmT=\rho$ and
\[
 \|(I-B_{\mathrm{opt}})\sqrt z\|_2^2=2-2\Tr(Tm)
 =2-2\Tr\sqrt{\sqrt m\,\rho\sqrt m}=D(m,\rho)^2 .
\]
Only $m$ is inverted. Contraction gives
\[
 D(z_i,\hat z_i)\le D(m_i,\rho_i)\le d_i+D(z_{i-1},\hat z_{i-1}).
\]
Sum and apply Cauchy--Schwarz. Inverse congruence restores each prefix equality in turn.
\end{proof}

\begin{lemma}[Weighted resolvent and reference domination]
\label{lem:weighted-resolvent}
For $s,a\ge0$, $A\succeq0$, $S\succ0$ set
\[
 F_s(A;S)=S^{1/2} f_s(S^{-1/2}AS^{-1/2})S^{1/2}.
\]
It is jointly concave, increasing in each variable, commutes with tensoring both arguments by identities, and satisfies $F_s(\Gamma A;\Gamma S)\succeq\Gamma F_s(A;S)$ for partial trace $\Gamma$. If $S_t\preceq\kappa\tilde S$ then
\[
 F_s\big(\overline{F_a(A_t;\tilde S)};\bar S\big)
 \succeq\overline{F_{s+\kappa a}(A_t;S_t)}.
\]
Maximally mixed reference answers give $S_b\preceq\kappa_B\tilde S_b$ for every opposing extension on either side, with
\[
 \kappa_B=\max\left\{\prod_{i=l}^{b-1}a_i^2,\ \prod_{i=l}^{b-1}b_i^2\right\}.
\]
\end{lemma}

\begin{proof}
Lemma~\ref{lem:resolvent} gives, for $s>0$,
\[
 x^*F_s(A;S)x=\min_y\big\{y^*Ay+s^{-1}(x-y)^*S(x-y)\big\}.
\]
This gives order and concavity. For partial trace, relax $y\otimes\ket{j}$ to independent vectors in the sum over $x\otimes\ket{j}$. The tensor identity is spectral. For the average use joint concavity outside, then decrease each inner weight to $S_t/\kappa$. This replaces $a$ by $\kappa a$ at weight $S_t$, so composition adds $s$.

For $X\succeq0$ with last dimension $d$, $X\preceq d(\Tr_{\mathrm{last}}X)\otimes I_d$. Apply $\|\sum v_j\|^2\le d\sum\|v_j\|^2$ to the $\sqrt X$ images of register components and bound each diagonal block by their sum. Thus $Q_i$ is bounded by $b_i^2$ times $Q_{i-1}\otimes I_{Y_i}\otimes I_{B_i}/b_i$. Iterate through $b-1$ and use positivity of the pairing and the common identity term in $S_b$. Exchanging sides proves the claim.
\end{proof}

\begin{theorem}[Segmented convergence and space bound]
\label{thm:segmented}
With $\delta=\varepsilon/(4k_{\mathrm{blk}})$ the guarantees of Theorem~\ref{thm:quad-mmw} hold using one loop per block of length
\[
 T_B=\left\lceil128\,\kappa_B h_BE_B/\delta^2\right\rceil,\quad
 \Pi=\prod_B T_B .
\]
In particular, let a uniform polynomial-size quantum referee use $r\le\poly(n)$ rounds, polynomially many coherent question and final answer qubits, and
\[
 B_{\mathrm{early}}=\max\{\log A_{\le r-1},\log B_{\le r-1}\}=O(\log n).
\]
Then inverse-polynomial gap decision is in $\mathrm{PSPACE}$.
\end{theorem}

\begin{proof}
\emph{Proof strategy.}
Instead of nesting one MMW loop per round inside a block $B=[l,b]$, we update all $h_B$ rounds of the block in parallel against a maximally mixed opposing reference chain $\tilde S_i$ and repair the trial states sequentially via Lemma~\ref{lem:polar-repair}. Telescoping the Sylvester feedback across internal rounds cancels adjacent marginal multipliers while keeping total repair error linear in $\sum_i d_i^2$; pulling back the block certificate in original Choi coordinates using the weighted resolvent of Lemma~\ref{lem:weighted-resolvent} transfers dominance from the reference chain $\tilde S_b$ to the true output chain $S_t$ at the cost of a single factor $\kappa_B$ on the newly added resolvent step $a=\delta/\kappa_B$.

Write $h=h_B$, $a=\delta/\kappa_B$, $K=4h/a$, $\eta=1/(32K)$, $\theta=\delta/(8hK)$. Start all scores at zero. Each iteration forms the trials in parallel, repairs by Lemma~\ref{lem:polar-repair} and calls the suffix once on the original Choi prefixes. The suffix uses its own entry coordinates. Return original-coordinate certificates $G_j$, starting from $G_r=G_r^\sigma$. Given $G_{b,t}$ use
\[
\begin{aligned}
 g_t&=\tilde S_b^{-1/2}G_{b,t}\tilde S_b^{-1/2},\quad L_t=f_a(g_t),\\
 H_{i,t}&=
 \begin{cases}
 L_t-KF_{b,t}\otimes I_{A_b} & i=b,\\
 K\Phi_{i+1}(F_{i+1,t})-KF_{i,t}\otimes I_{A_i} & l\le i<b .
 \end{cases}
\end{aligned}
\]
Update and average as before. Set
\[
\begin{aligned}
 e_i&=\ell_i/(\eta T_B)+8K\theta,\quad
 h_i'=\overline{\langle H_{i,t}+\eta H_{i,t}^2,z_{i,t}\rangle}+e_i,\\
 D'_i&=K\bar F_i+\Big(\sum_{j=i}^b h_j'\Big)I,\quad
 M_i=\sqrt{\tilde R_i}D'_i\sqrt{\tilde R_i},\quad
 G_{l-1}=\Gamma_l M_l .
\end{aligned}
\]
Here $\sum e_i\le2\delta$ and $\|H_{i,t}\|\le2K$. Thus $h_i'I\succeq\bar H_i$. Keeping the entire suffix sum gives $D'_b\otimes I_{A_b}\succeq\bar L$ and $D'_i\otimes I_{A_i}\succeq\Phi_{i+1}(D'_{i+1})$ for $i<b$. Backward induction gives positivity and $\|D'_i\|\le K+h(3K+2\delta)$.

For the actual entry, suppress time indices. By adjointness and Lemma~\ref{lem:sylvester},
\[
 \sum_i\langle H_i,z_i\rangle+K\langle F_l,\nu_l\rangle
 =\langle L_t,z_b\rangle-K\sum_i d_i^2 .
\]
This requires unrepaired feedback. Stacking Kraus operators gives $\Phi(F)=V^*(I\otimes F)V$ with $VV^*\preceq I$, so $\Phi(F)^2\preceq\Phi(F^2)$. Hence
\[
\begin{aligned}
 \sum_i\langle H_i^2,z_i\rangle
 &\le2\langle L_t^2,z_b\rangle+
 2K^2\left(\sum_i\langle F_i^2,m_i\rangle+
 \sum_{i>l}\langle F_i^2,\nu_i\rangle\right)\\
 &\le2\langle L_t^2,z_b\rangle+9K^2\sum_i d_i^2 .
\end{aligned}
\]
Lemmas~\ref{lem:resolvent} and~\ref{lem:polar-repair} at $a/2$ cost $(2h/a)\sum_i d_i^2$. Again $-K+9\eta K^2+2h/a=-7K/32$. Consequently
\[
 \langle G_{l-1},P_{l-1}\rangle=\langle D'_l,\nu_l\rangle
 \le2\delta+\overline{\langle G_{b,t},P_{b,t}\rangle}.
\]

Conjugating the bounds for $D'_i\otimes I_{A_i}$ by $\tilde S_i^{1/2}$ gives
\[
 M_i\otimes I_{A_i}\succeq\Gamma_{i+1}M_{i+1}\quad(i<b),\quad
 M_b\otimes I_{A_b}\succeq\overline{F_a(G_{b,t};\tilde S_b)} .
\]
Use the true chain $R_i^{\mathrm{out}},S_i^{\mathrm{out}}$ of the averaged output opponent $\hat Q$. It agrees at entry and $S_b^{\mathrm{out}}=\overline{S_t}$ for $S_t=S_b(\hat Q^{\,t})$ by affinity. For any fixed original deviation $P'$,
\[
\begin{aligned}
 \langle F_s(\Gamma_i M_i;S_{i-1}^{\mathrm{out}}),P'_{i-1}\rangle
 &\ge\langle F_s(M_i;R_i^{\mathrm{out}}),P'_{i-1}\otimes I_{X_i}\rangle\\
 &=\langle F_s(M_i\otimes I_{A_i};S_i^{\mathrm{out}}),P'_i\rangle .
\end{aligned}
\]
Iterate and apply Lemma~\ref{lem:weighted-resolvent} to get
\[
 \langle F_s(G_{l-1};S_{l-1}),P'_{l-1}\rangle
 \ge\overline{\langle F_{s+\delta}(G_{b,t};S_t),P'_b\rangle}.
\]
Only the new parameter $a$ incurs the factor $\kappa_B$. Normalized deviations can vary with $t$.

Induction from the same leaf bound now gives, with $m$ blocks remaining,
\[
 \langle G_j,P_j\rangle\le w_\sigma+2m\delta,\quad
 \langle F_s(G_j;S_j),P'_j\rangle\ge p_\sigma/[1+2(s+m\delta)] .
\]
The root error is at most $4k_{\mathrm{blk}}\delta$. One block gives
$T=\lceil2048\,4^{B_{\mathrm{early}}}r\sum_i\ell_i/\varepsilon^2\rceil$,
polynomial here. Theorem~\ref{thm:finite-prec} gives the space bound.
\end{proof}

\subsection{Optimal depth-independent full-subtree causal supergradients}
\label{subsec:appB-supergrad}

Let $\cV_j(P_j,Q_j)$ be the minimax value on $\cP(P_j)\times\cQ(Q_j)$. Mixing maximizing extensions and taking the minimum of affine payoffs proves concavity of each win value in its own prefix at fixed opposing prefix.

\begin{theorem}[Depth-independent full-subtree causal supergradients]
\label{thm:supergrad}
Fix legal prefixes at $0\le j\le r$, $0<\alpha\le1$, $V_Y=V=\cV_j(P_j,Q_j)$ and $V_N=1-V$. Either recursion constructs one pair of extensions and certificates satisfying
\[
 0\preceq C_\sigma\preceq(4/\alpha)I,\quad
 p_\sigma\le V_\sigma+\alpha+\langle C_\sigma,Z'-Z\rangle
\]
for all complete deviations, in the fixed coordinates at the cut. In particular
\[
\begin{aligned}
 \cV_j(P'_j,Q_j)&\le V+\alpha+\langle C_Y,Z_j^Y(P')-Z_j^Y(P)\rangle,\\
 \cV_j(P_j,Q'_j)&\ge V-\alpha-\langle C_N,Z_j^N(Q')-Z_j^N(Q)\rangle .
\end{aligned}
\]
The $1/\alpha$ order is optimal. We allow exact real matrix operations and integer loop counts here.
\end{theorem}

\begin{proof}
\emph{Proof strategy.}
We write out the exact nonnegative slack terms $R_v$ and $J_v(s)$ in the current-pairing and deviation-resolvent recurrences of Theorem~\ref{thm:quad-mmw} (and Remark~\ref{rem:quartic-alt}) and telescope them along the full call tree down to the leaves. Applying a single final resolvent $C_\sigma=f_s(g_j)$ at $s=\alpha/4$ caps the operator norm at $4/\alpha$ independently of the remaining depth $q=r-j$, while a two-round Bell-state test at a rank-one first-round marginal establishes the matching $\Omega(1/\alpha)$ lower bound.

Fix a side and deviation. At call $v$ put $A_v=\langle g_v,Z_v\rangle$, $U_v(s)=\langle f_s(g_v),Z'_v\rangle$. Average over children $vt$ by $\E_t$. With common $a$ and $\lambda=3,2$ for quartic and quadratic updates respectively,
\begin{equation}
\label{eq:appB-supgrad-A}
 A_v=\lambda a+\E_t A_{vt}-R_v,\quad R_v\ge0 .
\end{equation}
Here $A_{vt}=\langle g_{vt},\hat z_t\rangle$. For quartic updates $R_v$ averages
\[
 K(d_0\xi+\langle F,E\rangle-\|E\|_1)
 +K(\|E\|_1-d^2)
 +A_{vt}+Kd^2-\langle L_t,z\rangle .
\]
Smoothing, Petz repair and Lemma~\ref{lem:resolvent} give three nonnegative terms, with $Kd_0\xi=a$.

For the quadratic update take $R_v=2a-e_i$ plus the average of
\[
\begin{aligned}
 &A_{vt}+2d^2/a-\langle f_{a/2}(g_{vt}),z\rangle\\
 &+\langle f_{a/2}(g_{vt})-L_t-2\eta L_t^2,z\rangle\\
 &+\eta\big(2\langle L_t^2,z\rangle+9K^2d^2-\langle H^2,z\rangle\big)
 +7Kd^2/32 .
\end{aligned}
\]
Each line is nonnegative by Theorem~\ref{thm:quad-mmw}. The sum is $A_{vt}-\langle L_t,z\rangle+Kd^2-\eta\langle H^2,z\rangle$, proving~\eqref{eq:appB-supgrad-A}.

For the common child comparison $Z'_+$,
\begin{equation}
\label{eq:appB-supgrad-U}
 U_v(s)=\E_t U_{vt}(s+a)+J_v(s),\quad J_v(s)\ge0 ,
\end{equation}
where
\[
\begin{aligned}
 J_v(s)={}&\langle f_s(g_v)-\Phi_i(f_s(D)),Z'_v\rangle\\
 &+\langle f_s(D)\otimes I_{A_i}-f_s(\bar L),Z'_+\rangle\\
 &+\langle f_s(\bar L)-\E_t f_s(L_t),Z'_+\rangle .
\end{aligned}
\]
Equality uses pullback and composition. The three lines use UCP Jensen, monotonicity and concavity. At leaf $\omega$ put $p_\omega=\langle g_\omega,Z'_\omega\rangle$. The excess of $U_\omega(t)$ over $p_\omega/(1+2t)$ is
\[
 \Lambda_\omega(t)=\left\langle
 \frac{t\,g_\omega(2I-g_\omega)(I+t g_\omega)^{-1}}{1+2t},Z'_\omega
 \right\rangle\ge0 .
\]
Averaging at depth $h$ with path weights $\prod_i(1/T_i)$ and summing through $q=r-j$ levels gives
\[
\begin{aligned}
 A_{\mathrm{cut}}&=w_\sigma+\lambda qa-\sum_{h<q}\E_h R_v,\\
 U_{\mathrm{cut}}(s)&=\frac{p_\sigma}{1+2(s+qa)}
 +\E_q\Lambda_\omega(s+qa)+\sum_{h<q}\E_h J_v(s+ha).
\end{aligned}
\]
Here $\E_q p_\omega=p_\sigma$ by affinity. For $q>0$, prefix-preserving deviations at $s=0$ give $|w-V|\le(\lambda+2)qa$. Set $C_\sigma=f_s(g_j)$ with $s=\alpha/4$. Since $p_\sigma\le1$ and $C_\sigma\preceq g_j$,
\[
 p_\sigma-\langle C_\sigma,Z'-Z\rangle
 \le w_\sigma+(\lambda+2)qa+2s
 \le V_\sigma+2(\lambda+2)qa+2s .
\]
Take $a=\alpha/(20q)$ or $\alpha/(16q)$, respectively. For $m>0$ blocks use Theorem~\ref{thm:segmented} with $g_j=S_j^{-1/2}G_jS_j^{-1/2}$ and $\delta=\alpha/(16m)$. Apply the final resolvent once at the cut for width $1/s$. At $q=0$ use the leaf itself. Maximizing over extensions against the returned opponent gives the value inequalities.

Take two Yes answer qubits as the only nontrivial ports, one per round, with Bell projector onto $(\ket{00}+\ket{11})/\sqrt2$. Then $S_1=I$. For first marginal $\rho_t=\diag(1-t,t)$ the value is $1/2+\sqrt{t(1-t)}$. The $00,11$ diagonal entries are at most $1-t,t$ and positivity bounds the coherence by their geometric mean. The vector $\sqrt{1-t}\ket{00}+\sqrt t\ket{11}$ attains equality. At $\rho_0$ a support must have $C_{11}-C_{00}\ge(\sqrt{t(1-t)}-\alpha)/t$. Maximizing over $t>0$ amounts to maximizing $x-\alpha(1+x^2)$ for $x=\sqrt{(1-t)/t}$. Thus $\|C\|$ is at least $(1/(4\alpha)-\alpha)_+$ for positive $C$, and at least half this for signed $C$.
\end{proof}

\subsection{Bit complexity, exact dyadic synthesis, and one-round compression}
\label{subsec:appB-precision}

\begin{theorem}[Finite precision and search]
\label{thm:finite-prec}
Assume polynomial-time uniform polynomial-size referees with gate entries approximable to $p$ places in space polynomial in $n+p$. Polynomial-length schedules (including padding) and polynomial-bit rationals are explicit or generated exactly in polynomial space. Pad empty protocols to one round. For $1/\varepsilon,\log(1/\tau)\le\poly(n)$, $0<\varepsilon,\tau\le1$, the block algorithm with the reference of Lemma~\ref{lem:weighted-resolvent} computes the value within $\varepsilon+\tau$ in space $(n+\Pi)^{O(1)}$. For every constant message bound $k\ge2$,
\[
\begin{aligned}
 \mathrm{QRG}(k)=\mathrm{RG}(k)&=\mathrm{PSPACE},\\
 \mathrm{PromiseQRG}(k)=\mathrm{PromiseRG}(k)&=\mathrm{PromisePSPACE}.
\end{aligned}
\]
Likewise for $\mathrm{QRG}_{\mathrm{rd}}(r),\mathrm{RG}_{\mathrm{rd}}(r)$ and promises at fixed $r\ge1$. At fixed depth and inverse-polynomial tolerance $0<\epsilon\le1$, $\mathrm{FPSPACE}$ outputs a dyadic estimate within $\epsilon/2$ and exactly feasible dyadic tables with unilateral losses $\le7\epsilon/16$.
\end{theorem}

\begin{proof}
\emph{Proof strategy.}
We first establish uniform spectral floors along every ancestor path of the block recursion and solve the Sylvester equation by column vectorization, confining every matrix square-root and inverse-root input to $[2^{-Q},2^Q]$. Implementing roots via Newton--Schulz iteration and exponentials via truncated Taylor series reduces the entire recursion to a polynomial-depth fixed-point arithmetic circuit evaluated depth first in space $(n+\Pi)^{O(1)}$. To achieve exact dyadic feasibility for search, we mix the output strategies with a small maximally mixed floor and apply a dyadic diagonal retraction onto the causal trace constraints; Choi dephasing and the one-round polynomial-identity reduction complete the complexity equalities.

Counting matrix operations, roots, inverse roots, exponentials and scalar reciprocals as gates gives depth $D_0\le\poly(r)\Pi$, or $O_r(\Pi)$ for fixed $r$, since each step uses one suffix call and $\poly(r)$ other gates.

\medskip\noindent\textbf{Spectral bounds.}
Let $H=2+\max_B T_B$. The score norms are at most $T_B/16$, exponential traces at least $e^{-H}$, and $z_i\succeq(\theta/N_i)I$. From $\lambda_0=1$ track $\lambda_i=\lambda_{\min}(P_i)$. Since $m_i\preceq I$, the repair satisfies $TT^*\succeq Tm_iT^*=\rho_i\succeq\lambda_{i-1}\tilde R_i$. Thus
\[
 \lambda_i\ge\frac{\theta}{N_i}
 \frac{\lambda_{\min}(\tilde R_i)}{\|\tilde R_i\|}\lambda_{i-1}.
\]
Only ancestors enter this product. For $i>l$ the bound for $\nu_i$ replaces $\lambda_{i-1}$ in the marginal bound by $\theta/(N_{i-1}\|\tilde S_{i-1}\|)$, while $\nu_l=\rho_l$. For $\sqrt m\,\rho\sqrt m$ multiply the lower bounds.

Column vectorization solves Lemma~\ref{lem:sylvester} by
\[
 \operatorname{vec}F=(I\otimes U+U^{\mathsf{T}}\otimes I)^{-1}\operatorname{vec}(2V).
\]
With ordinary transpose $U^{\mathsf{T}}=\bar U$ the coefficient matrix has eigenpairs $(u_i+u_j,\bar v_j\otimes v_i)$ from those of $U$. Invert this matrix and $I+ag\succeq I$ by squaring inverse roots in separate gates.

Let $L_0$ be eight plus the maximum bit length among cumulative dimensions and ceilings of $K$, $1/a$, $1/\theta$ and $T_B$. By Lemma~\ref{lem:gram} each path step loses at most $4L_0$ bits. As $\|G_{l-1}\|\le\|S_{l-1}\|\|D'_l\|$, the bound on $D'_l$ and one inverse congruence control each incoming $g_t$. Thus $Q=256(r+1)L_0$ bounds root input spectra within $[2^{-Q+2},2^{Q-2}]$ for the initial game.

\medskip\noindent\textbf{Error propagation.}
Let $u_0$ cover dimension bit lengths including vectorization, field lengths, referee size and path address lengths. Choose $q\ge Q+4$ with $2^{q-4}$ bounding ideal norms, dimensions, inverse divisor magnitudes and $e^{H+1}$. By $\Tr W_i=A_{\le i}B_{\le i}$ and sums of at most $T_B$ terms, $q=O((r+1)(Q+u_0+H+1))$ suffices. After Hermitian projection, error $2^{-q-2}$ keeps root spectra in $[2^{-Q},2^Q]$. For $A,B\succeq\mu I$ integrate the derivative of $e^{-t\sqrt A}(\sqrt A-\sqrt B)e^{-t\sqrt B}$ to obtain
\[
 \sqrt A-\sqrt B=\int_0^\infty e^{-t\sqrt A}(A-B)e^{-t\sqrt B}\,dt .
\]
The root and inverse-root Lipschitz bounds are $1/(2\sqrt\mu)$ and $1/(2\mu^{3/2})$ by sandwiching the difference with inverse roots. Differentiating $e^{(1-t)J}e^{tJ'}$ gives exponential bound $e^{H+1}$. Trace and vectorization cost at most dimension, reciprocation the inverse squared minimum modulus. Expanding products gives amplification $\le2^{b_0}$ per gate for $b_0=64(q+1)$. Set
\[
 s=(D_0+1)(b_0+2)+q+\lceil\log(1/\tau)\rceil+12 .
\]
With local error $2^{-s}$ on supplied inputs, $\Delta_{j+1}\le2^{b_0}\Delta_j+2^{-s}$ from $\Delta_0=0$ gives $\Delta_j\le2^{-s+j(b_0+1)}$. This stays inside the neighborhood and below $\tau$, including final rounding.

\medskip\noindent\textbf{Function circuits.}
On the supplied positive input $A$ use Newton--Schulz iteration
\[
 X_0=2^{-Q}I,\quad E_0=I-2^{-2Q}A,\quad
 X_{j+1}=X_j(I+E_j/2),\quad E_{j+1}=E_j^2(3I+E_j)/4 .
\]
Exactly, $E_j=I-AX_j^2$ by polynomial multiplication. Each scalar residual starts in $[0,1-2^{-3Q}]$. While $e\ge1/2$, $1-e$ grows by a factor at least $25/16$, so after at most $6Q$ steps $e\le1/2$. Thereafter $e'\le e^2$. At $J_*=6Q+\lceil\log(s+Q+8)\rceil$, both $X_{J_*}$ and $AX_{J_*}$ approximate the inverse root and root within $2^{Q/2}\|E_{J_*}\|<2^{-s-3}$ since $1-\sqrt{1-e}\le e$. Exact subgate norms are at most $B=2^{2Q+5}$ and depth at most $d_*=10(J_*+1)$. Product expansion for prior error $e\le1$ gives $e'\le4Be+2^{-\sigma}$ with local accuracy
$\sigma=s+6+(d_*+1)(2Q+8)$.
Hence accumulated roundoff is at most $2^{-\sigma}(8B)^{d_*}$ without assuming rounded iterates commute.

For $m=8(H+s+8)$ exponential Taylor terms the tail is $\le e^HH^m/m!\le e^H(eH/m)^m<2^{-s-3}$ by integrating $\ln x$. Use parallel balanced trees for powers, factorials and summation.

\medskip\noindent\textbf{Scalar arithmetic.}
Generate Gram entries by balanced summation over referee path pairs with fixed ports and common final private label, conjugating the first amplitude. Include final acceptance for $L$. Path addresses have polynomial length.

Expand each ordinary gate, Newton--Schulz subgate, finite Taylor polynomial and input generator into binary real operations. Arithmetic depth $d$ and log magnitudes $b$ including inverse divisors are bounded by $(100+q+u_0+m+J_*+s)^4$ on these neighborhoods. Dot products have at most $2^{u_0}$ terms, powers and factorials are bounded by $(H+1)^m,m^m$, and path sums by path counts. Use $b+4$ signed integer bits and
\[
 p=\sigma+2u_0+2b+8(d+2)(b+2)+32
\]
fractional places, widening temporaries. Within $2^{-b-2}$ divisors exceed $2^{-b-1}$ in modulus. Product expansion and $|x/y-x'/y'|\le |x-x'|/|y|+|x'||y-y'|/(|y||y'|)$ bound amplification by $2^{8(b+2)}$. Put $c=8(b+2)$. Rounding each operation and constant within $2^{-p}$ gives $e_0=0$ and $e_{j+1}\le 2^c e_j+2^{-p}$. Thus $e_j\le 2^{-p}\sum_{k=0}^{j-1}2^{kc}\le 2^{-p+dc}=2^{-\sigma-2u_0-2b-2c-32}$ for $j\le d$. This preserves the divisor neighborhood inductively and gives error below $2^{-\sigma}$ even after multiplying by twice the matrix order.

Depth-first recomputation stores loop and matrix indices, template and tree positions and $O(1)$ words per frame. Stack depth and word length are polynomial in $n+\Pi$. Intermediate rounding need not preserve feasibility. For polynomial $\Pi$, use $\varepsilon=\tau=\gamma/8$ and a midpoint accurate within $\gamma/8$ for gap $\gamma$. Fixed $k$ gives polynomial $\Pi$ with $r=\lceil k/2\rceil$ by padding empty first questions.

\medskip\noindent\textbf{Exact search.}
For dyadic power $\epsilon/2<\beta\le\epsilon$ set $\varepsilon=\beta/8$. Use Theorem~\ref{thm:segmented} with singleton blocks and polar repair. Its two root inequalities give ideal loss $\le\beta/4$. Mix with weight $\theta_o=\beta/8$,
\[
 P_i^*=(1-\theta_o)\hat P_i+\theta_oI/A_{\le i}.
\]
This costs $\le\theta_o$ and gives spectral floor $\theta_o/A_{\le i}$. For $N\ge\max(A_{\le r},B_{\le r})$ choose the largest dyadic power $\zeta\le\theta_o/(8rN)$. Simulate through mixing and Hermitian projection with $\tau=\zeta$, yielding common-grid dyadics $\|\mathsf{Y}_i-P_i^*\|\le\zeta$. Clipping $w$ to $[0,1]$ after simulation gives error $\le\beta/8+\zeta\le\beta/4$.

For $l_i=2^{\lfloor\log a_i\rfloor}$ take $D_i^{\mathrm{ans}}$ diagonal with $2l_i-a_i$ entries $1/l_i$ and $2(a_i-l_i)$ entries $1/(2l_i)$. Its trace is one and $a_i\|D_i^{\mathrm{ans}}\|\le2$. It equals $I/a_i$ for powers of two, avoiding odd denominators otherwise. Use exact arithmetic from $\tilde P_0=1$,
\begin{equation}
\label{eq:appB-dyadic-retract}
 \tilde P_i=\mathsf{Y}_i+
 (\tilde P_{i-1}\otimes I_{X_i}-\cM_i\mathsf{Y}_i)\otimes D_i^{\mathrm{ans}}.
\end{equation}
This retracts onto the trace equalities. Subtracting the identity for $P^*$ gives
\[
 e_i=\|\tilde P_i-P_i^*\|
 \le(1+a_i\|D_i^{\mathrm{ans}}\|)\zeta+\|D_i^{\mathrm{ans}}\|e_{i-1}
 \le3i\zeta\le\theta_o/(2A_{\le r}).
\]
The floor ensures strict positivity. The rank-one choice $\ket{0}\bra{0}$ instead gives $e_i\le r(1+A_{\le r})\zeta\le\theta_o/(4A_{\le r})$ when $N\ge A_{\le r}^2$, as for dense input length. Use the analogous condition for No.

Since $0\preceq L\star Q_r\preceq S_r^\circ$ has trace at most $A_{\le r}$, correction costs at most $\theta_o/2$ against any opponent. No uses $W_r-L$. Total loss is at most $\beta/4+3\theta_o/2=7\beta/16$. Align grids by zero extension through $p+\sum_{j\le i}\lceil\log a_j\rceil$ fractional places, without truncation. Allow $O(\log N_r)$ extra integer bits for sums. Stream tables or recompute by index.

\medskip\noindent\textbf{Classical interfaces.}
Recording sends and measuring receipts makes payoffs depend only on Choi diagonals. Dephasing preserves feasibility. Diagonals are classical realization tables by the trace recursion, with conditional probabilities obtained by dividing by the parent entry (arbitrary at zero). Conversely these tables are diagonal strategies. This transfers search and all classical guarantees against quantum deviations.

\medskip\noindent\textbf{One-round lower bound.}
Encode reachability to unique acceptance for a polynomial-space decider with $b$ configuration bits. From equality or one legal move, double the path bound $b$ times by guessing a midpoint and universally testing both halves. Universally quantify a pair of endpoints and require the preceding formula if they specify either half. One syntactic copy per level gives a polynomial-time prenex construction by renaming bound variables.

Replace Boolean negation, conjunction and disjunction by $1-x,xy,x+y-xy$. Interpolate each variable linearly at zero and one. Eliminate innermost quantifiers by conjunction or disjunction of endpoints, relinearizing after each elimination. Individual degrees are bounded by $D$, the larger of two and the formula size, since elimination at most doubles multilinear degrees. Reverse these operations from the truth bit, padding to a power of two $m$ by constant polynomials. At challenge prefix $s$ of length $i<m$ the true claim is a known endpoint function of a univariate polynomial $p$ of degree at most $D$. Free the operated variable before that forward operation, fixing others at current assignments. Use the quantifier rule or interpolate at the old assignment. A new challenge $z$ assigns that variable and gives next claim $p(z)$. Padding evaluates at zero. The terminal claim is directly computable.

Use the least power of two $q>4mD$ and field $\FF_q$. Find an irreducible of degree $\log q$ by trial division in polynomial time. Indeed the $q$ distinct roots of $X^q-X$ form a field in its splitting field. Fewer than $q$ have shorter squaring orbits by $\sum_{j=1}^{\lfloor(\log q)/2\rfloor}2^j<q$. A full orbit gives an irreducible by multiplying its linear factors.

Choose uniform $0\le i<m$, uniform $s,z$ and fair orientation. Send only prefixes $s,(s,z)$ privately, padded to fixed width. Answers give $D+1$ coefficients. Replace inconsistent root answers by constants one for Yes and zero for No. Use the true terminal claim. The shorter prefix is the parent. It wins exactly if its evaluation at $z$ equals the child's claim. Against genuine answers on the correct side, let $e_i$ be the opponent's claim error on uniform prefixes. Then $e_0=1,e_m=0$, interior views agree across roles, and a parent cannot see $z$. A false claim requires a different polynomial agreeing at most $D$ times. Honest success is at least
$\sum_{i<m}[(1-D/q)e_i+1-e_{i+1}]/(2m)>1/2+3/(8m)$.

In odd majority of $B$ parallel copies, private random tapes remain independent conditional on the deviator's entire question and answer since the joint answer law depends only on the question. Against deterministic honest play majority increases with each conditional success probability. A worst response minimizes each separately by local question, giving unconditional independence. Variance of the mean is at most $1/(4B)$, hence failure at most $16m^2/(9B)$. This gives inverse-polynomial error for polynomial $B$, including for total promise separators. Padding proves the equalities.
\end{proof}

\begin{theorem}[Dense comb minimax]
\label{thm:dense-comb}
Fix a round bound $r$, rational $c\ge0$ and integer $d\ge1$. Let $M$ bits list arbitrary port dimensions and all valid $D_i,L$ densely, with $n_0=\lceil\log(M+2)\rceil$ and at most $n_0^d$ integer and fractional bits per component. For $n_0^{-c}\le\epsilon\le1$ the search of Theorem~\ref{thm:finite-prec} is in logspace-uniform $\mathrm{FNC}$, and threshold decision at promised gap $\ge n_0^{-c}$ in logspace-uniform $\mathrm{NC}$, with bounded-fan-in depth
\[
 O_{r,c,d}\big((\log M)^{2+(1+2c)r}\big).
\]
\end{theorem}

\begin{proof}
\emph{Proof strategy.}
First, standard conic separation verifies strong duality and attainment for the comb SDP formulation. Next, because the dense input length $M$ already dominates $(\dim U_r\dim V_r)^2$, instantiating the exact-search algorithm of Theorem~\ref{thm:finite-prec} at dyadic tolerance $\beta=2^{-\lceil c\log_2 n_0\rceil}$ yields polylogarithmic word length, recursion count $\Pi=O_r(n_0^{(1+2c)r})$, and root-iteration depth $Q=O_r(n_0)$. Realizing arithmetic operations by carry-save compression, parallel prefix adders, and Newton reciprocal iteration inside a logspace-indexed circuit achieves depth $O_{r,c,d}(\Pi n_0^2)$ and polynomial size.

For positive round count stack No's positive-index constraints as $\cA Q=b$ and put $J(P)=L\star P_r$ in the last block with zeros elsewhere. The SDP maximizes $\langle b,H\rangle$ over $P\in\cP(1)$ and $J(P)\succeq\cA^*H$. Indeed for fixed $P$ the cone $(\cA Q,\langle J(P),Q\rangle+t)$, $Q\succeq0,t\ge0$, is closed by recursive trace bounds for bounded first components. Separate $(b,l)$ below the minimum by $(y,z)$ nonnegative on the cone and negative at the point. Feasibility forces $z>0$, so $H=-y/z$ achieves more than $l$. Weak duality follows by pairing. Pairing slacks with $Q_i=I/B_{\le i}$ bounds their traces along maximizing sequences. Successively lifting traces with $I_{B_i}/b_i$ shows $\cA$ onto, hence multipliers are bounded and the maximum attained.

Use $\beta=2^{-\lceil c\log_2 n_0\rceil}$ and $N=M$ in the search proof; for fixed rational $c=u/v$ (integers $u\ge0,v\ge1$), the minimal integer $k\ge0$ with $2^{kv}\ge n_0^u$ is found by $O_{u,v}(\log n_0)$-bit comparison and is logspace-computable, so $n_0^{-c}/2<\beta\le n_0^{-c}$. Apply the search proof at tolerance $\epsilon'=\beta\le n_0^{-c}\le\epsilon$, so that the dyadic choice there is $\beta$ itself. Dense $L$ implies $M\ge(\dim U_r\dim V_r)^2$. Direct entry gates need only polylogarithmic $u_0$. For singleton blocks $\Pi=O_r(n_0^{(1+2c)r})$ (with no $4^{cr}$ factor), $Q=O_r(n_0)$ for root iteration, and $s,p,m$ of the numerical proof are polylogarithmic in $M$.

For polylogarithmic word width $P$, parallel full adders compress three rows to two by shifting carries. With sign extension and $\lceil\log j\rceil+O(1)$ guard bits, $j$ rows reduce to two in $O(\log(j+1))$ depth. Balanced composition of carry functions finishes in $O(\log P)$ depth. Thus products, dot products and traces cost $O(\log(j+1)+\log P)$. Normalize a positive divisor to $y\in[1/2,1)$ and iterate $x\gets x(2-yx)$ from one. Residuals square. When $2^j$ first exceeds dividend bit length plus four, truncating the scaled quotient errs by at most one. Correct by multiplication and comparison. Denominator exponents at most double plus $O(P)$ per step, so $O(P^2)$ temporary bits suffice for exact iteration in depth $O(\log^2 P)$.

A root uses $O(Q+\log s)$ matrix stages of depth $O_{r,c,d}(n_0)$, an exponential $O(\log m)$ such stages and parallel divisions. The exact shifts and sums in~\eqref{eq:appB-dyadic-retract} cost $O_r(n_0)$ depth. Sharing intermediates gives polynomial size, and $O_{r,c,d}(\Pi n_0^2)$ depth follows (with the implicit constant reflecting the fixed parameters $r,c,d$ entering $\log s,\log P$ and the threshold $M_0$ on $M$).

Enumerate polynomially many headers (fixed number of dimensions, rounds and field widths), use row-major offsets, and select padded outputs by header equality and balanced OR. Gate names encode header, loop and matrix indices, stage, tree position and bit. Mixed-radix arithmetic, adjacent tree nodes and preceding iterations give predecessors. Compression sends $j$ rows to $2\lfloor j/3\rfloor+(j\bmod3)$. All counts and offsets fit $O(\log M)$ bits. Wire shifts by position and rationals by division, defaulting on invalid headers or zero divisors. Compare twice the estimate to the sum of supplied dyadic thresholds by parallel carries since error is $\le\beta/4$.

For separately encoded signed fields $m'2^e$ with at most $n_0^d$ bits per integer, valid nonzero components have $e\le n_0$ by the trace bounds. For zero mantissa or $e<-p-n_0^d$ output zero. Otherwise shift the mantissa by $e+p$ and truncate toward zero. Selecting among these shifts adds at most $2M2^{-p}$ error per matrix, counted as an input gate. For zero rounds output both scalar strategies one and copy the ordinary fixed-point scalar $L$. With exponent encoding truncate it as above to $p_0=n_0^d+\lceil c\log_2 n_0\rceil+4$ fractional places and clip to $[0,1]$. This branch uses no positive-round schedule.
\end{proof}

\begin{theorem}[Value-preserving one-round compression]
\label{thm:one-round-comp}
Every constant-round quantum or classical family admits a polynomial-time classical one-round referee preserving values within any inverse-polynomial $0<\gamma\le1$.
\end{theorem}

\begin{proof}
Choose polynomial-time available $0<g\le\gamma$ with polynomial reciprocal bound, using a supplied bound on $1/\gamma$ if needed. Take the least power of two $M\ge3/g$. Theorem~\ref{thm:finite-prec} at $\varepsilon=\tau=g/6$ gives a deterministic clipped dyadic $b$ within $g/3$ of $v$. Exact comparison puts $1\le j\le\lfloor Mb\rfloor$ in $\mathrm{PSPACE}$, ties included. Apply the one-round reduction with error $g/3$. Sample $j$ uniformly from $1,\dots,M$ and disclose it in both padded private questions. Both sides can combine optimal branch strategies, so the value equals the branch mean, within $g/3+1/M+g/3\le\gamma$ of $v$. The referee generates the tests without computing $b$.
\end{proof}

\section{Eliminating Question-Dimension Dependence: Classical and Coherent Questions}
\label{sec:app-coherent}

In this appendix we remove question dimensions from the per-layer child call count, leaving dependence only on answer lengths, rounds and accuracy. Classical questions allow separate updates on private histories. For coherent questions we first exhibit an explicit obstruction to naive prior-centered MMW with a scalar shift, and then use smooth dyadic spectral decomposition to convert regret on restricted tests into operator domination for every unilateral deviation.

Use $\log=\log_2$ and natural logarithms $\ln$. Round $i$ has questions $X_i,Y_i$ and answers $A_i,B_i$ of dimensions $x_i,y_i,a_i,b_i$. Put
\[
 c_i=\prod_{j\le i}x_j,\quad A_{\le i}=\prod_{j\le i}a_j,\quad
 B_{\le i}=\prod_{j\le i}b_j,\quad a_i^*=\max(a_i,b_i).
\]
Empty products equal one. Exchange roles for No, using $c_i=\prod_{j\le i}y_j$. Players and referee start independently. Each player's private quantum memory is unrestricted. The referee may adapt and create entanglement.

Assume a fixed synchronous schedule of $1\le r\le\poly(n)$ rounds, polynomial communication and polynomial-time uniform polynomial-size referee circuits with gate entries computable to error $2^{-p}$ in $\poly(n+p)$ space. Parameters are polynomial-bit rationals given or generated exactly in polynomial space, $0<\varepsilon,\tau\le1$, $1/\varepsilon,\lceil\log(1/\tau)\rceil\le\poly(n)$. Put
\[
 \alpha=\varepsilon/(5r),\quad K=1/\alpha,\quad b=2K,\quad
 f_s(G)=G(I+sG)^{-1}\quad(G\succeq0,\ s\ge0).
\]
We use $\langle G,Z\rangle=\Tr(GZ)$ on Hermitian matrices, ordinary partial traces and unnormalized Choi matrices.

\subsection{Classical-question quantum-answer games (CQ-QRG)}
\label{subsec:appC-cq}

Questions are \emph{classical} if at each transmission, for every play, their joint state with all other accessible systems $D$ has the form
\[
 \sum_{x,y}\ket{xy}\bra{xy}\otimes\Omega^D_{xy},
 \qquad \Omega^D_{xy}\succeq0,\quad \sum_{x,y}\Tr\Omega^D_{xy}=1 .
\]
The $\Omega^D_{xy}$ may contain entanglement. For a purified computational-basis measurement, trace out an untouched permanent archive. Copies may serve as controls. Reversible copying alone permits later interference.

Diagonal marginals alone are insufficient. Send half a Bell pair and test its return against the retained half. The question has state $I/2$ and identity transmission wins with certainty. Dephasing leaves a separable state, with Bell overlap at most $1/2$ after any local channel by convexity and the product-vector bound.

\begin{lemma}[Lossless block diagonalization]
\label{lem:cq-diag}
Dephasing either player's question legs preserves the payoff for each strategy pair. The resulting Yes prefixes are exactly
\[
 P_0=1,\qquad P_i=\bigoplus_{h=px}P_i[h],\qquad
 P_i[h]\succeq0,\quad \Tr_{A_i}P_i[px]=P_{i-1}[p],
 \quad \Tr P_i[h]=1 .
\]
Here $h$ is the private question history and $P_i[h]$ acts on $\bigotimes_{j\le i}A_j$.
\end{lemma}

\begin{proof}
Feeding halves of fresh $\sum_x\ket{x,x}$ pairs and tracing memory gives $\Tr_{A_i}P_i=P_{i-1}\otimes I_{X_i}$. Dephasing $\Delta_X$ removes off-diagonal question units in every prefix while fixing the joint state at transmission. Thus
\[
 u(P,Q)=u(\Delta_X P,Q)=u(P,\Delta_Y Q)=u(\Delta_X P,\Delta_Y Q).
\]
Diagonal blocks give the constraints, even at unreachable histories. Conversely, fix a purification per block. Each child purification with $A_i$ on the purifying side purifies its parent. Match Schmidt vectors of positive weight by a memory isometry, enlarging memory as necessary. Control by $p,x$ and retain the labels to realize all children together with all answer correlations. For general prefixes append a fresh entangled pair to the parent purification and apply the same argument.
\end{proof}

Let $C_i$ have as columns the purified referee vectors indexed by past messages and fresh questions. For $D_i=C_i^*C_i$, $W_i=D_i\otimes I_{A_iB_i}$, isometry gives $\Tr_{X_iY_i}D_i=W_{i-1}$, $W_0=1$. Including final answers gives a map $C$ with $C^*C=W_r$. Put $L_Y=C^*H_{\mathrm{acc}}C$, $L_N=W_r-L_Y$. Summing over private labels gives $\langle L_Y,P_r\otimes Q_r\rangle=u(P,Q)$ and $\langle W_r,P_r\otimes Q_r\rangle=1$. Define $\langle L\star Q,Z\rangle=\langle L,Z\otimes Q\rangle$. For $Q\succeq0$ sandwiching by $\sqrt Q$ before tracing proves order preservation.

\begin{lemma}[Causal coordinates and blockwise certificate]
\label{lem:cq-cert}
Fix both prefixes through round $i-1$. For $h=px$ and opposing histories $ky$ use question-diagonal compressions to set
\[
 R_h^\circ=\sum_{k,y}D_i[h,ky]\star Q_{i-1}[k],\quad
 R_h=(R_h^\circ+I/c_i)/2,\quad S_h=R_h\otimes I_{A_i}.
\]
Write $R_i,S_i$ for the direct sums and $S_p=S_{i-1}[p]$, with $S_0=1$. Then $\sum_x R_{px}=S_p$. For every alternative $P'$ define
\[
 Z_i(P')[h]=\sqrt{S_h}P'_i[h]\sqrt{S_h},\qquad
 \rho'_h=\Tr_{A_i}Z_i(P')[h]=\sqrt{R_h}P'_{i-1}[p]\sqrt{R_h}.
\]
For the current parent, $t_h=\Tr\rho_h\ge1/(2c_i)$, $\sum_h t_h=1$ and $\omega_h=\rho_h/t_h$. Its extensions are precisely
\[
 P_i[h]=t_h S_h^{-1/2}\widehat z_h S_h^{-1/2},
 \qquad \widehat z_h\succeq0,\quad\Tr_{A_i}\widehat z_h=\omega_h .
\]
The pullback $\Phi_i$ has unital completely positive components
\begin{equation}
\label{eq:appC-pullback}
 \begin{aligned}
 V_{px}&=\sqrt{R_{px}}S_p^{-1/2},\qquad
 \Phi_{i,p}(D)=\sum_x V_{px}^*D_{px}V_{px},\\
 \langle\Phi_i(D),Z_{i-1}(P')\rangle
 &=\sum_h\langle D_h\otimes I_{A_i},Z_i(P')[h]\rangle .
 \end{aligned}
\end{equation}
For adaptive positive semidefinite child certificates $G_{t,h}$ the update below produces $\widehat z_{t,h}$ and $D_h$ satisfying
\begin{equation}
\label{eq:appC-block-cert}
 D_h\otimes I_{A_i}\succeq\overline{f_\alpha(G_{t,h})}\succeq0,\qquad
 \langle D_h,\omega_h\rangle
 \le\overline{\langle G_{t,h},\widehat z_{t,h}\rangle}+3\alpha .
\end{equation}
Bars denote arithmetic means over iterations.
\end{lemma}

\begin{proof}
\emph{Proof strategy.}
Because classical questions decouple the Choi matrix into one independent answer block per private question history $h$, we normalize each block separately by its conditional weight $S_h$ and run smooth-sign MMW in dimension $A_{\le i}$ (or $B_{\le i}$), completely independent of question alphabet sizes. Combining the variational characterization of $f_s$, Petz marginal repair, and the general-initial-score quantum regret bound yields the blockwise certificate~\eqref{eq:appC-block-cert} while the UCP pullback~\eqref{eq:appC-pullback} recombines all histories uniformly for arbitrary deviations.

Contracting $W_i$ traces $B_i$, leaving $Q_{i-1}[k]$ and giving $S_h^\circ=R_h^\circ\otimes I_{A_i}\preceq2S_h$. Sum over $x$ using the referee trace equation and $x_i/c_i=1/c_{i-1}$. Hence $\sum_xR_{px}=S_p$, $\sum_h\Tr R_h=A_{\le i-1}$ and $\sum_x\Tr\rho'_{px}=\Tr Z_{i-1}(P')[p]$. Use $R_h\succeq I/(2c_i)$ for the mass bound. Inversion gives the extension formula. Now $\sum_xV_{px}^*V_{px}=I$ and $V_{px}Z_{i-1}(P')[p]V_{px}^*=\rho'_{px}$ prove~\eqref{eq:appC-pullback}. A deviation uses its own masses in coordinates fixed by the opposing parent.

Suppress $h$. Let $E,A$ be the marginal and answer spaces of dimensions $d,a$, and put $N=da$. For $s>0$ completing the square gives
\begin{equation}
\label{eq:appC-res-var}
 \Tr Y^*f_s(G)Y=
 \min_Z\big\{\Tr Z^*GZ+s^{-1}\|Y-Z\|_2^2\big\},
 \qquad Z_{\min}=(I+sG)^{-1}Y ,
\end{equation}
with Hilbert--Schmidt norm. Thus $f_s$ preserves order. For a unital Kraus sum $\Phi$, allowing separate minimizers in place of the images of a common $Z$ gives $f_s(\Phi(G))\succeq\Phi(f_s(G))$, including for averages. Also $f_s\circ f_t=f_{s+t}$ and $f_0(G)=G$.

For a Hermitian initial score $J_0$ run matrix multiplicative weights (MMW) for $1\le t\le T$ by
\begin{equation}
\label{eq:appC-mmw-update}
 \begin{aligned}
 J_t&=J_0+\eta\sum_{1\le v<t}H_v,\qquad z_t=e^{J_t}/\Tr e^{J_t},
 &m_t&=\Tr_A z_t,\\
 B_t&=\sqrt\omega\,m_t^{-1/2}\otimes I_A,\qquad
 \widehat z_t=B_t z_t B_t^*, &E_t&=m_t-\omega,\\
 F_t&=E_t(E_t^2+\xi^2 I)^{-1/2},\qquad \xi=\alpha/(Kd),
 &H_t&=f_\alpha(G_t)-KF_t\otimes I_A .
 \end{aligned}
\end{equation}
The repair has marginal $\omega$. In~\eqref{eq:appC-res-var} take $Y=\sqrt{z_t}$, $Z=B_tY$. The squared distance is $\|C'\|_2^2\le\|E_t\|_1$ for $C'=\sqrt{m_t}-\sqrt\omega$. Pair $E_t=\sqrt{m_t}C'+C'\sqrt\omega$ with $\operatorname{sign}C'$ and use $(\sqrt{m_t}+\sqrt\omega)_{jj}\ge|C'_{jj}|$ in a $C'$ eigenbasis. Since $0\le |x|-x^2/\sqrt{x^2+\xi^2}\le\xi$ and $f_\alpha(G_t)\preceq KI$,
\begin{equation}
\label{eq:appC-step-bound}
 \|H_t\|\le b,\qquad
 \langle H_t,z_t\rangle+K\langle F_t,\omega\rangle
 \le\langle G_t,\widehat z_t\rangle+\alpha .
\end{equation}

For $\mu=\overline{\langle H_t,z_t\rangle}$ every state $Z$ satisfies
\begin{equation}
\label{eq:appC-regret}
 \langle\bar H,Z\rangle\le\mu+
 \frac{\ln\Tr e^{J_0}-\langle J_0,Z\rangle+\Tr Z\ln Z}{\eta T}
 +\eta b^2/2 .
\end{equation}
Indeed, for $J=J_t+xH_t$ and $q(x)=\Tr e^J$, differentiation of the series gives $q'=\Tr H_t e^J$ and, in a $J$ eigenbasis,
\[
 q''=\sum_{j,k}|(H_t)_{jk}|^2\int_0^1 e^{(1-v)\lambda_j+v\lambda_k}\,dv
 \le\Tr e^J H_t^2\le b^2q .
\]
Expand both exponentials for the integral and use convexity for the inequality. The diagonal terms give $q''\ge(q')^2/q$. Integrate $0\le(\ln q)''\le b^2$ and telescope along the trajectory. At the final score use $\ln\Tr e^J\ge\langle J,Z\rangle-\Tr Z\ln Z$, by $\Tr e^J\ge\sum_j e^{J_{jj}}$ in a $Z$ eigenbasis and concavity of $\ln$ with weights the positive eigenvalues of $Z$.

Take $J_0=0$, $\eta=\alpha/b^2$ and
\[
 \ell_i^{\mathrm{cq}}=1+\lceil\log\max(A_{\le i},B_{\le i})\rceil,\qquad
 T_i^{\mathrm{cq}}=\lceil4\ell_i^{\mathrm{cq}}\alpha^{-4}\rceil .
\]
Here $N=A_{\le i}$ or $B_{\le i}$. Testing~\eqref{eq:appC-regret} on pure states gives $\bar H_h\preceq(\mu_h+2\alpha)I$ since $\ln N/(\eta T_i^{\mathrm{cq}})\le\alpha$. Thus $D_h=K\bar F_h+(\mu_h+2\alpha)I$ satisfies~\eqref{eq:appC-block-cert} by~\eqref{eq:appC-mmw-update} and~\eqref{eq:appC-step-bound}.
\end{proof}

\begin{theorem}[CQ-QRG]
\label{thm:cq-qrg}
For $R_{\mathrm{cq}}=n+\prod_i T_i^{\mathrm{cq}}$, value approximation within $\varepsilon+\tau$ takes deterministic time $2^{R_{\mathrm{cq}}^{O(1)}}$ and space $R_{\mathrm{cq}}^{O(1)}$ simultaneously. With polynomial-bit questions, polylogarithmic-qubit answers, $r=O(\log n/\log\log n)$ and a constant or inverse-polylogarithmic gap, decision lies in $\mathrm{PSPACE}$ (and $\mathrm{PromisePSPACE}$ for promises).
\end{theorem}

\begin{proof}
\emph{Proof strategy.}
At depth $i-1$, both sides run the blockwise MMW update~\eqref{eq:appC-mmw-update} across all private question histories in parallel while making only one recursive call to depth $i$ per iteration. The blockwise certificate~\eqref{eq:appC-block-cert} and UCP pullback~\eqref{eq:appC-pullback} preserve the two-sided resolvent invariant~\eqref{eq:appC-ind-inv} from the leaves to the root, giving the minimax sandwich~\eqref{eq:appC-root-sandwich} with child branching factor $T_i^{\mathrm{cq}}$ depending solely on answer dimensions.

A depth-$j$ call returns complete extensions $\widehat P,\widehat Q$, a scalar $w$ and a positive certificate $g_j$ for each side. Set
\[
 (p_Y,w_Y)=(u(P',\widehat Q),w),\qquad
 (p_N,w_N)=(1-u(\widehat P,Q'),1-w).
\]
For either side $\sigma\in\{Y,N\}$, with current prefix $C$ and arbitrary complete deviation $C'$, we maintain
\begin{equation}
\label{eq:appC-ind-inv}
 \langle g_j,Z_j(C)\rangle\le w_\sigma+3(r-j)\alpha,\qquad
 \langle f_s(g_j),Z_j(C')\rangle\ge
 \frac{p_\sigma}{1+2(s+(r-j)\alpha)}\quad(s\ge0).
\end{equation}
At a leaf take $w=u(P,Q)$ and
$g_r[h]=S_h^{-1/2}(\sum_k L_Y[h,k]\star Q_r[k])S_h^{-1/2}$
for Yes, and likewise for No. Since $L_\sigma\preceq W_r$, $0\preceq g_r\preceq2I$. Thus $\langle g_r,Z_r(C')\rangle=p_\sigma$ by cancellation and $f_s(g_r)\succeq g_r/(1+2s)$.

At depth $i-1$ both sides repair all blocks by~\eqref{eq:appC-mmw-update}, invert coordinates and make \emph{one} child call per iteration on the two full tables. Use $G_t=g_{i,t}$. Return the separately averaged extensions, $w=\overline{w_t}$ and $g_{i-1}=\Phi_i(D)$. Convexity preserves feasibility. By~\eqref{eq:appC-pullback}--\eqref{eq:appC-block-cert} the current pairing is at most
\[
 3\alpha+\overline{\sum_h t_h\langle g_{i,t}[h],\widehat z_{t,h}\rangle},
\]
which gives the first bound by induction. For deviations,~\eqref{eq:appC-res-var} and~\eqref{eq:appC-block-cert} give
\[
 f_s(g_{i-1})\succeq\Phi_i(f_s(D)),\qquad
 f_s(D)\otimes I_A\succeq f_s\big(\overline{f_\alpha(g_{i,t})}\big)
 \succeq\overline{f_{s+\alpha}(g_{i,t})}.
\]
Apply~\eqref{eq:appC-pullback} with the same $Z_i(C')$ in every summand and invoke~\eqref{eq:appC-ind-inv} at $s+\alpha$. The numerators average to $p_\sigma$ by linearity in the opposing extension. The returned $w$ need not equal the payoff of the two averages.

At the root $Z_0=1$. Taking $s=0$ and using $p_\sigma\le1$ yields $p_\sigma\le w_\sigma+5r\alpha$. Hence
\begin{equation}
\label{eq:appC-root-sandwich}
 w-\varepsilon\le\min_Q u(\widehat P,Q)\le v_-\le v_+
 \le\max_P u(P,\widehat Q)\le w+\varepsilon .
\end{equation}
Closedness and fixed traces give compactness. Taking $\varepsilon\downarrow0$ proves equality of values. Theorem~\ref{thm:coh-rec} supplies the joint precision and resource proof. Given a gap lower bound $\gamma$, take $\varepsilon=\tau=\gamma/8$. A midpoint accurate to $\gamma/8$ leaves margin $\gamma/8$. Here $\log T_i^{\mathrm{cq}}=O(\log\log n)$, so $\prod_iT_i^{\mathrm{cq}}=n^{O(1)}$.
\end{proof}

\subsection{Obstruction to naive prior-centered MMW with a scalar shift for coherent questions}
\label{subsec:appC-obstr}

For coherent questions keep every matrix entry. The same contraction and prefix equations give
\begin{equation}
\label{eq:appC-coh-coords}
 \begin{aligned}
 R_i^\circ&=D_i\star(Q_{i-1}\otimes I_{Y_i}),\qquad
 R_i=(R_i^\circ+I/c_i)/2,\quad S_i=R_i\otimes I_{A_i},\\
 \Tr_{X_i}R_i&=S_{i-1},\qquad W_i\star Q_i=R_i^\circ\otimes I_{A_i}\preceq2S_i,\\
 Z_i(P')&=\sqrt{S_i}P'_i\sqrt{S_i},\qquad
 \rho'=\Tr_{A_i} Z_i(P')=\sqrt{R_i}(P'_{i-1}\otimes I_{X_i})\sqrt{R_i},\\
 \Phi_i(D)&=S_{i-1}^{-1/2}\Tr_{X_i}(\sqrt{R_i}D\sqrt{R_i})S_{i-1}^{-1/2}.
 \end{aligned}
\end{equation}
Indeed $V_x=\sqrt{R_i}(S_{i-1}^{-1/2}\otimes\ket{x})$ gives $\Phi_i(D)=\sum_xV_x^*DV_x$, $\sum_x V_x^*V_x=I$ and $\sum_x V_xZ_{i-1}(P')V_x^*=\rho'$. Thus~\eqref{eq:appC-pullback} and the extension formula hold with mass one, $\omega=\rho$, $d=c_iA_{\le i-1}$.

\begin{proposition}[Scalar obstruction]
\label{prop:scalar-obstr}
Initialize~\eqref{eq:appC-mmw-update} at $J_0=\ln\sigma_\delta$,
$\sigma_\delta=((1-\delta)\omega+\delta I/d)\otimes I_A/a$,
and take $\eta=\alpha/b^2$, $D=K\bar F+hI$, $h=\mu+2\alpha$. Fix $\varepsilon=1/10$, $\alpha=1/100$ and $\delta=(\eta K)/10^4$. There is a family of finite-dimensional two-round games with qubit answers and a legal deviation of relative entropy $\Omega(\log\dim X_2)$ from this prior. For every sufficiently large integer $m=\dim X_2/2$ and every integer
\[
 10^4\le T\le10^{-9}\ln m ,
\]
the proposed certificate fails on that deviation. No scalar shift on the same trajectory satisfies both bounds in~\eqref{eq:appC-ind-inv}. The first construction allows arbitrary referee isometries. A polynomial-time uniform circuit family gives the same conclusions for $m=2^{n_{\mathrm{in}}}$.
\end{proposition}

\begin{proof}
\emph{Proof strategy.}
We construct a two-round single-player quantum game in which the second question mixes a high-weight coherent Bell register ($J=0$) with $m-1$ rare labels ($J>0$), while the acceptance projector couples the first answer qubit $C$ to the $J=0$ Bell state along a tilted vector $v$. Starting from the mixed prior $\sigma_\delta$ centered at $C=0$, the MMW trajectory stays trapped in an alternating-sign log-odds oscillation across the $J=0$ and $J>0$ sectors for $T\le 10^{-9}\ln m$ iterations, keeping the smooth-sign penalties so small on the $C=1$ sector that no scalar shift $hI$ can simultaneously satisfy the current upper bound on $C=0$ and the deviation lower bound on $C=1$. Replacing the exact $(1-1/m)$ label mixture by a $2n_{\mathrm{in}}$-coin uniform circuit preserves all spectral gaps and error margins.

All No ports and the first Yes question are trivial. Store the first answer $C$ and send $X_2=JU$ from the state
\[
 \sum_{j=0}^{m-1}\sqrt{p_j}\ket{j,j}_{J'J}\ket{\Phi^+}_{U'U},
 \quad p_0=1-1/m,\quad p_{j>0}=1/[m(m-1)] .
\]
Here $C,U$ and the final answer $A$ are qubits. Test $\Pi_v^C\otimes\Pi_0^{J'}\otimes\Phi^+_{U'A}$, with $\Pi_v=\ket{v}\bra{v}$, $v=\sqrt q\ket{0}+\sqrt{1-q}\ket{1}$, $q=1/16$, and normalized Bell projector $\Phi^+$. Sending $v$ and returning $U$ attains the upper bound $p_0$. Dephasing $JU$ in any basis gives at most $p_0/2$ by separability conditional on the first two tests.

For $\tau_J=(\diag p+I/m)/2$ we have $(\tau_J)_{00}=1/2$, $S_1=I_C$, $R_2=I_C\otimes\tau_J\otimes I_U/2$. With $\Pi=\Pi_v\otimes\Pi_0\otimes\Phi^+$ the acceptance Gram matrix is $p_0\Pi/2$. Thus $g_2=2p_0\Pi$ independently of repair, and $G=f_\alpha(g_2)=\gamma\Pi$, $\gamma=2p_0/(1+2\alpha p_0)$.

Fix first answer $0$, so $\omega=\Pi_0^C\otimes\tau_J\otimes I_U/2$. Sending $1$ and returning $U$ has Choi matrix $\Pi_1^C\otimes I_J\otimes2\Phi^+$, hence coordinate $z'=\Pi_1^C\otimes\tau_J\otimes\Phi^+$. On its support the prior equals $\delta I/(8m)$, giving
\[
 D_{\mathrm{rel}}(z'\Vert\sigma_\delta)
 =\ln(8m/\delta)-\ln2-\tfrac12\ln(m-1).
\]
With these parameters $K=100$, $u=\eta K=2.5\cdot10^{-5}$, $\delta=u/10^4$, $\xi=u/m$. After $n$ updates the $J=0$ Bell line ($k=1$) and its three-dimensional complement ($k=0$) have scores on $C$
\[
 B_{k,n}=\diag(\ln r_0,\ln r_1)+n\eta\gamma k\Pi_v-u\sum_{0\le j<n}F_j^H,
 \quad r_0=(1-\delta+\delta/m)/8,\quad r_1=\delta/(8m),
\]
where $F_n^H\otimes I_U$ is the restriction of $F_{n+1}$ to $J=0$. Put $U_n=\Tr(e^{B_{1,n}}+3e^{B_{0,n}})$ and let $V_n,W_n$ be the remaining unnormalized masses at $C=0,1$. With $Z_n=U_n+V_n+W_n$,
\[
 U_0=4(r_0+r_1)=(1-\delta)/2+\delta/m,\qquad
 V_0=1/2-\delta/(2m),\quad W_0=\delta(m-1)/(2m),\quad Z_0=1 .
\]
Set $(x,y,z)=(U_n,V_n,W_n)/Z_n$, $x_n=x$, $e_n=x-1/2$, $\ell_n=\ln[x/(1-x)]$, $M_n=(e^{B_{1,n}}+3e^{B_{0,n}})/Z_n$. With $\varphi(t)=t/\sqrt{1+t^2}$ and $\kappa=2u(1-1/m)$, tracing the two sector projections to $I_U/2,3I_U/2$ gives the closed recursion
\[
 \begin{aligned}
 F_n^H&=\varphi((M_n-\Pi_0/2)/(2\xi)),&
 f_{0,n}&=\varphi((y-1/2)/\kappa),& f_{1,n}&=\varphi(z/\kappa),\\
 V_{n+1}&=V_ne^{-uf_{0,n}},&
 W_{n+1}&=W_ne^{-uf_{1,n}} .
 \end{aligned}
\]

We prove that $\ell_n$ alternates in sign starting negative and, for $1\le n\le10^{-9}\ln m$, satisfies
\[
 0.02\le|\ell_n|/u\le1.01,\qquad
 \max_{i,j}|(F_n^H-\operatorname{sgn}(\ell_n)\diag(1,-1))_{ij}|
 \le\nu=10^{-5}.
\]
Initially $-0.001u<\ell_0<0$, $F_0^H$ is diagonal and its first entry tends to $-1$.

\medskip\noindent\emph{Sign estimate.}
Assume the magnitude bound and previous off-diagonal bounds. With $L_m=\ln m$, the diagonal differences are $L_m+O_\delta(1)$ initially and change by at most $(2+\gamma/K)n u$, staying in $[0.99L_m,1.01L_m]$. The Bell off-diagonal divided by $n u$ is within $\nu$ of $\gamma\sqrt{q(1-q)}/K$, hence in $[0.003,0.005]$. The complementary entry has modulus at most $\nu n u$. Leading eigenvector angles from $\ket{0}$ satisfy
\[
 0.002\,n u/L_m\le\theta_1\le2\cdot10^{-16},\qquad
 |\theta_0|\le0.005\theta_1
\]
by the double-angle tangent formula. Each smaller exponential weight is at most $m^{-0.99}=o(\theta_1^2)$ times its larger one, uniformly since $n\ge1$. Let $a'$ be the leading Bell weight divided by $Z_n$. As $B_{1,n}\succeq B_{0,n}$, $a'\ge0.24x$. Writing $M_n=\left(\begin{smallmatrix}x-w&v'\\v'&w\end{smallmatrix}\right)$, expansion in the two eigenbases gives
\[
 0.95a'\theta_1\le|v'|\le2\theta_1,\qquad 0\le w\le1.1a'\theta_1^2 .
\]
Indeed the three other leading vectors contribute at most $0.015a'\theta_1$ to the off-diagonal and $3a'(0.005\theta_1)^2$ to $w$. Since $e_n=\tfrac12\tanh(\ell_n/2)$, $0.49<x<0.51$ and $0.004u\le|e_n|\le0.26u$. Consequently
\[
 \det(M_n-\Pi_0/2)=(e_n-w)w-(v')^2\le-0.8(a'\theta_1)^2 .
\]
Both absolute eigenvalues exceed $0.4(a'\theta_1)^2\gg2\xi$ uniformly since the norm is below two. Smoothing thus changes the sign by $o(1)$. The exact sign has first row $(e_n-2w,2v')$ normalized to unit length and opposite diagonal entries. Its off-diagonal modulus is below $10^{-7}$, proving the estimate.

\medskip\noindent\emph{Mass estimate.}
Interpolate scores linearly over one step. The derivative of $\ln U/u$ is the conditional Gibbs mean of $(\gamma/K)k\Pi_v-F_n^H$. The same gap estimate at fractional steps gives angles below $10^{-14}$ and relative secondary weights $o(1)$ even on step zero. Thus adding $(F_n^H)_{00}$ gives $(\gamma/K)q$ times the conditional Bell mass within $10^{-7}$. This mass lies in $[1/4,1]$ by eigenvalue monotonicity. Integrating gives
\[
 0.0001\le u^{-1}\ln(U_{n+1}/U_n)+(F_n^H)_{00}\le0.0014 .
\]
While signs alternate from negative, prefix sign sums are nonpositive. Thus $U_n\ge U_0$ since $0.0001>\nu$, and $W_n\le W_0$ gives $z\le2\delta$. By Lipschitz continuity $-f_{0,n}=\varphi((e_n+z)/\kappa)$ differs from $\varphi(e_n/(2u))$ by less than $0.0002$. Mixing in $W_n$ changes the scaled log increment of $V_n$ by at most $4z/(1-x)$ by the mean value theorem. Hence
\[
 \ell_{n+1}/u=\ell_n/u-\operatorname{sgn}\ell_n-\varphi(e_n/(2u))+\epsilon_n,
 \qquad|\epsilon_n|\le0.002 .
\]
This gives $0.99<\ell_1/u<1.01$. For $0.02\le t=|\ell_n|/u\le1.01$ the $\tanh$ formula gives $0.11t\le\varphi(|e_n|/(2u))\le0.13t$. The next sign reverses and the scaled magnitude lies in $[1-0.89(1.01)-0.002,1-0.87(0.02)+0.002]\subset[0.02,1.01]$. This closes the induction.

By convexity of the log trace, $\eta T\mu\le\ln Z_T$. Alternation gives
$\ln Z_T=\ln(U_T/U_0)+\ln(x_0/x_T)\le(0.0014+\nu)uT+2u$
since $d\ln x/d\ell=1-x\le0.51$,
so $h\le0.161+200/T$. Also $\overline{F^H_{11}}\le\nu+1/T$ and $0\le f_{1,n}<0.00011$. Thus for $d_j=\langle\Phi_2(D),\Pi_j^C\rangle$,
\[
 d_1=h+\tfrac K2(\overline{F^H_{11}}+\bar f_1)
 \le0.167+250/T<0.20,\qquad
 \langle G,z'\rangle=\frac{p_0(1-q)}{1+2\alpha p_0}
 \ge\frac{p_0(1-q)}{1+2\alpha}>0.90 .
\]
This violates~\eqref{eq:appC-block-cert} and~\eqref{eq:appC-ind-inv} at $s=0$. Also $V_T\le U_Te^{-\ell_T}$, $V_0\ge U_0$ give $-\bar f_0\le0.00141+2.01/T$. As $-\overline{F^H_{00}}\le\nu+1/T$, any scalar shift gives $d_1-d_0\le0.077+200.5/T<0.098$. Since the first answer is $0$, $w\le p_0q$. Thus~\eqref{eq:appC-ind-inv} requires $d_0\le p_0q+3\alpha\le0.0925$ and $d_1>0.90$. This proves the need for a nonscalar correction in this update.

For fixed $m$ the obstruction persists for small full-rank perturbations of the parent. The mixed prior stays positive,~\eqref{eq:appC-mmw-update} is continuous, and $h$ cancels between deviation and current pairings. The strict gap thus persists for all finitely many indicated $T$.

\medskip\noindent\textbf{Uniform circuit family.}
Take $m=2^{n_{\mathrm{in}}}$ and use $n_{\mathrm{in}}$ as the input length. Draw two independent uniform $n_{\mathrm{in}}$-bit strings. If the first is zero, send the second as $J$. Otherwise send $J=0$. Retain the label privately in $J'$. Prepare the same Bell pair on $U'U$ and use the same three tests. For the first test, let
\[
 R_v=\begin{pmatrix}\sqrt q&-\sqrt{1-q}\\ \sqrt{1-q}&\sqrt q\end{pmatrix}.
\]
Since $R_v\ket{0}=v$, applying $R_v^*$ to $C$ and testing for zero implements $\Pi_v$. This one additional fixed gate has entries computable to $p$ places in space polynomial in $p$. The Bell preparation and test use Hadamard and CNOT gates. The circuit uses $2n_{\mathrm{in}}$ fair bits and has polynomial size and a polynomial-time generator.

Only the diagonal distribution of $J$ enters the question Gram matrix, and only the zero-label block enters the acceptance Gram matrix. The pair $U'U$ remains coherent. Now
\[
 \begin{aligned}
 p_0&=1-1/m+1/m^2,& p_j&=1/m^2\quad(j>0),\\
 w_0&=(\tau_J)_{00}=1/2+1/(2m^2),&
 (\tau_J)_{jj}&=(1-w_0)/(m-1)\quad(j>0).
 \end{aligned}
\]
The same conjugation gives $g_2=(p_0/w_0)\Pi$ and $G=\gamma\Pi$ with $\gamma=(p_0/w_0)/(1+\alpha p_0/w_0)$. The deviating coordinate is still $z'=\Pi_1^C\otimes\tau_J\otimes\Phi^+$. Its relative entropy in nats is
\[
 D_{\mathrm{rel}}(z'\Vert\sigma_\delta)
 =\ln(8m/\delta)-H_{\mathrm{bin}}(w_0)-(1-w_0)\ln(m-1)
 =\tfrac12\ln m+O_\delta(1),
\]
where $H_{\mathrm{bin}}(w)=-w\ln w-(1-w)\ln(1-w)$.

On each of the four Bell basis vectors at $J=0$, the uniform part of the prior contributes $\delta/(8m)$ to each diagonal entry on $C$. Thus the initial weights and masses are
\[
 \begin{aligned}
 r_0&=(1-\delta)w_0/4+\delta/(8m),& r_1&=\delta/(8m),\\
 U_0&=4(r_0+r_1)=(1-\delta)w_0+\delta/m,\\
 V_0&=(1-\delta)(1-w_0)+\delta(m-1)/(2m),&
 W_0&=\delta(m-1)/(2m).
 \end{aligned}
\]
In particular $U_0+V_0+W_0=1$ and $V_0\ge U_0$ for sufficiently large $m$. Keep the log odds $\ell_n=\ln[x/(1-x)]$. The changed terms in the recursion are
\[
 \begin{aligned}
 F_n^H&=\varphi((M_n-w_0\Pi_0)/(2\xi)),&
 f_{0,n}&=\varphi((y-(1-w_0))/\kappa),\\
 e_n&=x-w_0=\tfrac12\tanh(\ell_n/2)-1/(2m^2).
 \end{aligned}
\]

Initially $-0.001u<\ell_0<0$ for all sufficiently large $m$, and $F_0^H$ is diagonal with first entry tending to $-1$. On $0.02\le|\ell_n|/u\le1.01$ the shift $1/(2m^2)=o(u)$ gives $\operatorname{sgn}e_n=\operatorname{sgn}\ell_n$ and $0.00499\le |e_n|/u\le0.253$ by evaluating the two endpoints. The initial diagonal gap is still $\ln m+O_\delta(1)$, and $\gamma\sqrt{q(1-q)}/K$ has the same limit as before. Thus the angle estimates hold with the same bounds. In particular
\[
 \det(M_n-w_0\Pi_0)=(e_n-w)w-(v')^2\le-0.8(a'\theta_1)^2,
\]
so the sign estimate applies afresh at each step. The conditional Bell mass still lies in $[1/4,1]$, and the limiting bounds on its contribution to the scaled log increment of $U_n$ are $\gamma_\infty q/(4K)$ and $\gamma_\infty q/K$, where $\gamma_\infty=2/(1+2\alpha)$. Both lie strictly inside $[0.0001,0.0014]$ with room for the $10^{-7}$ error. Since $y-(1-w_0)=-e_n-z$, the mass estimate gives the same log-odds recurrence with $|\epsilon_n|\le0.002$. For $t=|\ell_n|/u$ in the indicated interval, $0.11t\le\varphi(|e_n|/(2u))\le0.13t$ still holds uniformly. The first step and the sign-reversal induction therefore give the same bounds throughout the stated range of $T$.

Writing $h_{\mathrm{shift}}$ for the scalar shift, we now have
\[
 d_j=h_{\mathrm{shift}}+K\big(w_0\overline{F^H_{jj}}+(1-w_0)\bar f_j\big).
\]
Since $|\overline{F^H_{jj}}-\bar f_j|\le2$, replacing the equal sector weights by $w_0,1-w_0$ changes each pairing by at most $K/m^2$. For the proposed shift this gives $d_1\le0.167+250/T+K/m^2<0.20$, whereas
\[
 \langle G,z'\rangle=\frac{p_0(1-q)}{1+\alpha p_0/w_0}
 \ge\frac{p_0(1-q)}{1+2\alpha}>0.90 .
\]
For every scalar shift, $d_1-d_0\le0.077+200.5/T+2K/m^2<0.098$ for all sufficiently large $m$. Equation~\eqref{eq:appC-ind-inv} still requires $d_0\le p_0q+3\alpha\le0.0925$ and $d_1>0.90$. This proves both failures for the uniform family.
\end{proof}

\subsection{Coherent quantum questions via smooth dyadic spectral decomposition}
\label{subsec:appC-coh}

We work on $E\otimes A$ as in~\eqref{eq:appC-mmw-update}, with $2^{-M}I\preceq\omega\preceq I$ for a known integer $M\ge1$. For $a=\dim A\le a_i^*$ take
\[
 \begin{aligned}
 U&=3b,\quad m_0=\lceil\log(256(a_i^*)^2U/\alpha)\rceil,\quad p_0=2m_0,\\
 L&=\lceil4Up_0(p_0+1)/\alpha\rceil,\quad
 \ell_i^{\mathrm{coh}}=L+2\lceil\log a_i^*\rceil+6,\\
 \eta&=\alpha/(2b^2),\qquad T=T_i^{\mathrm{coh}}=\lceil8\ell_i^{\mathrm{coh}}/(\alpha\eta)\rceil .
 \end{aligned}
\]
The prior is $\sigma=\omega\otimes I_A/a$. For every $Y\succeq0$,
\[
 Y\preceq a(\Tr_A Y)\otimes I_A .
\]
Indeed, split a vector by answer index and apply $\sqrt Y$. The squared norm of the sum is at most $a$ times the sum of squared norms, and each diagonal block is bounded by the partial trace. This bounds extensions of $\omega$ by $a^2\sigma$, whereas deviations may change the marginal.

\begin{lemma}[Weighted regret]
\label{lem:weighted-regret}
Let $N_0$ be the smallest power of two at least $(M+\lceil\log a\rceil+1)^2$. Run~\eqref{eq:appC-mmw-update} with
\begin{equation}
\label{eq:appC-init-score}
 J_0=N_0(\sigma^{1/N_0}-I).
\end{equation}
Put
\begin{equation}
\label{eq:appC-X-Cstar}
 \beta=\mu+\alpha,\qquad X=\bar H-\beta I,\qquad C_*=16a^2 2^L .
\end{equation}
Then $\|X\|\le U$ and every test matrix $P$ satisfies
\begin{equation}
\label{eq:appC-test-regret}
 0\preceq P\preceq C_*\sigma\quad\Longrightarrow\quad
 \Tr(XP)\le\alpha/8 .
\end{equation}
\end{lemma}

\begin{proof}
Iterated square roots implement~\eqref{eq:appC-init-score}. For an eigenvalue $x$ of $\sigma$, $v=-\ln x\le\sqrt{N_0}$, so
$0\le N_0(e^{-v/N_0}-1)+v\le v^2/(2N_0)\le1/2$.
Thus $\ln\sigma\preceq J_0\preceq\ln\sigma+I$, $J_0\preceq0$ and $\ln\Tr e^{J_0}\le1$. Equation~\eqref{eq:appC-step-bound} gives $\|X\|\le2b+\alpha$.

For $t=\Tr P>0$, $Z=P/t\preceq(C_*/t)\sigma$, whence $D_{\mathrm{rel}}(Z\Vert\sigma)=\Tr Z(\ln Z-\ln\sigma)\le\ln(C_*/t)$. Indeed inversion reverses order by congruence and diagonalization, so
$\ln A=\int_0^\infty((1+v)^{-1}I-(A+vI)^{-1})\,dv$
preserves order. Add $\delta I$ on both sides before taking logarithms, pair with $Z$ and let $\delta\downarrow0$ to cover singular $Z$. By~\eqref{eq:appC-regret},
\[
 \Tr(XP)\le
 t\left(\frac{1+\ln C_*}{\eta T}+\frac{\eta b^2}2-\alpha\right)
 +\frac{t\ln(1/t)}{\eta T}.
\]
The bracket is at most $-5\alpha/8$ since $1+\ln C_*\le\ell_i^{\mathrm{coh}}$. Use $t\ln(1/t)\le1/e$ even for $t>1$. The zero test is immediate.
\end{proof}

Our goal is a positive matrix on $E$ satisfying
\begin{equation}
\label{eq:appC-loc-goal}
 X\preceq C_{\mathrm{loc}}\otimes I_A,\qquad
 \Tr(\omega C_{\mathrm{loc}})\le5\alpha/8 .
\end{equation}
When acting on $E\otimes A$, functions of $\omega$ implicitly carry $I_A$.

\begin{lemma}[Smooth dyadic windows]
\label{lem:dyadic-windows}
For $2^{-M}\le x\le1$ set $\phi_j(x)=x^2/(x^2+2^{-2j})$ and
\[
 q_0=\phi_0,\qquad q_j=\phi_j-\phi_{j-1}\ (0<j<M),\qquad q_M=1-\phi_{M-1}.
\]
Then $Q_j=q_j(\omega)$, extended by zero outside $[0,M]$, form a positive partition of unity with
\begin{equation}
\label{eq:appC-filter-bounds}
 \|\omega Q_j\|\le2\cdot2^{-j},\qquad \sum_j2^{-j}Q_j\preceq4\omega .
\end{equation}
For $1-L\le l\le M$ put $W_l=\sum_{l\le j<l+L}Q_j$ and $V_l=\sqrt{W_l}$, using $W_l$ locally for a window. Then
\begin{equation}
\label{eq:appC-window-bounds}
 \sum_l W_l=LI,\quad \|\omega W_l\|\le4\cdot2^{-l},\quad
 \sum_l2^{-l}W_l=(2^L-1)\sum_j2^{-j}Q_j\preceq4\cdot2^L\omega .
\end{equation}
\end{lemma}

\begin{proof}
The sum telescopes. With $z=2^jx$, interior functions equal $3z^2/((1+z^2)(4+z^2))$. Since $q_0=x^2/(1+x^2)$, $q_M=4/(4+(2^Mx)^2)$ and $2^{-M}\le x\le1$, all satisfy $0<q_j\le\min(1,z^2,4/z^2)$. Use $\min(z,4/z)\le2$. For $z\le1$ sum $2^jx^2$, for $z>1$ sum $2^{-j}$, each at most $2x$. This proves~\eqref{eq:appC-filter-bounds}. Sum its norm bound and count starts $j-L+1,\dots,j$ per index for~\eqref{eq:appC-window-bounds}, even if $L>M$.
\end{proof}

\begin{lemma}[Window correction and nearby bands]
\label{lem:window-corr}
Set $\theta=\alpha/(4a^2)$ and
\begin{equation}
\label{eq:appC-Cwin-def}
 Y_l=V_lXV_l,\qquad J_l^+=\tfrac12(Y_l+\sqrt{Y_l^2+\theta^2I}),\qquad
 C_{\mathrm{win}}=\frac aL\sum_l V_l(\Tr_A J_l^+)V_l .
\end{equation}
Then
\begin{equation}
\label{eq:appC-Cwin-bound}
 C_{\mathrm{win}}\otimes I_A\succeq L^{-1}\sum_l W_l X W_l,\qquad
 \Tr(\omega C_{\mathrm{win}})\le\alpha/4 .
\end{equation}
The omitted terms at band distances at most $p_0$ have total operator norm at most $\alpha/4$.
\end{lemma}

\begin{proof}
Spectral calculus gives $(Y_l)_+\preceq J_l^+\preceq(Y_l)_++\theta I/2$. Apply partial-trace domination to $J_l^+$ and sandwich by $V_l$ to obtain the first bound. Smoothing adds at most $a^2\theta/2=\alpha/8$ in expectation by~\eqref{eq:appC-window-bounds}. With $\Pi_l$ the positive spectral projection of $Y_l$, cyclicity and $(Y_l)_+=\Pi_lY_l\Pi_l$ express the unsmoothed cost as $\Tr(XP_{\mathrm{win}})$ for
\begin{equation}
\label{eq:appC-Pwin}
 P_{\mathrm{win}}=\frac aL\sum_l V_l\Pi_l(\omega W_l\otimes I_A)\Pi_l V_l
 \preceq\frac{4a}L\sum_l2^{-l}W_l\otimes I_A
 \preceq(C_*/L)\sigma .
\end{equation}
The first inequality bounds the compression by $\|\omega W_l\|I$ without commuting $\Pi_l$ past $\omega$. Applying~\eqref{eq:appC-test-regret} once to this single positive test proves~\eqref{eq:appC-Cwin-bound}.

Two indices occur together at exactly $(L-|k-j|)_+$ starts. Expanding the partition on both sides gives
\begin{equation}
\label{eq:appC-band-decomp}
 X-L^{-1}\sum_l W_l X W_l
 =\sum_{s=1}^M\nu_s(B_s+B_s^*),\quad
 B_s=\sum_{k=0}^{M-s}Q_k X Q_{k+s},\quad \nu_s=\min(1,s/L).
\end{equation}
Since $\sum Q_k^2\preceq I$, Cauchy--Schwarz on $(Q_kv)_k,(Q_{k+s}w)_k$ gives $\|B_s\|\le U$. Therefore
\begin{equation}
\label{eq:appC-nearby-norm}
 \left\|\sum_{s=1}^{\min(M,p_0)}\nu_s(B_s+B_s^*)\right\|
 \le Up_0(p_0+1)/L\le\alpha/4 .
\end{equation}
\end{proof}

\begin{lemma}[Restoring distant coherences]
\label{lem:far-coh}
The remaining terms of~\eqref{eq:appC-band-decomp} admit an upper bound $C_{\mathrm{far}}\otimes I_A$ with $C_{\mathrm{far}}\succeq0$, $\Tr(\omega C_{\mathrm{far}})\le\alpha/8$.
\end{lemma}

\begin{proof}
For $p_0<s\le M$, $j=k+s$, put $\delta_s=U2^{-\lfloor s/2\rfloor}$ and $T_{kj}=Q_jXQ_kXQ_j$. Completing the square gives
\begin{equation}
\label{eq:appC-complete-sq}
 \delta_sQ_k+\delta_s^{-1}T_{kj}-Q_kXQ_j-Q_jXQ_k
 =\delta_s^{-1}(\delta_s I-XQ_j)^*Q_k(\delta_s I-XQ_j)\succeq0 .
\end{equation}
Here $T_{kj}\succeq0$, so
\begin{equation}
\label{eq:appC-Cs-def}
 C_s=\sum_{k=0}^{M-s}
 \left(\delta_s Q_k+\frac a{\delta_s}\Tr_A T_{k,k+s}\right)
 \quad\text{satisfies}\quad C_s\otimes I_A\succeq B_s+B_s^* .
\end{equation}
The placement of the larger index on the outside is essential. By cyclicity and positivity,
\[
 \Tr[(\omega\otimes I_A)T_{kj}]
 \le\|\omega Q_j^2\|\Tr[(Q_k\otimes I_A)X^2]
 \le 2\cdot2^{-j}U^2 a\Tr_E Q_k .
\]
Using $\sum_k2^{-k}\Tr_E Q_k\le4$ from~\eqref{eq:appC-filter-bounds} gives
\begin{equation}
\label{eq:appC-Cs-trace}
 \Tr(\omega C_s)
 \le\delta_s+8a^2U^2 2^{-s}/\delta_s
 \le9a^2U2^{-\lfloor s/2\rfloor}.
\end{equation}
The tail $\sum_{s>2m_0}2^{-\lfloor s/2\rfloor}=3\cdot2^{-m_0}$ counts the first scale once and each subsequent scale twice. Hence
\begin{equation}
\label{eq:appC-Cfar-bound}
 C_{\mathrm{far}}=\sum_{s=p_0+1}^M\nu_s C_s,\qquad
 \Tr(\omega C_{\mathrm{far}})\le27a^2U2^{-m_0}\le\alpha/8 ,
\end{equation}
including the empty sum.
\end{proof}

Combining~\eqref{eq:appC-Cwin-bound}--\eqref{eq:appC-Cfar-bound} proves~\eqref{eq:appC-loc-goal} with
\begin{equation}
\label{eq:appC-Cloc-D}
 C_{\mathrm{loc}}=C_{\mathrm{win}}+(\alpha/4)I+C_{\mathrm{far}},\qquad
 D=K\bar F+\beta I+C_{\mathrm{loc}}.
\end{equation}
Indeed $D\otimes I_A-\overline{f_\alpha(G_t)}=C_{\mathrm{loc}}\otimes I_A-X\succeq0$, hence $D\succeq0$. By~\eqref{eq:appC-step-bound} the current cost exceeds $\overline{\langle G_t,\widehat z_t\rangle}$ by at most $(1+1+5/8)\alpha<3\alpha$. This proves both parts of~\eqref{eq:appC-block-cert} without any spectral restriction on a deviation.

\begin{remark}[Operator-norm growth of the distant-coherence term]
\label{rem:appC-cfar-norm}
Both $T_i^{\mathrm{coh}}$ and the weighted bound $5\alpha/8$ are independent of question dimensions, while trace one forces $J=M+1\ge1+\log d$ spectral bands. Even $\|C_{\mathrm{far}}\|$ itself can grow as $\Omega(\sqrt d)$. Take one round, trivial No, $d=2^h$, $a=2$, $\alpha=1/5$. Send the question leg of a purification of
$R^\circ=\Pi_0/2+I/(2d)$, so $\omega=R=\Pi_0/4+3I/(4d)$. Use leaf $G=\Phi^+/2$ on the first two levels and answer. The reference-answer effect is $G$ conjugated by $(R^\circ)^{-1/2}\sqrt R\otimes I$, valid since $R^\circ\succeq2R/3$. The penalty and scalar vanish at entry $(00,11)$, so $X_{00,11}=5/22$. For $k=2,j=h$ both filter values below stay bounded away from zero and eventually $\nu_{h-2}=1$. Thus $\bra{1}C_{\mathrm{far}}\ket{1}$ is at least
\[
 \frac{2(5/22)^2}{\delta_{h-2}}q_h(3/(4d))^2q_2(1/4+3/(4d)).
\]
The next resolvent caps the gain contribution at $K$.
\end{remark}

\begin{theorem}[Coherent recursion and finite precision]
\label{thm:coh-rec}
Put $\Pi_j=\prod_{i\le j}T_i^{\mathrm{coh}}$, $R_{\mathrm{coh}}=n+\Pi_r$. A deterministic machine computes a dyadic value estimate within $\varepsilon+\tau$ in time $2^{R_{\mathrm{coh}}^{O(1)}}$ and space $R_{\mathrm{coh}}^{O(1)}$, with
\[
 T_i^{\mathrm{coh}}=O\!\left((r/\varepsilon)^6
 (1+\log a_i^*+\log(r/\varepsilon))^2\right).
\]
\end{theorem}

\begin{proof}
\emph{Proof strategy.}
We substitute the smooth dyadic certificate~\eqref{eq:appC-Cloc-D} into the simultaneous recursion of Theorem~\ref{thm:cq-qrg} using the rational-root initial score~\eqref{eq:appC-init-score}, avoiding matrix logarithms and hard spectral projections altogether. To execute both Theorem~\ref{thm:cq-qrg} and the coherent recursion in finite precision, we derive a doubly exponential ancestor-only spectral floor $\lambda_i\ge 2^{-8(u+1)}\lambda_{i-1}^2$ that validates $M=16(u+1)2^r\le 16(u+1)\Pi_r$ independently of question dimensions, bound every intermediate norm and filter denominator, and implement all square roots, inverse roots and exponentials via Newton--Schulz and truncated Taylor series evaluated depth first.

Run the recursion of Theorem~\ref{thm:cq-qrg} with~\eqref{eq:appC-coh-coords},~\eqref{eq:appC-init-score},~\eqref{eq:appC-mmw-update}, leaf $S_r^{-1/2}(L_Y\star Q_r)S_r^{-1/2}$ and its No counterpart. Compute~\eqref{eq:appC-Cloc-D} once after averaging and return $\Phi_i(D)$. Now~\eqref{eq:appC-block-cert} and~\eqref{eq:appC-coh-coords} give~\eqref{eq:appC-ind-inv}--\eqref{eq:appC-root-sandwich} with mass one subject to the spectral bound below. Use $L=O(\alpha^{-2}p_0^2)$ and $T=O(\alpha^{-4}\ell_i^{\mathrm{coh}})$ for the iteration estimate.

\medskip\noindent\emph{Spectral bound.}
For either schedule $\cT_i$ put $\Pi_j=\prod_{i\le j}\cT_i$, $\mathcal{R}=n+\Pi_r$, $h_i^*=\eta b\cT_i$. Choose an integer $u\ge16$ bounding $n,r$, purified gate count, path-pair address length including ports, dimension and parameter bit lengths, $\lceil\log(1/\tau)\rceil$, $\cT_i$, $4(h_i^*+1)$ and any $p_0,L$ used. Require $2^u$ to bound the schedule coefficients and reciprocals including $\xi^{-2},\theta^{-2}$. This takes $u=\mathcal{R}^{O(1)}$ independently of $M$. Set
\[
 M=16(u+1)2^r\le16(u+1)\Pi_r \qquad (\cT_i\ge2).
\]
Let $\lambda_i$ be the least current prefix eigenvalue over blocks and players on a branch, $\lambda_0=1$. Then
\[
 \lambda_{\min}(\omega)\ge\lambda_{i-1}/(2c_i),\quad
 \|R_i\|\le A_{\le i-1},\quad (2c_i)^{-1}\le t_h\le1
\]
by causality and $\Tr R_i=A_{\le i-1}$, taking $t_h=1$ for coherent questions. For any $N_0$, $0\succeq J_0\succeq\ln\sigma$ by $e^x\ge1+x$, also valid for zero scores. Comparing extreme eigenvalues with $\|J_t-J_0\|\le h_i^*$ gives
\[
 \lambda_{\min}(z_t)\ge e^{-2h_i^*}\lambda_{\min}(\omega)/(aN),\qquad
 I\succeq m_t\succeq\lambda_{\min}(z_t)I .
\]
Thus $B_t^*B_t\succeq\lambda_{\min}(\omega)I$. Restoring mass and inverting coordinates gives each side the lower bound
\[
 \frac{e^{-2h_i^*}\lambda_{i-1}^2}{(2c_i)^3 A_{\le i-1}aN}
 \ge 2^{-8(u+1)}\lambda_{i-1}^2 ,
\]
using $e^{2h_i^*}\le2^u$. Hence $\lambda_i\ge2^{-8(u+1)}\lambda_{i-1}^2$ and $-\log\lambda_i\le8(u+1)(2^i-1)$. This implies $\omega\succeq2^{-M}I$.

Induct on remaining depth, then iteration number. The parent bound validates $\omega$. Earlier positive returns give~\eqref{eq:appC-step-bound}, validating the next child's input. Depth induction then gives its positive return, starting with the leaves. All children use the same parent, so squaring occurs only along ancestors.

\medskip\noindent\emph{Matrix errors.}
Count sums, products, traces, permutations, reciprocals, roots, inverse roots and Hermitian exponentials as gates, acting simultaneously on classical blocks. Square inverse roots for inverses. Depth $j$ has $\Pi_j$ calls. Initial roots, $M+1$ filters, $M+L$ windows and $O(M^2)$ distant pairs add $\poly(M+u)$ gates per node. Counting the serialized schedule gives depth $D_0\le(r+1)\Pi_r\poly(M+u)$.

Put $v_0=M+u+10$, $q=4096v_0^2$, $H_0=4v_0$. Ideal norms and reciprocal divisor magnitudes are at most $2^q$, root inputs at least $2^{-q}I$, score norms at most $H_0-1$.
\begin{itemize}
\item Use $\Tr W_i=A_{\le i}B_{\le i}$, $\Tr P_i=c_i$ and the spectral bounds above. Score norms are at most $M+\lceil\log a\rceil+1+h_i^*$, so exponential traces lie in $[Ne^{-H_0},Ne^{H_0}]$. Initial, sign, positive-part and resolvent root inputs have lower bounds $2^{-M}/a,\xi^2,\theta^2,1$ respectively.
\item Invert filter denominator factors separately. Each is at least $2^{-2M}$. For $0<j<M$, with $b'=2^{-2j}$,
$q_j(x)=3x^2b'/((x^2+b')(x^2+4b'))\ge2^{-4M-1}$.
Both endpoints obey the same bound, hence so does every window.
\item By~\eqref{eq:appC-window-bounds}--\eqref{eq:appC-Cwin-def}, $\|C_{\mathrm{win}}\|\le a^2(U+1)$. Each distant term has norm at most $U+a^2U2^{M/2}$ by partial trace. Thus partial sums and $D$ lie within $2^{16v_0}$. Unital positive pullbacks contract Hermitian norm. Other contractions take fewer than 32 such factors and 32 dimension factors $\le2^u$, within $2^q$.
\end{itemize}

Take Hermitian parts before spectral operations. Within error $2^{-q-2}$, root inputs and divisor magnitudes stay above $\lambda_*=2^{-q-1}$. For $A,B\succeq\lambda_*I$,
\[
 \sqrt A-\sqrt B=\int_0^\infty e^{-t\sqrt A}(A-B)e^{-t\sqrt B}\,dt
\]
by differentiating the sandwich of $\sqrt A-\sqrt B$. Root and inverse-root Lipschitz constants are thus bounded by $1/(2\sqrt{\lambda_*})$ and $1/(2\lambda_*^{3/2})$. Differentiating $e^{(1-t)J}e^{tJ'}$ gives $e^{H_0}$ for exponentials. Including products, reciprocals and $2^u$-term sums, use multiplier $2^{b_0}$, $b_0=64(q+1)$. Require error $2^{-s_0}$ per gate on actual inputs,
\[
 s_0=(D_0+1)(b_0+2)+q+\lceil\log(1/\tau)\rceil+10 .
\]
Then $e_0=0$, $e_{j+1}\le2^{b_0}e_j+2^{-s_0}$ give $e_j\le2^{-s_0+j(b_0+1)}<\min(\tau,2^{-q-2})$. Only ideal prefixes need be feasible.

\medskip\noindent\emph{Arithmetic implementation.}
Put $Q=q+1$, $S=s_0+3$. For actual $2^{-Q}I\preceq A\preceq2^QI$ use Newton--Schulz iteration
\[
 X_0=2^{-Q}I,\quad E_0=I-2^{-2Q}A,\qquad
 X^+=X(I+E/2),\quad E^+=E^2(3I+E)/4 .
\]
In exact arithmetic $X,E$ are polynomials in $A$ with $E=I-AX^2$ and $0\le e^+\le e^2\le1$ for each residual eigenvalue. Initially $1-e\ge2^{-3Q}$. While $e\ge1/2$, $1-e$ grows by $(1+e/2)^2\ge(5/4)^2$, forcing exit within $6Q$ steps. After $\lceil\log(S+Q+2)\rceil$ more, $e\le2^{-S-Q-2}$. Thus $X,AX$ approximate inverse root and root within $2^{-S-1}$ since $1-\sqrt{1-e}\le e$. For $m_e=8(H_0+S+2)$ Taylor terms the exponential tail is at most $e^{H_0}(eH_0/m_e)^{m_e}<2^{-S-1}$.

Expand each gate including all internal iterations into binary real arithmetic. Balance dot products, traces and history sums. Generate referee entries by summing path pairs with matching final private labels, conjugating the first amplitude and filtering for acceptance as needed. Summation depth is at most $u$. Use sequential powers and exact factorials. Put
\[
 D_1=200(1+u)(m_e+u+10Q+10),\qquad
 B=200(1+q+u+(m_e+2)\lceil\log(m_e+H_0+3)\rceil).
\]
These bound arithmetic depth and log magnitudes including reciprocal divisors. Complex matrix multiplication takes $\le10(1+u)$ levels. Exact iterates satisfy $\|E\|\le1,\|X\|\le2^{Q/2}$. Powers and factorials are bounded by $(H_0+m_e+1)^{m_e}$, partial dot products by $4\cdot2^u$ times the product of operand bounds. Divisors are controlled scalars or positive integers.

Within error $2^{-B-2}$, divisors retain magnitude at least $2^{-B-1}$. Expanding a product or difference of quotients gives a one-step error multiplier at most $2^c$, $c=8(B+2)$. Use a sign, $B+4$ integer bits and
\[
 p_*=S+u+B+(D_1+2)(c+2)+16
\]
fractional bits. Widen temporary integers and round operations and constants within $2^{-p_*}$. Induction gives error $\le2^{-p_*+j(c+1)}$ at depth $j$, preserving the divisor bound. Complex assembly and conversion to operator norm cost at most $2^{u+1}$. Including truncation yields $2^{-s_0}$. Rounded iterates need not commute. The algorithm uses neither hard spectral projections nor matrix logarithms.

Recompute predecessors of the root scalar depth first with fixed rounding. A frame holds ancestor iteration numbers, operation, matrix, history, window and sum indices, and a constant number of fixed-point values. These use $\mathcal{R}^{O(1)}$ bits. The formulas generate predecessors with stack depth at most $(D_0+1)(D_1+2)$. Arithmetic and generators reuse polynomial space in $\mathcal{R}$. Binary expansion gives $2^{\mathcal{R}^{O(1)}}$ visits. Halting deterministic generators obey the same time bound by configuration counting. Together with~\eqref{eq:appC-root-sandwich} this proves the claim.
\end{proof}

\begin{corollary}[Coherent-question polynomial-space bound]
\label{cor:coh-pspace}
Fully coherent quantum games with $r=O(\log n/\log\log n)$ rounds, polynomial-qubit questions, polylogarithmic-qubit answers, unbounded private quantum memory and a constant or inverse-polylogarithmic gap lie in $\mathrm{PSPACE}$ (and $\mathrm{PromisePSPACE}$ for promises).
\end{corollary}

\begin{proof}
Use the midpoint test of Theorem~\ref{thm:cq-qrg}. Then $\log T_i^{\mathrm{coh}}=O(\log\log n)$ uniformly and $\log\Pi_r=O(\log n)$. Apply Theorem~\ref{thm:coh-rec}.
\end{proof}

\section{Full-Spectrum Round-by-Round Alternating Time-Space Characterization}
\label{sec:app-spectrum}

For every constructible round budget, classical and quantum games capture alternation in time $n^{O(r)}$ and polynomial space, for languages and promise problems alike.

Take $n \ge 2$, $\log = \log_2$, and $\ln$ the natural logarithm. We require $1 \le r = r(n) \le n^{O(1)}$ computable from $1^n$ in polynomial time. Each of at most $r$ rounds consists of simultaneous private questions followed by simultaneous replies; empty ports are allowed. Players start independently, referee resources and communication are polynomial, and acceptance and rejection thresholds are $2/3$ and $1/3$. For quantum upper bounds at growing rounds $r(n)$, referees use a fixed finite set of fixed-dimensional unitary gates whose entries are uniformly computable to $p$ binary places in space $\poly(n+p)$. In $\mathrm{ATISP}(T,S)$ one alternating machine meets both bounds on every branch. Exponents range over fixed constants.

\subsection{Bit-Level Uniform Circuits and Alternating Upper Bound}

\begin{lemma}
\label{lem:bit-circuit}
A quantum referee's gap decision has polynomial-space uniform Boolean circuits of fan-in at most two, size $2^{n^{O(1)}}$, and depth $n^{O(r)}$. Fixed-point words of width $W \le \poly(n)R^2$ suffice. Gate addresses have polynomial length and evaluation lies in $\mathrm{ATISP}(n^{O(r)}, n^{O(1)})$.
\end{lemma}

\begin{proof}
\emph{Proof strategy.}
We instantiate the quartic smooth-sign resolvent causal MMW recursion at constant tolerance $\varepsilon=\tau=1/24$, orthogonalize the fixed finite unitary gate set to rational polynomial-bit accuracy, and expand every Newton--Schulz, Taylor, and balanced-sum operation into a polynomial-space uniform fan-in-$2$ Boolean circuit of depth $\Delta\le n^{O(r)}$ and word width $W\le\poly(n)R^2$. An alternating machine then evaluates the output gate in time $n^{O(r)}$ and fixed-exponent polynomial space by guessing canonical gate descriptors and universally verifying syntax via $\mathrm{PSPACE}=\mathrm{AP}$ alongside predecessor values.

Set $\varepsilon = \tau = 1/24$. Use the quartic smooth-sign resolvent causal MMW alternative with zero initial scores, no mixing, and Petz repair. Let $N_i$ be the larger cumulative product of question and answer dimensions through round $i$ over the two players. Put
\[
  \ell_i = 1 + \lceil \log N_i \rceil, \qquad
  K = 120r, \qquad
  T_i = 4\ell_i K^4, \qquad
  \Pi_j = \prod_{i=1}^j T_i, \qquad
  R = n + \Pi_r.
\]
Both $T_i$ and the score bound $h_i = 2\ell_i K^2$ are polynomial, so $\log R = O(r\log n)$. One joint child call per iteration gives at most $(r+1)\Pi_r$ nodes. Sharing certificates and accumulators bounds the number and depth of matrix operations by $D_0 = C(r+1)^2 \Pi_r$ for a fixed constant $C$.

\paragraph{Precision.}
In the finite-precision estimates (cf.~\Cref{thm:finite-prec}), take $u = \poly(n)$ bounding elementary bit lengths and the logarithms of dimensions, path-pair counts, schedule magnitudes, their required reciprocals, and $\exp(2(h_i+1))$. For cumulative question and answer dimensions $c_i, A_{\le i}$, the Gibbs state has least eigenvalue at least $\exp(-2h_i)/N_i$. For its marginal $m_t \preceq I$ and target $\rho$, the Petz filter $B_t = \sqrt{\rho}\,m_t^{-1/2} \otimes I_{A_i}$ satisfies $B_t B_t^* \succeq B_t(m_t \otimes I_{A_i})B_t^* = \rho \otimes I_{A_i}$. Using $R_i \succeq I/(2c_i)$ and $\|R_i\| \le A_{\le i-1}$ in the inverse congruence gives $\lambda_i \ge \lambda_{i-1}\exp(-2h_i)/(2 N_i c_i A_{\le i-1})$. The loss is at most $4u+1$ bits per edge along one ancestral path. Thus $q = 64(r+1)(u+1)$ suffices for the logarithmic magnitude, divisor, and inverse spectral bounds.

For matrix amplification $2^{b_0}$ with $b_0 = 64(q+1)$, take
\[
  s_0 = (D_0+1)(b_0+2) + q + \lceil \log(1/\tau) \rceil + 10.
\]
Local error $2^{-s_0}$ gives error at most $2^{-s_0 + j(b_0+1)} < \min(2^{-q-2}, \tau)$ through depth $j \le D_0$. After Hermitian projection, the positive definite inputs have spectra in $[2^{-Q}, 2^Q]$ for $Q = q+1$. With $S = s_0 + 3$, the Newton--Schulz and Taylor estimates give
\begin{align*}
  J &= 6Q + \lceil \log(S+Q+2) \rceil, &
  d_* &= 10(J+1), \\
  \sigma &= S + 4 + (d_*+1)(2Q+8), &
  m_e &= 8\Bigl(3 + \max_i h_i + S\Bigr).
\end{align*}
Since $\log S = O(r\log n)$, the matrix depth $d_*$ for either root is polynomial. The Taylor term count $m_e$ and required suboperation precision $\sigma$ are at most $\poly(n)R$.

For a purified referee with $g$ gates, each local arithmetic template admits depth $D_1 = O((1+u)(m_e + g + J + 10))$ and logarithmic magnitude and reciprocal bound $B_1 = O\bigl(q + u + m_e \log(m_e + \max_i h_i + 4)\bigr)$, allowing sequential powers, factorials, and balanced sums. Both are bounded by $\poly(n)R$ since $\log(m_e + \max_i h_i + 4) = O(r\log n)$. Take
\begin{align*}
  c_* &= 8(B_1+2), &
  p_* &= \sigma + u + B_1 + (D_1+2)(c_*+2) + 16, \\
  W &= p_* + B_1 + 8 \le \poly(n)R^2.
\end{align*}
With $p_*$ fractional bits, the real error is at most $2^{-p_* + j(c_*+1)}$ through depth $j \le D_1$, keeping divisors above $2^{-B_1-1}$ in modulus and justifying amplification $2^{c_*}$. Conversion to operator error costs at most $2^{u+1}$ and gives $2^{-\sigma}$ accuracy.

\paragraph{Bit circuits.}
Use binary trees for inner products, partial traces, and path sums. A pair of basis paths on at most $w_0$ wires uses $O((g+1)w_0)$ bits. Sum products of amplitudes, conjugating the first, over all pairs with matching final private labels and, for acceptance, a common accepting record. This includes distinct intermediate histories.

Ripple addition, shift-and-add multiplication, long division, and comparison implement rounding with $O(W)$-bit temporaries. Trial bits checked by squaring implement integer square root. These bit circuits have size polynomial in $W$ and depth $O((W+1)^3)$. Generate factorials and $2^{-p_*}\lfloor \sqrt{2^{2p_*-1}} \rfloor$ for $1/\sqrt{2}$ internally. Including comparison with $1/2$ gives
\begin{equation}
\label{eq:spec-U1}
  \Delta \le C'(D_0+1)(d_*+2)(D_1+2)(W+1)^3
  \le \poly(n)R^8 \le n^{O(r)}.
\end{equation}
Each matrix operation has $2^{O(u)}$ possible index tuples. Sharing wires yields circuit size at most $2^{O(u)}\poly(n,R,W) \le 2^{n^{O(1)}}$.

Encode each gate by phase and player, up to $r$ iteration indices, matrix indices, path labels, reduction-tree position, function step, arithmetic row, column, bit, and carry type. The iteration path costs $O\bigl(r\log(2+\max_i T_i)\bigr)$ bits and array indices $O(\log W) = O(r\log n) = n^{O(1)}$. All schedule bounds have polynomial-bit encodings. Appending or deleting an iteration index, decrementing counters, and changing tree or array coordinates locate predecessors without storing a word. Invalid codes give zero.

\paragraph{Gate constants.}
For a fixed finite set of fixed-dimensional unitaries with entry algorithms in space $\poly(n+p)$ for $p$ places, first obtain rational approximations at polynomial-bit precision with operator error $\delta < 1/10$. For column $v_j$ and preceding rational columns $V$, use
\[
  w_j = v_j - V(V^* V)^{-1} V^* v_j, \qquad
  \widehat{v}_j = \frac{w_j}{\sqrt{w_j^* w_j}},
\]
omitting the empty projection. Since $\sigma_{\min}(V) \ge 1 - \delta$ and $\|V^* v_j\| \le 2\delta + \delta^2$, orthogonalization and normalization give an exact unitary within $O(\delta)$, chosen below $1/(1000(g+1))$. Indeed, the projection norm is at most $(2\delta + \delta^2)/(1-\delta)$ and normalization at most doubles the column error. The $w_j$ have polynomial-bit rational entries. Generate normalized component magnitudes by comparing squared trial dyadics times $w_j^* w_j$ with squared real or imaginary components in the circuit. For every purified strategy pair, telescoping the replacements bounds final vector distance by $1/1000$ and probability change by $2/1000$. Taking game values preserves the bound. Total error is below $1/6$.

\paragraph{Alternation.}
Starting at the output with target one and clock $D = n^{cr}$ dominating~\eqref{eq:spec-U1}, maintain $(v,\beta,t)$. Existentially guess the canonical descriptor and predecessor values. Check syntax and local output $\beta$, reading inputs directly. Reject internal gates at $t=0$. Universally branch on these fixed guesses into a separate descriptor check and one branch per predecessor, overwriting the record there by $(v_j,\beta_j,t-1)$.

The descriptor branch verifies every field, even for leaves, then halts. Check output location similarly. This uses $\mathrm{PSPACE} = \mathrm{AP}$. For a deterministic checker with $b$ configuration bits and unique accepting configuration, test reachability within $2^b$ steps by guessing a midpoint and universally choosing a half. After $b$ levels check equality or one transition. Each path enters at most one such polynomial-time check.

Induct on gate height. Truthful guesses pass with sufficient clock. A false descriptor fails verification, and a genuine one supporting a false claim fails locally or entails a false predecessor. The clock stops even fictitious cycles. With no return stack,
\begin{equation}
\label{eq:spec-U2}
\begin{aligned}
  t_{\mathrm{path}} &\le (D+1)\poly(n) + \poly(n) = n^{O(r)}, \\
  s_{\mathrm{path}} &\le O\bigl(\text{address length} + \log(D+1)\bigr) + \poly(n) = n^{O(1)}.
\end{aligned}
\end{equation}
This completes the alternating simulation.
\end{proof}

Classical interfaces preserve value. Retain question records and measure replies. Given referee coins and transcript, the unnormalized player memories factor by initial independence. Successive local trace ratios give classical reply probabilities reproducing the transcript law, arbitrary on null histories. Quantum players can implement classical randomness. Thus $\mathrm{RG}_{\mathrm{rd}}(r) \subseteq \mathrm{QRG}_{\mathrm{rd}}(r)$.

\subsection{Private Spot-Checking, Adjacent-Layer Verification, and Exact Equality}

For Boolean records $V_0, \ldots, V_T$ on $d$-bit addresses ($d, T \ge 1$, $d, \log T$ polynomial), use multilinear extensions of total degree at most $d$,
\[
  \chi_z(i) = \prod_{\nu=1}^d \bigl((1-z_\nu)(1-i_\nu) + z_\nu i_\nu\bigr), \qquad
  f_t(z) = \sum_{i \in \{0,1\}^d} \chi_z(i) V_t(i).
\]
Over $\FF_{q_f}$ of polynomial size $q_f = 2^e$, enumeration and trial division find a degree-$e$ irreducible binary polynomial in polynomial time. Fair bits sample field elements and power-of-two ranges exactly.

\begin{lemma}[Private spot-checking]
\label{lem:spot-check}
For polynomially bounded integers $m \ge 2$ and $K_s$ with $K_s$ a power of two, set $h_s = \lceil \log_m T \rceil$. In $2h_s$ rounds a dispute over $V_T(j_*)$ reduces to distinct right-end claims on $[L, L+1]$, preserving the honest claim's truth. For $L > 0$, after joint replies to a common $f_L$ list, one selected disagreement can decide the game in one further round. Against adaptive deviations the probability of an incorrect dispute decision is at most
\[
  \frac{h_s m}{K_s} + \frac{2}{q_f} + \frac{d}{q_f - 1},
\]
provided selection and subsequent honest replies ignore hidden honest samples until the test.
\end{lemma}

\begin{proof}
Start at $[L,U] = [0,T]$ with public claims $b_Y = 1$, $b_N = 0$ for $f_U(u)$ at $u = j_*$. Fix the player $H$ whose initial claim is true and any strategy of the other player $D$. Divide the $U-L$ steps into $\min(m, U-L)$ nonempty segments as evenly as possible.
\begin{enumerate}
  \item At each internal boundary $t$, privately send each player $K_s$ uniform points of $\FF_{q_f}^d$, all independent, and collect claimed $f_t$ values.
  \item Now reserve an independent uniform index per list. Send the remaining points in order to the other player for evaluation. Compare answers at each revealed point. At the earliest boundary with disagreement, take the first discrepancy in fixed order as the new right dispute, labeling claims by respondent. Otherwise retain the old dispute. Take the preceding boundary as left endpoint and keep its two reserved point-value pairs, carrying records forward if $L$ is unchanged.
\end{enumerate}

Each comparison contains a truthful answer, so the new public point and claims preserve the invariant. After $j$ subdivisions the length is at most $\lceil T/m^j \rceil$. Stop at one. Pad unused rounds and send updates with the next questions.

Condition on the entire state before reserving indices. Two errors by $D$ in a list force exposure, disqualifying that left endpoint. A unique error survives only if reserved, with probability $1/K_s$. Summing over reached boundaries gives unconditional probability at most $h_s m / K_s$ of a false final record from $D$.

Equivalently, sample each list for $H$ by first choosing the reserved index and all other points. Since $H$ answers pointwise and ignores old samples, insert the independent uniform reserved point and true value after comparisons, interval choices, requests, and discrepancy selection. Conditional on that visible process, the selected point remains uniform even for adaptive $L$.

At a selected discrepancy $z$, test each player against the \emph{other} player's record $(R_0, c_0)$. Draw independent uniform $\lambda$ for each side, failing that side on zero with a dummy question. Otherwise send only $z$ and $a = (R_0 - z)/\lambda$. Collect simultaneous polynomials $p$ of degree at most $d$ and require $p(0)$ to equal the committed claim and $p(\lambda) = c_0$. The sole passing player wins, with a fixed tie rule. The honest restriction $f_L(z + Xa)$ passes for a true record and nonzero challenge. For $D$, conditional on $\lambda \ne 0$, the map $R_0 \mapsto a$ is bijective for every $\lambda$. Thus $\lambda$ remains uniform on the nonzero elements given the direction and reply. Passing the origin check implies a nonzero difference polynomial, even for $a = 0$. It has at most $d$ roots. Adding the two zero-challenge probabilities proves the bound.
\end{proof}

\begin{lemma}[Adjacent-layer verification]
\label{lem:adj-layer}
Let $V_{t+1}(i) = \theta_i(V_t(j_i), V_t(k_i))$ for binary Boolean functions $\theta_i$. If initial and wiring extension bits are directly available or have a uniform one-round game of error at most $1/100$, three rounds after \Cref{lem:spot-check} suffice for total error below $1/20$ with the parameters specified in the proof below.
\end{lemma}

\begin{proof}
\emph{Proof strategy.}
We first analyze a generic constant-degree univariate polynomial-chain test over $\FF_{q_f}$ with parallel majority amplification against joint deviations, showing that enforcing committed root claims preserves $e_0=1$ and inverse-polynomial edge bias. Applying this chain to the degree-$2$ multilinear wiring sum~\eqref{eq:spec-L3} in round one, requesting shared terminal values of $\widetilde{W}_\theta$ and $f_L$ in round two, and resolving the first discrepancy in round three via \Cref{lem:spot-check} or a one-round $\mathrm{PSPACE}$ bit test keeps total error below $1/20$.

First consider a chain of power-of-two length $M$ with $s \in \FF_{q_f}^i$ and
\[
  v_i(s) = g_{i,s}(p_{i,s}), \qquad
  v_{i+1}(s,z) = p_{i,s}(z), \qquad
  \deg p_{i,s} \le D_f.
\]
Assume efficient $g_{i,s}$ and ideal terminal access. Choose a uniform edge $i < M$, uniform $s$, independent uniform $z$, and fair orientation. The parent receives $s$, the child $(s,z)$. Each sees only its own prefix and length with common timing and padding. Decode nonterminal replies as $D_f + 1$ coefficients and recover scalars by $g_{i,s}$; at the root ($i = 0$), enforce each player's committed root claim $b$ either by a fixed local root substitution depending only on $b$ and $p$ (independent of the hidden challenge $z$), applied only to inconsistent replies (preserving any reply $p$ with $g_{0,\varnothing}(p) = b$ unchanged and replacing inconsistent replies by a polynomial of degree at most $D_f$ satisfying $g_{0,\varnothing}(p) = b$), or, whenever no such substitution is imposed, by rejecting any root parent whose reply $p$ fails $g_{0,\varnothing}(p) = b$ (causing that parent to lose immediately). Ignore terminal replies and use the true scalar. Otherwise, the parent wins exactly on agreement of its polynomial at $z$ with the child scalar.

Let $H$ answer truthfully and $e_i$ be the opponent's scalar error rate on uniform length-$i$ prefixes. Internal views have identical laws in either role, so one $e_i$ suffices. Distinct root claims with one true and ideal terminal scoring give $e_0 = 1$, $e_M = 0$. At the root, an honest parent always passes $g_{0,\varnothing}(p) = b$ unchanged, whereas any surviving dishonest root parent is scored on a polynomial $p$ (determined independently of $z$) satisfying $g_{0,\varnothing}(p) = b \ne v_0(\varnothing)$ and hence distinct from the truthful one, preserving $e_0 = 1$ and~\eqref{eq:spec-L1} unconditionally for arbitrary efficiently computable $g_{i,s}$. More generally, a false parent scalar forces a different polynomial, agreeing at the hidden challenge with probability at most $D_f/q_f$. A truthful parent wins against a correct child scalar. For $q_f > 4M D_f$,
\begin{equation}
\label{eq:spec-L1}
  \Pr(H \text{ wins})
  \ge \frac{1}{2M} \sum_{i=0}^{M-1} \bigl((1 - D_f/q_f)e_i + 1 - e_{i+1}\bigr)
  \ge \frac{1}{2} + \frac{1 - M D_f/q_f}{2M}
  > \frac{1}{2} + \frac{3}{8M}.
\end{equation}

Fix prior history and opponent state. Run a classical one-round game in independent copies, using independent randomness for the honest strategy. Write $R_j$ for fresh referee and truthful randomness, $Z_j$ for the opponent's question, and $A$ for its joint answer. On positive-probability events,
\[
  \Pr(R_1, \ldots, R_B \mid Z = z, A = a) = \prod_{j=1}^B \Pr(R_j \mid Z_j = z_j),
\]
as the answer kernel given $Z$ cancels. Conditional wins are independent. Majority is increasing in each win probability, so a worst reply minimizes each separately given $z_j$. Under this product strategy wins remain independent unconditionally. For bias at least $\delta$, the variance bound gives majority failure at most $1/(4B\delta^2)$ for odd $B$. In particular, for $B = 200M^2 + 1$ the ideal test has
\begin{equation}
\label{eq:spec-L2}
  \Pr(\text{majority failure}) \le \frac{16M^2}{9B} < \frac{1}{100}.
\end{equation}

For any $\mathrm{PSPACE}$ bit language, the midpoint recursion gives a polynomial-size quantified formula. Universally quantify the two endpoints after guessing the midpoint and guard one copy of the next formula by the condition that the chosen endpoints form either half. The base tests equality or a transition. Arithmetize the matrix formula and linearize every variable. Eliminate quantifiers inside out by $p(0)p(1)$ for universal or $p(0) + p(1) - p(0)p(1)$ for existential, relinearizing remaining variables via $(1-u)p(0) + up(1)$ each time. Boolean values persist. Reverse these steps for the chain, inserting a challenged coordinate on undoing elimination or using its current $u$ for interpolation before overwriting it by the challenge. Replay gives the terminal assignment for direct evaluation. Take $D_f$ to be the maximum of two and the formula size, and the least binary field size above $4M D_f$. Pad at the end by constant polynomials with rule $p(0)$. Replace inconsistent quantifier-root replies by the claimed Boolean constant. Thus~\eqref{eq:spec-L1}--\eqref{eq:spec-L2} give a uniform one-round game.

\paragraph{First round.}
Let $W_\theta(i,j,k)$ indicate the designated triple $(\theta_i, j_i, k_i) = (\theta, j, k)$, with a unique choice even for unused arguments. Write $\widetilde{W}_\theta$ for its multilinear extension and $P_\theta$ for the separately affine interpolation of $\theta$. At $U = L + 1$,
\begin{equation}
\label{eq:spec-L3}
  f_{L+1}(u) = \sum_{i,j,k \in \{0,1\}^d}
  \underbrace{\chi_u(i) \sum_\theta \widetilde{W}_\theta(i,j,k) P_\theta\bigl(f_L(j), f_L(k)\bigr)}_{A_u(i,j,k)}.
\end{equation}
Exactly one wiring indicator is one per Boolean $i$. The polynomial $A_u$ has individual degree at most two, since $j,k$ are separate variable groups even for coincident predecessors. Use the partial sums over the remaining Boolean coordinates as $v_i$, now indexing the chain by prefix length. The parent rule is $p(0) + p(1)$. At the root, replace an inconsistent answer by $p(X) = b_P X$ for the respondent's field claim $b_P$ (a constant would sum to zero in characteristic two).

Take $D_f = 2$, the least power of two $M \ge 3d$, and the least power of two $q_f > 1000(2M + d + 1)$. Pad as above and collect all $B$ parallel replies before disclosing any terminal requests. With exact $A_u$, the majority satisfies~\eqref{eq:spec-L2}.

\paragraph{Second round.}
Send both players identical requests for $\widetilde{W}_\theta(i,j,k)$, $f_L(j)$, and $f_L(k)$ needed at the terminal, omitting directly available entries. Agreement implies truth and the majority decides. Otherwise take the first discrepancy in fixed order.

\paragraph{Third round.}
Decide the game on this discrepancy alone. For $f_L$ with $L > 0$, use \Cref{lem:spot-check}. For $f_0$ or wiring, choose a differing bit and run its protocol with fresh coins, sending instance, roles, and questions together. Whoever reports one plays inner Yes, so conditional on prior history the truthful player has the correct role.

Couple ideal scoring to the same first-round seeds and answers. A real loss requires ideal failure or an erroneous dispute decision. This union bound applies before conditioning on agreement, an event the opponent can influence. With $K_s$ the least power of two at least $100(h_s m + 1)$, the total error is at most
\begin{equation}
\label{eq:spec-L4}
  \frac{16M^2}{9(200M^2+1)} + \frac{h_s m}{K_s} + \frac{2}{q_f} + \frac{d}{q_f - 1} + \frac{1}{100}
  < \frac{1}{20}.
\end{equation}
Only one bit or one line dispute is scored, independently of the list length.
\end{proof}

\begin{theorem}[Full-spectrum exact characterization]
\label{thm:full-spectrum}
For every polynomial-time constructible integer function $1 \le r(n) \le n^{O(1)}$,
\begin{align*}
  \mathrm{RG}_{\mathrm{rd}}(r(n))
    &= \mathrm{QRG}_{\mathrm{rd}}(r(n))
     = \mathrm{ATISP}\bigl(n^{O(r(n))}, n^{O(1)}\bigr), \\
  \mathrm{PromiseRG}_{\mathrm{rd}}(r(n))
    &= \mathrm{PromiseQRG}_{\mathrm{rd}}(r(n))
     = \mathrm{PromiseATISP}\bigl(n^{O(r(n))}, n^{O(1)}\bigr).
\end{align*}
This includes constant, logarithmic, fractional-power, polynomial, and oscillating budgets.
\end{theorem}

\begin{proof}
For the converse to \Cref{lem:bit-circuit}, fix a polynomial-space alternating machine $A$ with branch bound $T = n^{cr}$. Enforce both limits by rejecting overflow. Binary branching and an $O(r\log n)$-bit clock cost a polynomial factor absorbed by increasing the fixed integer $c$. One referee computes $r(n)$ and branches as follows.

For $r \le 4$, use the one-round protocol for the total language $L_{\mathrm{small}}$ which rejects lengths with $r > 4$ and otherwise evaluates the clocked tree of $A$ by depth-first search. Its relevant depth is at most $n^{4c}$, so $L_{\mathrm{small}} \in \mathrm{PSPACE}$ even if this case occurs infinitely often.

For $r \ge 5$, encode configurations by $d = \poly(n)$ bits. Let $V_0(i)$ indicate acceptance already reached. Make halting states absorbing, invalid states rejecting, and deterministic steps copies. Use $\mathrm{OR}$ for existential and $\mathrm{AND}$ for universal successors. Induction identifies $V_t(i)$ with acceptance within $t$ steps, so the output is $V_T(i_{\mathrm{start}})$. One total bit language on input $(x, \text{table}, \text{point}, \text{bit})$ supplies $f_0$ and $\widetilde{W}_\theta$, rejecting malformed encodings. It lies in $\mathrm{PSPACE}$ by enumerating $d$- or $3d$-bit Boolean indices, computing the initial or wiring predicate, and accumulating interpolation terms in one field register. Intermediate $f_L$ for $L > 0$ are handled entirely by private checks.

Take $m = n^{8c}$, giving $h_s = \lceil r/8 \rceil$. \Cref{lem:spot-check,lem:adj-layer} use at most
\begin{equation}
\label{eq:spec-L5}
  \begin{cases}
    1, & 1 \le r \le 4, \\
    2\lceil r/8 \rceil + 3, & r \ge 5,
  \end{cases}
  \quad \le r.
\end{equation}
Indeed, for $j = \lceil r/8 \rceil = 1$ the second branch costs five rounds, and for $j \ge 2$ we have $r \ge 8j - 7 \ge 2j + 3$. Integer division partitions intervals using polynomial-bit indices. There are at most $h_s m$ sampled boundaries, $K_s < 200(h_s m + 1)$ points per list, $B = O(d^2)$ copies, and at most sixteen wiring and two layer requests per copy. All communication, fair bits, and referee work are polynomial in $n$.

For promises, threshold the total rounded output with fixed tie breaking. Conversely, the clocks extend a promised machine to a total separator without changing promised computations. All auxiliary bit instances have total semantics, including adaptive requests outside the original promise.
\end{proof}

\section{Indefinite Causal Order: Closed Bipartite Process-Matrix and Quantum Switch Games}
\label{sec:app-ico}

Bounding either player's slot count by a constant suffices for polynomial-space evaluation of succinct games. Two weighted resolvents turn a test variation bound on the played prefix into an operator inequality valid for every deviation.

\subsection{Closed Bipartite Processes and Single-Coordinate Obstructions}

Let $k, l \ge 1$. Use unnormalized Choi matrices $J(\Phi) = \sum_{x,y} \ket{x}\bra{y} \otimes \Phi(\ket{x}\bra{y})$. Write $\cU_i = X_1 A_1 \cdots X_i A_i$ and $\cV_h = Y_1 B_1 \cdots Y_h B_h$ for tensor products. Lowercase letters denote dimensions. Set $c_i = \prod_{p \le i} x_p$ and $d_i = \prod_{p \le i} a_p$, with analogues $c_h^B, d_h^B$ and empty products equal to one. Alice's set $\mathrm{Comb}_A(k)$ consists of terminal matrices of chains
\begin{equation}
\label{eq:ico-comb}
  P_0 = 1, \qquad
  P_i \succeq 0, \qquad
  \Tr_{A_i} P_i = P_{i-1} \otimes I_{X_i}.
\end{equation}
Define $\mathrm{Comb}_B(l)$ similarly. Prefixes are unique by~\eqref{eq:ico-comb}, have trace $c_i$, and extend to $P_i^+ = P_i \otimes \bigotimes_{p > i} I_{X_p A_p}/a_p$. Equation~\eqref{eq:ico-comb} follows by discarding the last answer and memory. Conversely, a purification of $P_{i-1}$ tensored with a fresh unnormalized maximally entangled pair and a purification of $P_i$ agree on $\cU_{i-1} X_i$; a purifying isometry implements the slot with private memory.

With $\langle H, Z \rangle = \Tr(HZ)$ and wiring transposes absorbed in referee tables, define the link product by $\langle J \star Q, P \rangle = \langle J, P \otimes Q \rangle = \langle J \star P, Q \rangle$. Linking a positive factor preserves order by trace duality. Use $\log = \log_2$ and $\ln = \log_e$.

\paragraph{Closed games.}
With past preparation and future measurement fixed, validity requires exactly
\begin{equation}
\label{eq:ico-closed}
  0 \preceq L \preceq W, \qquad
  \Tr[W(P \otimes Q)] = 1
  \quad \text{for all } P \in \mathrm{Comb}_A(k),\; Q \in \mathrm{Comb}_B(l).
\end{equation}
Alice and Bob independently maximize $u(P,Q) = \langle L, P \otimes Q \rangle$ and $1 - u$ with effects $L$ and $W - L$, respectively. Compact convex minimax gives $v = \max_P \min_Q u = \min_Q \max_P u$.

Let $\mathcal{D}_A, \mathcal{D}_B$ be the terminal direction spaces of~\eqref{eq:ico-comb} with initial value zero. For $P^\circ = I/d_k$ and $Q^\circ = I/d_l^B$, normalization is equivalent to
\[
  \Tr W = d_k d_l^B, \qquad
  W \perp \operatorname{span}\bigl\{\mathcal{D}_A \otimes Q^\circ,\; P^\circ \otimes \mathcal{D}_B,\; \mathcal{D}_A \otimes \mathcal{D}_B\bigr\}.
\]
Expand~\eqref{eq:ico-closed} about the uniform chains, which admit independent small perturbations in every such direction; these conditions fix all four coefficients.

Instrument branches are positive and sum to deterministic combs. Normalization extends to shared auxiliary inputs by linearity since product states span Hermitian matrices. Conversely, distributing a unit vector $v_0$ on copies of all ports, projecting each input and copy onto a normalized maximally entangled vector, and releasing output copies realizes the branch $\ket{v_0}\bra{v_0}/(c_k c_l^B)$, detecting any negative direction.

In closed dynamically ordered circuits, including the Quantum Switch with private ports, each path uses the same operations once per slot in local order. With common environment labels, the coherent amplitude for Kraus histories $p_f, q_g$ is $C(p_f \otimes q_g)$. Summing over $f,g$ gives $W = C^* C$ and $L = C^* H C$ for final effect $H$. Normalization must hold for all memory combs, without strategy-dependent postselection.

\begin{proposition}[Grouping]
\label{prop:lugano}
Merging two parties of the binary Lugano process of Baumeler, Feix, and Wolf~\cite{BFW2014Lugano} can give mass zero or two.
\end{proposition}

\begin{proof}
The diagonal table indicates $(x,y,z) = ((1-b)c, (1-c)a, (1-a)b)$. For $a = f_x$, $b = g_{2x+y}$, $c = h_z$, group the eight output triples by inputs $000, 100, 010, 001$. Their total consistent count is
\[
  [f_0 = g_0 = h_0] + [g_2 = 0][h_0 = 1] + [f_0 = 1][h_0 = 0] + [f_0 = 0][g_0 = 1].
\]
For independent parties, $g_2 = g_0$ and $g_3 = g_1$, giving one for all $4^3$ triples. Quantum channel diagonals are stochastic kernels, so convexity suffices. Merging the first two parties allows an arbitrary four-bit $g$. Only $h_0 = 1$, $g_2 \ne g_0$ changes the count, equally often up and down. Thus $32, 192, 32$ of the $256$ triples have mass $0, 1, 2$, respectively. With $a = 0$, $c = 1$, remembering $x$ and returning $b = x$ forces $x = 1 - x$, while $b = 1 - x$ allows both bits.
\end{proof}

\paragraph{Conditional tests.}
A positive test $S_i$ pairing to one with every $P_i$ has the form
\begin{equation}
\label{eq:ico-test}
  S_i = R_i \otimes I_{A_i}, \qquad
  R_i \succeq 0, \qquad
  \Tr_{X_i} R_i = S_{i-1}, \qquad
  S_0 = 1.
\end{equation}
Perturbing $I/d_i$ shows $S_i \perp \ker \Tr_{A_i}$, giving the identity factor; test depolarizing extensions and recurse. Conversely,~\eqref{eq:ico-comb} telescopes against~\eqref{eq:ico-test}, so $\Tr R_i = d_{i-1}$. Every complete $Q$ induces such a chain via $W \star Q$. Use coordinates from
\[
  W_* = \tfrac{1}{2}\bigl(W + I_{\cU_k}/c_k \otimes I_{\cV_l}/c_l^B\bigr).
\]
Let $S_i(Q) = R_i(Q) \otimes I_{A_i}$ be the prefixes of $W_* \star Q$, and $T(P) = W_* \star P$. Depolarizing suffixes give linear dependence on the opponent. Keep the original effects, so
\begin{equation}
\label{eq:ico-floor}
  S_i(Q) \succeq \frac{I}{2c_i}, \qquad
  L \star Q \preceq 2 S_k(Q), \qquad
  (W - L) \star P \preceq 2 T(P).
\end{equation}
Bob has the analogous spectral floor.

\begin{proposition}[Common tests]
\label{prop:common-test}
Already for one or two slots, causal matrix multiplicative weights (MMW) cannot assume a common test $S_i(Q_{i-1})$ for all extensions of $Q_{i-1}$.
\end{proposition}

\begin{proof}
In qubit order $A_I A_O B_I B_O$, let $K_1 = IZZI$ and $K_2 = ZIXZ$ be Pauli strings and put
\[
  W_o(\lambda) = \tfrac{1}{4}\bigl[I + \lambda(K_1 + K_2)\bigr], \qquad
  W_o = W_o(1/\sqrt{2}).
\]
Anticommutation gives positivity for $|\lambda| \le 1/\sqrt{2}$. The $K_1$ term vanishes against Bob's trace-preserving channel, and the $K_2$ term against Alice's. For $Q^\pm = (I \pm X \otimes Z)/2$, the Oreshkov--Costa--Brukner (OCB) process $W_o$ gives Alice the raw input tests $(I \pm Z/\sqrt{2})/2$. An $A \prec B$ total table has an identity factor on $B_O$, annihilating $K_2$, and the reverse order annihilates $K_1$. Thus every causally separable mixture satisfies $\langle K_1 + K_2, W/4 \rangle \le 1$, whereas $W_o(\lambda)$ gives $2\lambda$.

For a balanced switch with diagonal target $\sigma$, discard control and target at the end. Bob's preparation of $\ket{j}$ gives Alice the raw input test $(\sigma + \ket{j}\bra{j})/2$. Dominating all these by a multiple of one state costs at least half the dimension by summing diagonals. Regularization halves differences.

Prepend maximally mixed qubit questions with discarded answers to OCB, leaving channels in slot two. Alternatively, follow $W_o$ by the qubit switch $W_s$ with $\sigma = I/2$. In either switch order,~\eqref{eq:ico-comb} passes identity back along the target wire, leaving $P_1 \otimes Q_1$ after both answers are traced out, even with memory. For product extensions $Q_2 = (I_{Y_1 B_1}/2) \otimes Q_{\mathrm{second}}$ whose first slot depolarizes and whose second slot ignores slot-1 private memory, both raw tests acquire a factor $I_{X_1 A_1}/2$. The regularized differences $\|\Delta R_2\|$ are $1/(4\sqrt{2})$ for $Q^\pm$ and $1/8$ for switch preparations zero and one.
\end{proof}

\paragraph{Two-slot benchmark.}
Let $\boxtimes$ reorder products by player. For a control $X$ measurement in the latter example define, with binary indices,
\[
  C_{r0t, iajb} = [i = r][a = j][t = b], \qquad
  C_{r1t, iajb} = [j = r][b = i][t = a].
\]
Then $W_s = C^* C / 4$ and $J = C^*(I \otimes X \otimes I)C / 4$. With $D = XXXX$, take
\begin{equation}
\label{eq:ico-bench}
  W = W_o \boxtimes W_s, \qquad
  L = \tfrac{3}{8}W + \tfrac{1}{4}(W_o D) \boxtimes J.
\end{equation}
Since $[D, W_o] = 0$ and $-W_s \preceq J \preceq W_s$, we have $W/8 \preceq L \preceq 5W/8$. Two identity channels pair to one with $W_o D$. Following them by $I, I$ or $X, Z$ gives $5/8$ or $1/8$ by commutation or anticommutation. Each of $D, K_1 D, K_2 D$ has a traceless factor per side. Hence either uniform comb $I_{16}/4$ forces $v = 3/8$ against all memory combs.

\subsection{Double-Resolvent Weight-Switching Recursion}

Take Alice as the shorter side and $0 < \varepsilon \le 1$. Set
\[
  a = \frac{\varepsilon}{100(k+1)}, \qquad
  K = \frac{16(k+1)^2}{a^3}, \qquad
  \ell = 1 + \bigl\lceil \log \max(\dim \cU_k, \dim \cV_l) \bigr\rceil.
\]
The offline recursion nests exactly $2k+1$ loops:
\[
  \mathsf{B}_0,\; \mathsf{A}_1,\; \mathsf{B}_1,\; \ldots,\; \mathsf{A}_k,\; \mathsf{B}_k.
\]
Reset scores on entry. Each iteration chooses from old scores, runs one child, then updates. Alice extends $P_{i-1}$ by one slot. Bob chooses a whole $l$-slot comb $Q^j$. With bars for local means and $\E$ for nested uniform means, output $\widehat{P} = \E P_k$, $\widehat{Q} = \E Q^k$, and $w = \E u(P_k, Q^k)$. The last mean need not equal $u(\widehat{P}, \widehat{Q})$.

\paragraph{Local estimates.}
Use operator, trace, and Hilbert--Schmidt norms $\|\cdot\|$, $\|\cdot\|_1$, and $\|\cdot\|_2$. For $G \succeq 0$, $S \succ 0$, and $s \ge 0$, define
\[
  f_s(G) = G(I + sG)^{-1}, \qquad
  F_s(G; S) = \sqrt{S}\,f_s(S^{-1/2} G S^{-1/2})\sqrt{S}.
\]
For $s > 0$, completing the square at $Y = (S + sG)^{-1}SX$ gives
\begin{equation}
\label{eq:ico-var}
  \Tr X^* F_s(G; S) X
  = \min_Y \Bigl\{\Tr Y^* G Y + s^{-1}\Tr(X - Y)^* S (X - Y)\Bigr\}.
\end{equation}
Thus $F_s$ is monotone in both arguments, covariant under invertible congruences, and bounded by $G$ for $s \ge 0$ and by $S/s$ for $s > 0$. Spectrally, $F_s(F_t(G; S); S) = F_{s+t}(G; S)$. For $\Lambda(Z) = \sum_p V_p^* Z V_p$ with $\Lambda(S) \succ 0$,
\begin{equation}
\label{eq:ico-kraus}
  F_s\bigl(\Lambda(G); \Lambda(S)\bigr) \succeq \Lambda\bigl(F_s(G; S)\bigr),
\end{equation}
obtained by relaxing the common $V_p Y$ in~\eqref{eq:ico-var} to independent minimizers; at $s = 0$ equality holds.

For $s > 0$ and a full-rank state $z$ with $m = \Tr_A z$, repair to marginal $\rho$ by $\hat{z} = B_\rho z B_\rho^*$ with $B_\rho = \sqrt{\rho}\,m^{-1/2} \otimes I_A$. In~\eqref{eq:ico-var} take $S = I$, $X = \sqrt{z}$, and $Y = B_\rho X$. Then
\begin{equation}
\label{eq:ico-repair}
  \langle f_s(G), z \rangle \le \langle G, \hat{z} \rangle + s^{-1}\|m - \rho\|_1.
\end{equation}
Indeed, $\|X - Y\|_2^2 = \|\sqrt{m} - \sqrt{\rho}\|_2^2 \le \|m - \rho\|_1$: pair $m - \rho = \sqrt{m}\,C + C\sqrt{\rho}$, where $C = \sqrt{m} - \sqrt{\rho}$, with $\operatorname{sign} C$; in the eigenbasis of $C$, the resulting $\Tr|C|(\sqrt{m} + \sqrt{\rho})$ dominates $\Tr C^2$. Fix $\xi > 0$. For Hermitian $E$ of order $d$, scalar calculus gives
\begin{equation}
\label{eq:ico-smoothsign}
  D_\xi(E) = E(E^2 + \xi^2 I)^{-1/2}, \qquad
  \|D_\xi(E)\| \le 1, \qquad
  \langle D_\xi(E), E \rangle \ge \|E\|_1 - d\xi.
\end{equation}

For $\eta > 0$, $b > 0$, and adaptive Hermitian gains $\|H_t\| \le b$, set $J_t = \eta \sum_{p < t} H_p$ and $z_t = e^{J_t}/\Tr e^{J_t}$. In dimension $d$,
\begin{equation}
\label{eq:ico-mmw}
  \lambda_{\max}(\bar{H})
  \le \overline{\langle H_t, z_t \rangle} + \frac{\ln d}{\eta T} + \eta b^2.
\end{equation}
For $Z(x) = \Tr e^{J_t + x H_t}$, differentiation in the eigenbasis of $J_t + x H_t$ and convexity of the scalar exponential give
\[
  Z''(x) = \sum_{p,q} |(H_t)_{pq}|^2 \int_0^1 e^{(1-u)\lambda_p + u\lambda_q}\,du
  \le \Tr\bigl(H_t^2 e^{J_t + x H_t}\bigr) \le b^2 Z(x).
\]
Integrate $(\ln Z)'' \le b^2$ twice using $(\ln Z)'(0) = \langle H_t, z_t \rangle$ and telescope from $\ln d$ to at least $\eta T \lambda_{\max}(\bar{H})$. For $\rho_{\mathrm{reg}} > 0$ and positive $\ell \ge \ln d$, take
\[
  \eta = \frac{\rho_{\mathrm{reg}}}{b^2}, \qquad
  T = \left\lceil \frac{\ell b^2}{\rho_{\mathrm{reg}}^2} \right\rceil.
\]
The two error terms in~\eqref{eq:ico-mmw} then sum to at most $2\rho_{\mathrm{reg}}$.

\begin{lemma}[Simultaneous online solver]
\label{lem:ico-online}
In $\mathsf{B}_j$ fix
\[
  T_p = T(P_p^+), \qquad
  U = U^{(j)} = (j+1)^{-1} \sum_{p=0}^j T_p.
\]
For gains $-b_0 U \preceq H_t \preceq b_0 U$ ($b_0 \ge 1$) revealed after each choice, one can play legal $Q_t$ with
\begin{equation}
\label{eq:ico-online}
  \overline{\langle H_t, Q' - Q_t \rangle} \le a
  \qquad \text{for every } Q' \in \mathrm{Comb}_B(l).
\end{equation}
The solver uses $O(\ell l^4 b_0^4 / a^4)$ iterations with one sequential $l$-step repair per iteration.
\end{lemma}

\begin{proof}
Write $U_h = R_h^B \otimes I_{B_h}$ for test prefixes. In states $z_h = \sqrt{U_h}\,Q_h\sqrt{U_h}$, feasibility is equivalent to $z_0 = 1$ and
\[
  \Tr_{B_h} z_h = \Lambda_h(z_{h-1}), \qquad
  \Lambda_h(z) = \sqrt{R_h^B}\bigl(U_{h-1}^{-1/2} z U_{h-1}^{-1/2} \otimes I_{Y_h}\bigr)\sqrt{R_h^B}.
\]
By~\eqref{eq:ico-test}, these completely positive maps preserve trace, so their adjoints are unital.

Generate all raw states in parallel by~\eqref{eq:ico-mmw}. Form $m_h = \Tr_{B_h} z_h$, $E_h = m_h - \Lambda_h(z_{h-1})$, and $e_h = \|E_h\|_1$ before repair. From $\hat{z}_0 = 1$ scan forward with
\[
  \rho_h = \Lambda_h(\hat{z}_{h-1}), \qquad
  K_h = m_h^{-1/2} \sqrt{\sqrt{m_h}\,\rho_h\sqrt{m_h}}\,m_h^{-1/2}, \qquad
  \hat{z}_h = (K_h \otimes I) z_h (K_h \otimes I).
\]
Since $K_h m_h K_h = \rho_h$, play $Q_t = U^{-1/2} \hat{z}_l U^{-1/2}$. This polar repair (cf.~\Cref{lem:polar-repair}) satisfies
\begin{equation}
\label{eq:ico-polar}
  \|z_l - \hat{z}_l\|_1 \le 2 \sum_{h=1}^l \sqrt{e_h}.
\end{equation}
The minimum Euclidean distance between purifications $d_{\mathrm{p}}$ has square $2 - 2\|\sqrt{\sigma}\sqrt{\tau}\|_1$ by singular value decomposition. Aligning middle purifications gives the triangle inequality, and retaining channel environments gives contractivity. Canonical purifications and the root bound in~\eqref{eq:ico-repair} give $d_{\mathrm{p}} \le \sqrt{\|\sigma - \tau\|_1}$, while tracing out purifiers in the projector difference gives $\|\sigma - \tau\|_1 \le 2 d_{\mathrm{p}}$. Filtering a purification of $z_h$ attains overlap $\Tr K_h m_h = \|\sqrt{m_h}\sqrt{\rho_h}\|_1$. Thus $d_{\mathrm{p}}(z_h, \hat{z}_h) \le d_{\mathrm{p}}(m_h, \rho_h) \le \sqrt{e_h} + d_{\mathrm{p}}(z_{h-1}, \hat{z}_{h-1})$, proving~\eqref{eq:ico-polar}.

Set $C = 4l b_0^2 / a$, $\rho_{\mathrm{reg}} = a/(8l)$, $N_h = D_{\xi_h}(E_h)$, and $C \dim(m_h)\xi_h = \rho_{\mathrm{reg}}$, with $\dim$ denoting matrix order. For $G_t = U^{-1/2} H_t U^{-1/2}$, update all scores in parallel with gains
\[
  J_h' = \mathbf{1}_{h=l} G_t - C N_h \otimes I_{B_h} + \mathbf{1}_{h<l} C \Lambda_{h+1}^*(N_{h+1})
\]
of width $b = b_0 + 2C$, omitting absent terms. For a feasible comparator chain let $\delta_h = z_h' - z_h$. Since $\delta_0 = 0$, moving the adjoints gives
\[
  \sum_{h=1}^l \langle J_h', \delta_h \rangle
  = \langle G_t, \delta_l \rangle + C \sum_{h=1}^l \langle N_h, E_h \rangle.
\]
By~\eqref{eq:ico-smoothsign}--\eqref{eq:ico-mmw}, $\overline{\langle G_t, \delta_l \rangle + C \sum_h e_h} \le 3l\rho_{\mathrm{reg}}$. Replacing $z_l$ by $\hat{z}_l$ costs at most $2b_0 \sum_h \sqrt{e_h} \le C \sum_h e_h + l b_0^2 / C$. Thus the regret is at most $3l\rho_{\mathrm{reg}} + l b_0^2 / C = 5a/8$. The common clock has $T_B = \lceil \ell b^2/\rho_{\mathrm{reg}}^2 \rceil \le 1 + 5184 \ell l^4 b_0^4 / a^4$ iterations, each with one child call.
\end{proof}

Adaptive gains require logarithmic dimension dependence: for $U = I$ on $2^m$ basis states, reward the less probable value of bit $t$ in round $t \le m$. One basis state always wins while the player earns at most half per round.

\paragraph{Adjacent penalties.}
For $j > 0$ define
\begin{equation}
\label{eq:ico-pen}
\begin{aligned}
  Z_j &= \bigl(U^{(j-1)}\bigr)^{1/2}, &
  E^j &= Z_j (Q^j - Q^{j-1}) Z_j, &
  \Delta_j &= \|E^j\|_1, \\
  F^j &= Z_j D_\xi(E^j) Z_j, &
  K \dim(\cV_l)\xi &= a.
\end{aligned}
\end{equation}
Update $\mathsf{B}_j$ with
\begin{equation}
\label{eq:ico-H}
  H^j = \mathbf{1}_{j=k}(W - L) \star P_k - \mathbf{1}_{j>0} K F^j
        + \mathbf{1}_{j<k} K\,\E\bigl[F^{j+1} \mid \cH_j\bigr],
\end{equation}
conditioning on the full history $\cH_j$ through this choice. By~\eqref{eq:ico-floor} and $T_j \preceq (j+1)U^{(j)}$, $U^{(j-1)} \preceq 2U^{(j)}$, $\pm F^j \preceq U^{(j-1)}$, take $b_0 = 2(k+1) + 3K$.

Sum~\eqref{eq:ico-online} over invocations with their tree weights, using the same arbitrary $Q'$. Each edge contributes $K\langle F^j, Q' - Q^{j-1} \rangle - K\langle F^j, Q' - Q^j \rangle \ge K\Delta_j - a$ by~\eqref{eq:ico-smoothsign}. The terminal comparison contributes $w - u(\widehat{P}, Q')$ by~\eqref{eq:ico-closed}, giving
\begin{equation}
\label{eq:ico-drift-sum}
  w - u(\widehat{P}, Q') + K\,\E\sum_{j=1}^k \Delta_j \le (2k+1)a, \qquad
  \E\sum_{j=1}^k \Delta_j \le \frac{2}{K},
\end{equation}
since $w - u \ge -1$.

\begin{lemma}[Contraction and weight drift]
\label{lem:ico-drift}
Fix a call of $\mathsf{A}_i$ and let $M = P_{i-1} \otimes I_{X_i}$. Then
\begin{equation}
\label{eq:ico-contract}
  \bigl\|\sqrt{M}\bigl(R_i(Q) - R_i(Q')\bigr)\sqrt{M}\bigr\|_1
  \le \bigl\|\sqrt{T_{i-1}}(Q - Q')\sqrt{T_{i-1}}\bigr\|_1.
\end{equation}
In iteration $t$, let $\bar{Q}_t = \E_t Q^k$ be the terminal mean over the child subtree. Write
\[
  R = R_i(Q^{i-1}), \qquad
  R_t = R_i(\bar{Q}_t), \qquad
  A_t^{\mathrm{wt}} = \sqrt{M}\,R_t\sqrt{M}, \qquad
  B = \sqrt{M}\,R\sqrt{M}.
\]
Both $A_t^{\mathrm{wt}}$ and $B$ are states by~\eqref{eq:ico-test}, and
\begin{equation}
\label{eq:ico-eit}
  e_{it} = \|A_t^{\mathrm{wt}} - B\|_1 \le \E_t \sum_{j=i}^k j\Delta_j, \qquad
  \sum_{i=1}^k \E e_{it} \le \frac{2k^2}{K}.
\end{equation}
\end{lemma}

\begin{proof}
For a Hermitian contraction $Z$, append the depolarizing suffix to $\sqrt{M}Z\sqrt{M} \otimes I_{A_i}/a_i$, obtaining $\pm N_Z \preceq P_{i-1}^+$. Thus $\pm W_* \star N_Z \preceq T_{i-1}$. Pairing with $Q - Q'$ tests the left matrix against $Z$, proving~\eqref{eq:ico-contract} by trace-norm duality. For $j \ge i$, $T_{i-1} \preceq j U^{(j-1)}$, so the same pairing is bounded by $j\Delta_j$ per edge. Telescope to $Q^k$ and average. Summing gives $\sum_j j^2 \E\Delta_j \le 2k^2/K$ by~\eqref{eq:ico-drift-sum}.
\end{proof}

\begin{lemma}[Positive weight-switching certificates]
\label{lem:ico-switch}
Given $G_t \succeq 0$ on $\cU_i$, $\mathsf{A}_i$ returns a positive certificate satisfying~\eqref{eq:ico-cert-out} with norm bound~\eqref{eq:ico-gout-norm} independent of $\lambda_{\min}(P_{i-1})^{-1}$.
\end{lemma}

\begin{proof}
\emph{Proof strategy.}
We map each child certificate $G_t$ from its child-mean weight $S_t$ to Alice's fixed entry weight $S$ via the congruence $V_t^\uparrow$ and feed $H_t=V_t^\uparrow F_a(G_t;S_t)(V_t^\uparrow)^*$ into a local smooth-sign MMW loop. Combining congruence covariance, resolvent composition $F_a(H_t;S)=V_t^\uparrow F_{2a}(G_t;S_t)(V_t^\uparrow)^*$, and two-sided operator Young inequalities with the bounded drift operator $E_t'\preceq 2(R_t+R)$ yields the deviation certificate $C_*$ and norm ceiling~\eqref{eq:ico-gout-norm} completely free of $\lambda_{\min}(P_{i-1})^{-1}$.

Put $S = R \otimes I_{A_i}$, $S_t = R_t \otimes I_{A_i}$, and $\rho = \sqrt{R}\,M\sqrt{R}$. For adaptive $0 \preceq H_t \preceq S/a$, we construct $D$ with
\begin{equation}
\label{eq:ico-D}
  D \otimes I_{A_i} \succeq \overline{F_a(H_t; S)}, \qquad
  \langle D, M \rangle \le 3a + \overline{\langle H_t, P_{it} \rangle}, \qquad
  0 \preceq D \preceq (3/a + 2a)R.
\end{equation}
Use~\eqref{eq:ico-mmw} with $\rho_{\mathrm{reg}} = a$ and $b = 2/a$. Repair $z_t$ by~\eqref{eq:ico-repair} to $\rho$, then play $P_{it} = S^{-1/2}\hat{z}_t S^{-1/2}$ with answer trace $M$. For $E_t = \Tr_{A_i} z_t - \rho$, $N_t = D_\xi(E_t)$, and $\xi = a^2/\dim(\rho)$, use gains $J_t'$ and return $D$ given by
\[
  J_t' = f_a(S^{-1/2} H_t S^{-1/2}) - N_t \otimes I/a, \qquad
  h = \overline{\langle J_t', z_t \rangle} + 2a, \qquad
  D = \sqrt{R}(hI + \bar{N}/a)\sqrt{R}.
\]
Width $2/a$ gives $hI \succeq \overline{J_t'}$, hence domination and positivity. Also $h \le 2/a + 2a$. Pairing $D$ with $M$ gives
\[
  2a + \overline{\langle f_a(S^{-1/2} H_t S^{-1/2}), z_t \rangle - a^{-1}\langle N_t, E_t \rangle}.
\]
By~\eqref{eq:ico-repair}--\eqref{eq:ico-smoothsign}, the repair cost cancels up to $\dim(\rho)\xi/a = a$, proving~\eqref{eq:ico-D}.

Now set
\begin{equation}
\label{eq:ico-Vt}
\begin{aligned}
  V_t &= M^{-1/2} B^{1/2} (A_t^{\mathrm{wt}})^{-1/2} M^{1/2}, &
  V_t^\uparrow &= V_t \otimes I_{A_i}, \\
  E_t' &= M^{-1/2}\bigl(\sqrt{A_t^{\mathrm{wt}}} - \sqrt{B}\bigr)^2 M^{-1/2}, &
  H_t &= V_t^\uparrow F_a(G_t; S_t)(V_t^\uparrow)^*.
\end{aligned}
\end{equation}
Exponential states and invertible repairs inductively give full-rank prefixes. Set $D_t = \allowbreak M^{-1/2}\sqrt{A_t^{\mathrm{wt}}}$ and $D_0 = M^{-1/2}\sqrt{B}$. Then $D_t D_t^* = R_t$, $D_0 D_0^* = R$, and $V_t = D_0 D_t^{-1}$, so $V_t R_t V_t^* = R$, $\|V_t\| \le \sqrt{2 c_i d_{i-1}}$ by~\eqref{eq:ico-floor}, and $0 \preceq H_t \preceq S/a$. Also
\begin{equation}
\label{eq:ico-Eprime}
\begin{aligned}
  0 \preceq E_t' &= (D_t - D_0)(D_t - D_0)^* \preceq 2(R_t + R), \qquad
  \|E_t'\| \le 4d_{i-1}, \\
  \langle M, E_t' \rangle &= \bigl\|\sqrt{A_t^{\mathrm{wt}}} - \sqrt{B}\bigr\|_2^2 \le e_{it}.
\end{aligned}
\end{equation}
The difference $2(R_t + R) - E_t'$ is $(D_t + D_0)(D_t + D_0)^*$. Use~\eqref{eq:ico-test} for the norm and the root estimate of~\eqref{eq:ico-repair} for the trace.

For $0 \preceq Z \preceq b S_t$ and $Z' = V_t^\uparrow Z (V_t^\uparrow)^*$,
\begin{equation}
\label{eq:ico-young}
\begin{aligned}
  Z' &\preceq (1+a)Z + (1 + 1/a)b E_t' \otimes I, \\
  Z &\preceq (1+a)Z' + (1 + 1/a)b E_t' \otimes I.
\end{aligned}
\end{equation}
Indeed, $Z = (D_t \otimes I)C(D_t \otimes I)^*$ with $0 \preceq C \preceq bI$. Replacing $D_t$ by $D_0$ gives $Z'$ with the same $C$. Apply Young's inequality $\|x+y\|^2 \le (1+a)\|x\|^2 + (1+1/a)\|y\|^2$ in both directions to the vectors $C^{1/2}(D_j^* \otimes I)v$ ($j = t, 0$). Their squared distance is at most $b\langle v, (E_t' \otimes I)v \rangle$. First use $Z = F_a(G_t; S_t) \preceq G_t$ and $b = 1/a$. By~\eqref{eq:ico-comb} and~\eqref{eq:ico-Eprime},
\begin{equation}
\label{eq:ico-Ht-pair}
  \langle H_t, P_{it} \rangle
  \le (1+a)\langle G_t, P_{it} \rangle + (1 + 1/a)e_{it}/a.
\end{equation}
For the reverse transfer, congruence covariance and composition give the identity $F_a(H_t; S) = V_t^\uparrow F_{2a}(G_t; S_t)(V_t^\uparrow)^*$. Use~\eqref{eq:ico-young} with $Z = F_{2a}(G_t; S_t)$ and $b = 1/(2a)$. Return
\begin{equation}
\label{eq:ico-Cstar}
  C_* = (1+a)D + \frac{1 + 1/a}{2a}\,\overline{E_t'}, \qquad
  G_{\mathrm{out}} = \Tr_{X_i} C_*.
\end{equation}
By~\eqref{eq:ico-D} and~\eqref{eq:ico-Eprime}--\eqref{eq:ico-Ht-pair},
\begin{equation}
\label{eq:ico-cert-out}
\begin{aligned}
  C_* \otimes I_{A_i} &\succeq \overline{F_{2a}(G_t; S_t)}, \\
  \langle G_{\mathrm{out}}, P_{i-1} \rangle
  &\le (1+a)^2 \overline{\langle G_t, P_{it} \rangle} + 6a + 5a^{-2}\overline{e_{it}}.
\end{aligned}
\end{equation}
The second line pairs $C_*$ with $M$ and uses $(1+a)(3/2 + a) \le 5$. Only the played prefix admits the scalar bound~\eqref{eq:ico-eit}; keeping $\overline{E_t'}$ in~\eqref{eq:ico-Cstar} preserves domination for every deviation.

Put $S^- = S_{i-1}(Q^{i-1})$ and $\bar{S}^- = S_{i-1}(\overline{\bar{Q}_t})$. Tracing~\eqref{eq:ico-D} and~\eqref{eq:ico-Eprime} by~\eqref{eq:ico-test} gives
\[
  G_{\mathrm{out}} \preceq (1+a)(3/a + 2a)S^- + \frac{1 + 1/a}{a}(\bar{S}^- + S^-).
\]
Both tests have trace $d_{i-1}$. Thus, without a factor $x_i$,
\begin{equation}
\label{eq:ico-gout-norm}
  \|G_{\mathrm{out}}\| \le d_{i-1}\bigl[(1+a)(3/a + 2a) + 2(1 + 1/a)/a\bigr],
\end{equation}
which is independent of $\lambda_{\min}(P_{i-1})^{-1}$.
\end{proof}

\paragraph{Conditioning.}
The polar identity $\sqrt{M}\sqrt{R_t} = \sqrt{A_t^{\mathrm{wt}}}\,U_t$ gives $D_t = \sqrt{R_t}\,U_t^*$, and likewise for $D_0$. From a singular value decomposition $X\Sigma Y^*$, take $U_t = XY^*$ and solve $V_t D_t = D_0$ to avoid multiplying ill-conditioned inverse roots. The congruence alone cannot certify alignment since $\sqrt{R}\,U R_t^{-1/2}$ works for every unitary $U$. Precision for $\sqrt{M}$ must still reflect its spectral floor.

\begin{lemma}[Recursive comparison]
\label{lem:ico-comp}
Joint concavity and partial-trace monotonicity of $F_s$ yield feasible mean combs with gap below $\varepsilon/2$. The bit bounds established below are polynomial.
\end{lemma}

\begin{proof}
\emph{Proof strategy.}
Using joint concavity, partial-trace monotonicity, and congruence covariance of the weighted resolvent $F_s(\cdot;\cdot)$, we propagate the deviation lower bound~\eqref{eq:ico-rec-ind} upward across both Bob averages and Alice weight switches while telescoping played-prefix drift via~\eqref{eq:ico-eit} to bound the root gap by $(24k+1)a<\varepsilon/2$. We then establish ancestor-only spectral floors~\eqref{eq:ico-floors} and carry out fixed-point Newton--Schulz and truncated Taylor error tracking in polynomial bit width.

In~\eqref{eq:ico-var} each quadratic form is an infimum of linear forms, giving joint concavity. Use coordinate inclusions in~\eqref{eq:ico-kraus} for partial trace. Tensoring by identity commutes with $F_s$.

Leaves return $G = L \star Q^k$. Bob averages certificates at fixed $P_j$, and Alice returns~\eqref{eq:ico-Cstar}. All nodes average terminal combs and payoffs. Put $\bar{Q} = \overline{\bar{Q}_t}$, $\bar{R} = \overline{R_t}$, and $Y_t = F_{2a}(G_t; S_t)$. By~\eqref{eq:ico-test}, \eqref{eq:ico-kraus}, \eqref{eq:ico-cert-out}, and monotonicity,
\begin{equation}
\label{eq:ico-rec-step}
\begin{aligned}
  F_s\bigl(G_{\mathrm{out}}; S_{i-1}(\bar{Q})\bigr)
    &\succeq \Tr_{X_i} F_s(C_*; \bar{R}), \\
  F_s(C_*; \bar{R}) \otimes I_{A_i}
    &\succeq F_s(\bar{Y}; \overline{S_t})
     \succeq \overline{F_s(Y_t; S_t)}
     = \overline{F_{s+2a}(G_t; S_t)}.
\end{aligned}
\end{equation}
Here the returned mean determines the test through $\Tr_{X_i} \bar{R} = S_{i-1}(\bar{Q})$. Pair the lines via~\eqref{eq:ico-comb} for one arbitrary full deviation $P'$, possibly singular, to get
\begin{equation}
\label{eq:ico-rec-pair}
  \bigl\langle F_s\bigl(G_{\mathrm{out}}; S_{i-1}(\bar{Q})\bigr), P'_{i-1} \bigr\rangle
  \ge \overline{\bigl\langle F_{s+2a}(G_t; S_t), P'_i \bigr\rangle}.
\end{equation}
Every return on $\cU_j$ with terminal mean $\bar{Q}$ therefore satisfies
\begin{equation}
\label{eq:ico-rec-ind}
  \forall P',\; s \ge 0, \qquad
  \bigl\langle F_s\bigl(G; S_j(\bar{Q})\bigr), P'_j \bigr\rangle
  \ge \frac{u(P', \bar{Q})}{1 + 2\bigl(s + 2(k-j)a\bigr)}.
\end{equation}
At leaves use~\eqref{eq:ico-floor} and $f_s(x) \ge x/(1 + 2s)$ on $[0,2]$. Bob averages both arguments by joint concavity. Alice applies~\eqref{eq:ico-rec-pair} and the child bound at $s + 2a$. The numerator is linear.

For actual play, Bob averages pairings and Alice incurs~\eqref{eq:ico-cert-out}. By~\eqref{eq:ico-eit},
\[
  G_{\mathrm{root}}
  \le (1+a)^{2k}\bigl(w + 6ka + 10k^2/(a^2 K)\bigr)
  \le e^{2ka}(w + 7ka)
  \le w + 18ka,
\]
using $e^{2ka} \le 1 + 4ka \le 2$. At $j = s = 0$, \eqref{eq:ico-rec-ind} loses at most $4ka$ since $u \le 1$. With~\eqref{eq:ico-drift-sum} this gives
\begin{equation}
\label{eq:ico-gap}
  \max_{P'} u(P', \widehat{Q}) \le w + 22ka, \qquad
  \min_{Q'} u(\widehat{P}, Q') \ge w - (2k+1)a.
\end{equation}
The gap is at most $(24k+1)a < \varepsilon/2$. In~\eqref{eq:ico-bench}, uniform opponents give test $I_{16}/4$ and proportional effects; scores stay scalar, repairs trivial, and penalties zero. From $G_t = g S_i$, \eqref{eq:ico-Cstar} returns $(1+a)(f_{2a}(g) + 2a)S_{i-1}$. Induction from $g = 3/8$ thus gives $w = v = 3/8$.

\paragraph{Arithmetic size and spectral floors.}
The leaf count is
\begin{equation}
\label{eq:ico-Pi}
  \Pi = T_A^k T_B^{k+1}, \qquad
  T_A = \lceil 4\ell/a^4 \rceil, \qquad
  T_B = \Bigl\lceil \ell(8l/a)^2(b_0 + 8l b_0^2/a)^2 \Bigr\rceil.
\end{equation}
At most $\Pi$ iterations per level, including sequential repairs and contractions, give matrix gate count and depth bounded by $D_{\mathrm{gate}} = \poly(k, l, \Pi)$.

With $h_* = \max \eta T b$ over loops, $\|J_t\| \le h_*$, $\Tr e^{J_t} \ge d e^{-h_*}$, and $z \succeq e^{-2h_*} I/d$. Marginals retain this floor and are at most identity. Set $\lambda_i = \lambda_{\min}(P_i)$ for Alice and $\nu_h = \lambda_{\min}(\hat{z}_h)$ for Bob, with $\lambda_0 = \nu_0 = 1$. Then
\begin{equation}
\label{eq:ico-floors}
  \lambda_i \ge \frac{e^{-2h_*}\lambda_{i-1}}{2 \dim(\cU_i) c_i d_{i-1}}, \qquad
  \nu_h \ge \frac{e^{-2h_*}\nu_{h-1}}{2 \dim(\cV_h) c_h^B d_{h-1}^B}.
\end{equation}
Indeed, Alice's filter has squared least singular value at least $\lambda_{\min}(\rho) \ge \lambda_{i-1}/(2c_i)$, and $\|S\| \le d_{i-1}$. Bob has $K_h^2 \succeq K_h m_h K_h = \rho_h \succeq \nu_{h-1} I / (2 c_h^B d_{h-1}^B)$. Losses multiply only along ancestor paths; siblings restart from bounded scores.

\paragraph{Fixed-point evaluation.}
Fix $q = \poly(2 + \ell + k + l + 1/\varepsilon + \Pi)$ bounding log dimensions, log ideal gate norms, and log reciprocal divisors, with root inputs at least $2^{-q}I$. Indeed,~\eqref{eq:ico-floors} costs $O((k+l)(h_* + \ell + 1))$ bits. Multiply floors for $A_t^{\mathrm{wt}}, B, \sqrt{m_h}\rho_h\sqrt{m_h}$, use $\xi^2$ in~\eqref{eq:ico-smoothsign}, and square the inverse root of $I + a S^{-1/2} G S^{-1/2} \succeq I$ for resolvents. For upper bounds restart from traces, \Cref{lem:ico-switch}, and $h_*$ each iteration. Within fixed formulas add log bounds for products and log term counts for sums and traces. Thus $q$ precedes rounding.

Take Hermitian parts before matrix functions. Within $2^{-q-2}$ of the ideal inputs put $\alpha = 2^{-q-1}$. Root and inverse-root Lipschitz constants are $1/(2\sqrt{\alpha})$ and $1/(2\alpha^{3/2})$, by
\[
  \sqrt{A} - \sqrt{B} = \int_0^\infty e^{-t\sqrt{A}}(A - B)e^{-t\sqrt{B}}\,dt
\]
and multiplication by inverse roots. Duhamel's formula bounds exponential amplification by $e^{h_* + 1}$. With $q \ge 4(h_* + 1)$, product differences, traces, and reciprocals thus allow amplification $2^\beta$ with $\beta = 64(q+1)$ per elementary gate. For target $0 < \tau \le 1$, take $s = (D_{\mathrm{gate}} + 1)(\beta + 2) + q + \lceil \log(1/\tau) \rceil + 12$. Gate error $2^{-s}$ on received inputs gives depth-$d$ error at most $2^{-s + d(\beta+1)}$ by induction, preserving the neighborhood and meeting $\tau$.

For $Q = q+1$ use Newton--Schulz iteration
\[
  X_0 = 2^{-Q} I, \qquad
  E_0 = I - 2^{-2Q} A, \qquad
  X' = X(I + E/2), \qquad
  E' = E^2(3I + E)/4.
\]
In exact arithmetic $E = I - A X^2$, with eigenvalues $0 \le e < 1$ and $e' \le e^2$. Initially $1 - e \ge 2^{-3Q}$, and $1 - e' = (1-e)(1+e/2)^2$ grows by a factor of at least $25/16$ while $e \ge 1/2$. After $6Q + \lceil \log(s + Q + 8) \rceil$ steps, $X$ and $AX$ approximate inverse root and root within $2^{Q/2}\|E\| < 2^{-s-3}$. For exponentials use $m = 8(H + s + 8)$ Taylor terms with $H = \lceil h_* \rceil + 1$, giving tail at most $e^H(eH/m)^m < 2^{-s-3}$.

Expand each gate into scalar arithmetic with balanced dot products. Depth $D_1 = O((q+1)(m+Q))$ suffices by sequential powers. Exact intermediate magnitudes and reciprocal divisors are bounded by $2^{B_1}$ for $B_1 = O\bigl(q + (m+2)\log(H + m + 3)\bigr)$, since $\|X\| \le 2^{Q/2}$, $\|E\| \le 1$, powers and factorials are bounded by $(H + m + 1)^{m+2}$, and partial sums cost at most a dimension factor times a term bound. Within $2^{-B_1-2}$, scalar arithmetic amplifies errors by at most $2^{8(B_1+2)}$ by the product and quotient rules. Use $B_1 + 4$ integer bits, widened temporaries, and
\[
  p = s + q + B_1 + (D_1 + 2)\bigl(8(B_1 + 2) + 2\bigr) + 16
\]
fractional bits. The same depth induction keeps errors in range and pays the $2^{q+1}$ factor from component errors to operator norm, including truncation in the gate budget. Only exact iterates require commutation.
\end{proof}

\subsection{Complexity Classification, Quantum Switch, and Strictly Causally Nonseparable Hardness}

\begin{theorem}
\label{thm:ico-main}
Fix a constant bound on $\min(k, l)$ and assume the closed-process promise~\eqref{eq:ico-closed}.
\begin{enumerate}
  \item Succinct comparison with polynomial slot counts and polynomial total log dimension, uniform polynomial-space entry generation, and inverse-polynomial gap lies in $\mathrm{PromisePSPACE}$.
  \item It is $\mathrm{PromisePSPACE}$-complete at $k = l = 1$ both for coherent Quantum Switch games with private ports and interference readout, and for strictly causally nonseparable rational bipartite processes.
  \item For regular dense tables of bit length $N$, inverse-polylogarithmic gaps give logspace-uniform $\mathrm{NC}$ decision. For $1/\epsilon \le \polylog N$, logspace-uniform $\mathrm{FNC}$ gives additive $\epsilon$ values and exactly feasible rational combs of gap at most $\epsilon$, dyadic for power-of-two ports.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Proof strategy.}
Depth-first fixed-point evaluation of \Cref{lem:ico-comp} yields succinct $\mathrm{PromisePSPACE}$ membership, while compressing trivial slots and applying exact rational retraction~\eqref{eq:ico-exact} in logspace-uniform parallel circuits yields the dense $\mathrm{NC}/\mathrm{FNC}$ bounds. For $k=l=1$ hardness, we embed an amplified one-round private-question $\mathrm{PSPACE}$ game separately into a coherent Quantum Switch with interference readout and into a tensor product with the strictly causally nonseparable rational process $W_o(2/3)$.

Swapping players and replacing $L$ by $W - L$ gives $1 - v$. With $k$ fixed,~\eqref{eq:ico-Pi} is polynomial in $\ell, l, 1/\varepsilon$. Set $\tau = \varepsilon/4$. For known gap lower bound $\gamma$, choose dyadic $\varepsilon \in [\gamma/16, \gamma/8]$ and approximate the threshold midpoint within $\gamma/8$. Apply~\eqref{eq:ico-gap}.

For input length $n$, require port data, thresholds, and entries to $p$ fractional bits in fixed $\poly(n+p)$ space. Polynomial-size switch circuits with effective gates qualify. Enumerate path pairs for $C^* H C$, retaining interference and matching environment labels. Polynomially many bits cover path labels and rounding over exponentially many polynomial-length products. Request $s + q + 2$ entry bits. Depth-first recomputation needs $O((D_{\mathrm{gate}}+1)(D_1+2))$ frames of indices and short words. Reuse generator space, bounding configurations and checking ranges off promise. This gives polynomial space.

For dense inputs, use prefix sums and parallel selection to delete slots with both dimensions equal to one, retaining one slot per empty side. By~\eqref{eq:ico-comb}, these repeat a prefix. Thus $k + l \le \log(\dim\cU_k \dim\cV_l) + 2 = O(\log N)$. Clocks and word lengths are polylogarithmic. On $1^N$, a logspace generator enumerates compressed lengths and orientations for in-circuit selection. Schedule with fixed upper bounds for $k, l, \ell, 1/\varepsilon$, round clocks up, and recompute $h_*$. This preserves $3l\rho_{\mathrm{reg}} + l b_0^2/C \le 5a/8$ and~\eqref{eq:ico-drift-sum}--\eqref{eq:ico-gap}.

Short arithmetic and multiplexers compute port products, permutations, and address masks. Pad root inputs by identity and exclude padding from exponential traces. Truncate fixed-point data. For rationals, locate leading bits in parallel and divide leading significands with $O(\log N)$ guard bits since $\Tr W \le N$. Parallel entries, shared predecessors, balanced sums, and even serial short division give polynomial size and polylogarithmic depth. Gate, call, entry, tree, and bit indices use $O(\log N)$ generator space. Words are computed inside the circuit.

\paragraph{Exact feasibility.}
Use a dyadic $\varepsilon \in [\epsilon/16, \epsilon/8]$. Mix the mean prefixes with $I/d_i$ at a common dyadic weight $\theta \in [\epsilon/32, \epsilon/16]$. Compute Hermitian dyadic $Y_i$ within $\zeta \le \theta/(4k d_k)$ in operator norm of these mixtures, budgeting for prefix averages. Set exactly
\begin{equation}
\label{eq:ico-exact}
  \widetilde{P}_0 = 1, \qquad
  \widetilde{P}_i = Y_i + \bigl(\widetilde{P}_{i-1} \otimes I_{X_i} - \Tr_{A_i} Y_i\bigr) \otimes \frac{I_{A_i}}{a_i}.
\end{equation}
Marginals are exact. Since $\|\Tr_{A_i}\| \le a_i$, norm errors satisfy $e_i^* \le 2\zeta + e_{i-1}^*/a_i \le 2i\zeta < \theta/d_i$, preserving positivity. Since $\Tr(L \star Q) \le d_k$, correction costs at most $\theta/2$ and mixing at most $\theta$. Bob uses $W - L$ analogously, giving gap at most $\epsilon/16 + 3\theta < \epsilon$. From denominator $2^p$ for $Y_i$, denominator $2^p d_i$ suffices in~\eqref{eq:ico-exact}, within uniform $\mathrm{FNC}$ (cf.~\Cref{thm:dense-comb}).

\paragraph{Private questions.}
Reduce from true quantified Boolean formulas, which suffices since every polynomial-space promise problem has a $\mathrm{PSPACE}$ separator. Over a binary extension field use $xy$, $1 - x$, and $x + y - xy$ for $\mathrm{AND}$, $\mathrm{NOT}$, and $\mathrm{OR}$. Multilinearize by successive interpolations
\[
  R_j f = (1 - x_j)f|_{x_j=0} + x_j f|_{x_j=1}.
\]
Eliminate quantifiers inside out by product (universal) or arithmetic $\mathrm{OR}$ (existential) of endpoint values, multilinearizing after each step. This preserves Boolean semantics. Interpolation never increases other degrees and elimination raises individual degrees to at most two. Hence formula length plus two is a common individual degree bound $D$. Pad the step count $m$ to a power of two by repeating initial interpolations, adding a dummy variable if needed. Choose the least $q = 2^b > 4mD$, finding an irreducible modulus by polynomial-time trial division.

Read backwards from the truth bit. Each node's claim combines endpoint values of the next univariate restriction, using the current coordinate for interpolation. A fresh uniform challenge sets the variable of that step, giving the child claim by evaluation. Depth and preceding challenges specify the node. The referee evaluates the original arithmetization at leaves.

Choose edge depth $i < m$ and parent player independently and uniformly. Sample a path to depth $i+1$. Privately send each player its padded endpoint without role labels. Each nonleaf answer gives $D+1$ coefficients, claiming the prescribed endpoint combination. Force root claims one for Alice and zero for Bob, penalizing inconsistency by immediate loss. Ignore leaf answers. Otherwise the parent wins exactly when its evaluation at the fresh challenge equals the child claim.

The player matching the truth answers honestly. For a deterministic opponent let $e_i$ be its wrong-claim rate at uniform depth-$i$ nodes, identically distributed in either interior role. Then $e_0 = 1$, $e_m = 0$. A wrong parent loses immediately or submits a different polynomial before seeing the challenge; its collision probability is at most $D/q$. A correct opposing child loses. Honest success is at least
\[
  (2m)^{-1} \sum_{i < m} \bigl[(1 - D/q)e_i + 1 - e_{i+1}\bigr]
  > \frac{1}{2} + \frac{3}{8m}.
\]
Batch $B = 18m^2 + 1$ independent copies and take majority. Basis questions and measured answers reduce joint quantum deviations to kernels on question strings. Given the opponent's questions and answers, seeds remain conditionally independent since the kernel cancels. With coordinatewise honesty, majority is monotone in each conditional success probability. A worst answer therefore minimizes each separately, yielding an independent strategy. Chebyshev bounds failure by $16m^2/(9B) < 1/10$.

For seeds $r$ with weights $p_r$, questions $x_r, y_r$, and decision $d(r,a,b)$, take diagonal tables
\[
  (W_{\mathrm{priv}}, L_{\mathrm{priv}})_{xayb, xayb}
  = \sum_{r:\,(x_r, y_r) = (x,y)} p_r\bigl(1, d(r,a,b)\bigr).
\]
They satisfy~\eqref{eq:ico-closed} by trace preservation and have polynomial-size referee descriptions.

\paragraph{Coherent switch.}
Keep an orthogonal seed record and use an independent qubit target $\sigma = \ket{0}\bra{0}$. Each box acts on the target and its own private ports; other wires bypass it. Order maps $C_0, C_1$ share local operations and environment labels. Take
\[
  C = \frac{\ket{0}C_0 + \ket{1}C_1}{\sqrt{2}}, \qquad
  W = C^* C, \qquad
  L_0 = C^*(I \otimes H_{\mathrm{priv}})C.
\]
Each order is normalized. The private decision $H_{\mathrm{priv}}$ ignores control and target. Lift any private Alice strategy by resetting the target independently to $\sigma$. In either order, Bob's joint deviation $\Phi$ induces $Y \mapsto \Tr_{T_{\mathrm{out}}}\Phi(\sigma \otimes Y)$. Bob's symmetric lift therefore proves equality of base and private values despite possible target signaling.

Use $L = 7L_0/8 + L_+/8$, where
\[
  L_+ = C^*\bigl(\ket{+}\bra{+} \otimes I\bigr)C
  = \frac{W}{2} + \frac{C_0^* C_1 + C_1^* C_0}{4}.
\]
With identical private operations, target gates $I, I$ and $X, Z$ give plus probabilities one and zero, both half after dephasing. As $0 \preceq L_+ \preceq W$, yes values are at least $63/80$ and no values at most $17/80$. Interference survives in $L$ although $W$ mixes definite orders. This lower bound requires private ports.

\paragraph{Strict causal nonseparability.}
Use $W_{\mathrm{OCB}} = W_o(2/3)$, which is positive since $2\sqrt{2}/3 < 1$ and normalized with witness $4/3 > 1$ by \Cref{prop:common-test}. Group ports into one joint slot per player and set
\[
  \widetilde{W} = W_{\mathrm{priv}} \otimes W_{\mathrm{OCB}}, \qquad
  \widetilde{L} = L_{\mathrm{priv}} \otimes W_{\mathrm{OCB}}.
\]
Positivity is immediate. To check normalization under arbitrary joint operations with memory, fix private input $x$ and read private answer $a$. This induces a qubit instrument $P_a^x$ with channel sum, and likewise $Q_b^y$. Total mass is
\[
  \sum_r p_r \sum_{a,b} \langle W_{\mathrm{OCB}}, P_a^{x_r} \otimes Q_b^{y_r} \rangle
  = \sum_r p_r = 1.
\]
Alice may use any private kernel with an independent fixed qubit channel $P_{\mathrm{aux}}$. Bob induces $q(b \mid y) = \langle W_{\mathrm{OCB}}, P_{\mathrm{aux}} \otimes Q_b^y \rangle$, independent of $x$. Symmetry gives equality of values. Closing private wires locally with constant-answer channels leaves $W_{\mathrm{OCB}}$ and preserves each definite order, since remaining instruments extend locally by these channels. A separable decomposition would contradict the witness. Only the private ports grow.
\end{proof}

\section{Higher-Order Quantum Information, Operator-Algebraic Rigidity, and Structural Obstructions}
\label{sec:app-qi-obs}

Optimal synthesis error equals four times the testing advantage over random guessing. Two further exact identities reduce adversarial quantum transmission and phase estimation to decision problems. We then characterize the marginal maps admitting uniform resolvent repair, culminating in surjective partial-trace rigidity, and establish the geometric, boundary-slope, and local round-compression obstructions demonstrating the sharpness of the causal resolvent framework.

Throughout this appendix we use fixed interaction depth unless stated otherwise. Succinct instances have polynomial-size generating circuits and effective inverse-polynomial gaps. Dense instances give explicit open matrices or probability tables of total bit length $N$, with $1/\epsilon\le\polylog N$ for additive error $\epsilon$ or inverse gap. Dense bounds are logspace-uniform, with $\mathrm{NC}$ for decision and $\mathrm{FNC}$ for numerical or matrix output.

\subsection{Optimal \texorpdfstring{$k$}{k}-Slot Quantum Comb Synthesis and Two-Step Adversarial Coherent Storage}

Use unnormalized Choi matrices in input-output order. On ports $X_i\to A_i$, $1\le i\le k$, a deterministic comb is the last member of a sequence
\[
 P_0=1,\qquad P_i\succeq 0,\qquad
 \Tr_{A_i} P_i = P_{i-1}\otimes I_{X_i}.
\]
Write $\operatorname{Comb}(k)$ with the port list understood. All port dimensions are positive and may vary independently. A binary tester prepares the first input, maps each intermediate output and its memory to the next input and new memory, and measures the last output with its memory. For two deterministic combs $R,T$ on the same ports, set
\[
 \|R-T\|_{\diamond,k}
 = \max_{\mathcal{D}} \|\mathcal{D}[R]-\mathcal{D}[T]\|_1
 = 2\max_{D}\langle D, R-T\rangle.
\]
Here $\mathcal{D}$ retains a final quantum state, and $D$ is the effect of one outcome of a binary tester in the trace pairing. The last equality is the positive-part variational formula for a traceless Hermitian matrix. It includes arbitrary reference systems. For $k=1$ this gives the usual diamond distance of channels.

A physical supermap $\cM$ is an acyclic circuit with a fixed order of open controller and external turns. Inserting a controller $P$ gives an external comb $\cM(P)$ matching the ports of the target $T$. Define
\[
 \Delta_k(\cM,T)
 = \inf_{P\in\operatorname{Comb}(k)} \|\cM(P)-T\|_{\diamond,k}.
\]
Compactness gives attainment. Internal and external dimensions are unrelated. Both lists have length $k$ after padding with trivial ports.

\begin{lemma}[Exact causal minimax reduction]
\label{lem:comb-minimax}
Let $v$ be the value to the maximizing tester against the minimizing controller in the equal-prior discrimination game for $\cM(P)$ and $T$. Let $t_*$ be the minimum of $t\ge 0$ subject to
\[
 P\in\operatorname{Comb}(k),\qquad
 Z\succeq \cM(P)-T,\qquad Z\in t\,\operatorname{Comb}_{\mathrm{ext}}(k).
\]
Then
\begin{equation}\label{eq:appF-comb-minimax}
 \Delta_k = 4v - 2 = 2t_*.
\end{equation}
\end{lemma}

\begin{proof}
Fix product bases. Order the legs of the physical Choi matrix $H$ of the open circuit by controller and external histories, so that
\[
 \cM(P) = \Tr_{\mathrm{int}}\big[H(P^{\mathsf T}\otimes I)\big].
\]
Summing outer products of open circuit amplitudes gives $H\succeq 0$ for rectangular ports as well. Write $Q_0,Q_1$ for the two final diagonal blocks of the tester's physical strategy matrix, before transposition. Outcome zero guesses the inserted circuit. In the effect convention $D=Q_0^{\mathsf T}$, and
\[
 \langle D,\cM(P)\rangle
 = \Tr\big[H(P^{\mathsf T}\otimes Q_0^{\mathsf T})\big]
 = \langle H^{\mathsf T}, P\otimes Q_0\rangle.
\]
The \emph{full transpose} $H^{\mathsf T}\succeq 0$ is essential here. On the target branch feed the controller fixed dummy inputs and discard its answers. The resulting deterministic co-strategy $W$ satisfies $\langle W,P\rangle=1$. With the tester's last bit read in the computational basis the payoff is
\[
 u = \tfrac{1}{2}\langle H^{\mathsf T},P\otimes Q_0\rangle
   + \tfrac{1}{2}\langle W\otimes T^{\mathsf T},P\otimes Q_1\rangle
   = \tfrac{1}{2} + \tfrac{1}{2}\langle D,\cM(P)-T\rangle.
\]
The public schedules coincide and the branch bit stays private. Padding gives a two-comb game. Compact convex minimax and optimal testing for each fixed controller give $\Delta_k=4v-2$.

For the second equality write the external ports as $Y_i\to B_i$. A tester effect satisfies $0\preceq D\preceq R_k\otimes I_{B_k}$, where
\[
 R_i\succeq 0,\qquad
 \Tr_{Y_i} R_i = R_{i-1}\otimes I_{B_{i-1}}\ (i>1),
 \qquad \Tr R_1 = 1.
\]
These conditions suffice by purifying successive prefixes and implementing the final effect on the support of the purification. For $L=\cM(P)-T$, dualizing $\max\langle D,L\rangle$ gives $Z_k\succeq L$, $Z_i\succeq 0$ and
\[
 \Tr_{B_i} Z_i \preceq Z_{i-1}\otimes I_{Y_i},
 \qquad Z_0 = t,
\]
with objective $\min t$. Indeed the multiplier for the bound on $D$ is $Z_k$, and maximizing over each $R_i\succeq 0$ gives the displayed inequality in descending order. Strictly positive uniform tester prefixes and half the total effect give strict feasibility. In ascending order add each positive slack tensored with a fixed output state to $Z_i$, using the already enlarged $Z_{i-1}$. This enforces equality and preserves the last domination. The resulting chain is exactly a scaled comb, including the zero chain at $t=0$. Strong duality and minimization over $P$ finish the proof.
\end{proof}

\begin{theorem}[Complexity and synthesis]
\label{thm:comb-synth}
For every fixed $k\ge 1$, the succinct gap problem for $\Delta_k$ is $\mathrm{PromisePSPACE}$-complete. Dense decision is in $\mathrm{NC}$. In $\mathrm{FNC}$ one can approximate the value to $\epsilon$ and output an exactly feasible dyadic controller comb attaining distance at most $\Delta_k+\epsilon$.
\end{theorem}

\begin{proof}
Apply the fixed-turn bounds (\Cref{thm:finite-prec,thm:dense-comb}) to \Cref{lem:comb-minimax} with tolerances reduced fourfold. Dense branch matrices require permutations, transposes, tensor products and partial traces. Recover deterministic prefixes by tracing later outputs and taking fixed diagonal blocks on the corresponding input identities. For hardness already at one slot, prepare $A_x$ from a measured external parameter, pass it through the controller, and compare with the preparation $T_x$ of \Cref{thm:deficiency} below. The diamond distance is the maximum output trace distance over $x$. Indeed after measuring the parameter, each reference block is positive, and the triangle bound is a convex average of the individual distances. Basis inputs attain the maximum. Thus $\Delta_1=2\delta(A,T)$. That deficiency reduction is independent of this theorem. Idle turns give all $k$.

For arbitrary rectangular ports we detail dyadic feasibility. Write $a_i=\dim A_i$, $A_{\le i}=\prod_{j\le i}a_j$. Start with an ideal averaged controller within $\epsilon/4$ in distance and mix its prefixes with $I/A_{\le i}$ in proportion $\theta$, a power of two in $[\epsilon/32,\epsilon/16]$. The mixed prefixes $P_i^*$ have spectral floor $\theta/A_{\le i}$ and the distance increases by at most $2\theta$. Compute Hermitian dyadics $Y_i$ within operator error $\zeta\le\theta/[2A_{\le k}\sum_{i=1}^k(1+a_i)]$ of them. Set $\widetilde P_0=1$ and use exact arithmetic for
\[
 \widetilde P_i = Y_i +
 (\widetilde P_{i-1}\otimes I_{X_i}-\Tr_{A_i} Y_i)
 \otimes \ket{0}\bra{0}_{A_i}.
\]
The marginal is exact without division by $a_i$. Errors satisfy $e_i\le e_{i-1}+(1+a_i)\zeta$, hence every corrected prefix remains positive. Each fixed tester payoff has a positive controller coefficient of trace at most $A_{\le k}$ by testing the uniform controller. The distance loss is therefore at most $4A_{\le k}e_k\le 2\theta$. All additional precision is logarithmic in the dimensions and reciprocal tolerance. The operations have the claimed parallel complexity. Exactness concerns the Choi table, without a circuit-size claim for its realization.
\end{proof}

\begin{theorem}[Two-step adaptive quantum error correction]
\label{thm:adaptive-qec}
Approximating the optimal error for ideal coherent storage under a succinct controllable non-Markovian noise comb with two controller slots is $\mathrm{PromisePSPACE}$-hard. The reduction can require private quantum memory across the slots. For a padded family and integers $q\ge 2$, $B\ge 1$ every controller retaining only classical information between slots suffers distance at least $2(1-q^{-B})$, even on yes instances with arbitrarily small optimal error.
\end{theorem}

\begin{proof}
Use $\mathrm{PSPACE}\subseteq\mathrm{IP}\subseteq\mathrm{QIP}(3)$ with perfect completeness and bounded soundness: $\mathrm{PSPACE}=\mathrm{IP}$ by Shamir~\cite{Shamir1992} and three-message parallelization with perfect completeness and bounded soundness ($\mathrm{QIP}=\mathrm{QIP}(3)$) by Kitaev and Watrous~\cite{KitaevWatrous2000}. Apply it to a total polynomial-space promise separator. The noise privately stores a logical qubit and runs the verifier. It sends a dummy first input, receives the first proof message, issues the verifier question, and checks the second response. Release the qubit unchanged on acceptance and with a Pauli $X$ on rejection. The remaining external ports are trivial. With acceptance probability $p$ the channel is $p\,\rmid+(1-p)\Ad_X$, of distance exactly $2(1-p)$ from storage by testing $\ket{0}$. This gives the gap reduction.

To allow for quantum information returned through the noise, let $D$ be the verifier question dimension. Pad with a chain of $B+\lceil\log_q D\rceil$ maximally entangled pairs of local dimension $q$, of joint half-dimension $L\ge Dq^B$. Send one half of each at the first slot, retain the references and test all returned halves at the second slot, requiring every test to pass. For binary circuits round $L$ up to a power of two and use qubit pairs. An unrestricted controller stores the halves privately. Ignoring the added test recovers the old upper bound since the extra local mixed state could be prepared privately.

Conditioned on any classical memory, the second quantum input has dimension $D$, so its joint state with the references is a mixture of vectors of Schmidt rank at most $D$. Local Kraus operators preserve this bound. Each such unit vector has squared overlap at most $D/L$ with the rank-$L$ maximally entangled state by Cauchy--Schwarz. Averaging and dropping the verifier check gives $p\le D/L\le q^{-B}$. The padding uses polynomially many wires for polynomial $B\log q$.
\end{proof}

\begin{proposition}[Two limitations of reformulation]
\label{prop:reform-limits}
Relative feasibility in a positive packing and covering formulation of the single-controller SDP can lose a constant in synthesis error. Moreover a fixed state representation of every controller against all tests, with dimension $D$, observable norm at most $B$ and additive payoff error at most $1/4$, can require
\[
 B^2\ln D \ge d/32.
\]
\end{proposition}

\begin{proof}
At $t=0$ in \Cref{lem:comb-minimax} use a controller with input dimension $d+1$ and trivial output. Its normalization is equivalently $P\preceq I$, $\Tr P\ge d+1$, $P\succeq 0$. Feed it $\ket{0}$ and prepare $\ket{0}$ externally in dimension $2d+3$. The last packing constraint is
\[
 \bra{0}P\ket{0}\,\ket{0}\bra{0} \preceq T = I/(2d+3).
\]
The only exact controller is $I$, of distance $2(1-1/(2d+3))$. Yet $P=(1+1/d)(I-\ket{0}\bra{0})$ meets the covering and target constraints and violates the first packing bound by factor $1+1/d$ only. When both packing right sides are multiplied by $1+\eta$ and the covering right side by $1-\eta$, feasibility is equivalent to
\[
 (d+1)(1-\eta) \le (d+1/(2d+3))(1+\eta).
\]
The right side is the sum of the individual diagonal caps, attainable by a diagonal matrix. Hence the exact threshold is $\eta=1/(2d+2)$. This obstructs a dimension-independent additive guarantee from the standard relative guarantee for this reformulation.

For the second assertion take the $d$ tests reading a binary function on one of $d$ inputs. Every sign pattern $s\in\{-1,1\}^d$ is implemented by a deterministic channel. If the encoding state $\sigma_s$ is independent of the test and $\|H_i\|\le B$ with $|\langle H_i,\sigma_s\rangle-(1+s_i)/2|\le 1/4$, averaging independent uniform signs gives
\[
 d/4 \le \E \lambda_{\max}\Big(\sum_i s_i H_i\Big)
 \le \frac{\ln D}{t} + \frac{tdB^2}{2}\qquad (t>0).
\]
For the upper bound apply the trace exponential bound on the top eigenvalue, Jensen's inequality and successively Golden--Thompson with $\E e^{ts_i H_i}=\cosh(tH_i)\preceq e^{t^2B^2/2}I$. Optimizing $t$ proves the claim. The estimates leave room for coordinates depending on the opposing prefix.
\end{proof}

\subsection{Blackwell--Le Cam Statistical Deficiency, Weyl Jamming, and Adversarial Phase Metrology}

\begin{theorem}[Comparison of experiments]
\label{thm:deficiency}
Let a classical parameter $x$ index two preparations $A_x,T_x$ on possibly different spaces $A,B$. The directed deficiency
\[
 \delta(A,T) = \inf_K \sup_x \tfrac{1}{2}\|K(A_x)-T_x\|_1
\]
uses a stochastic map for classical experiments and a channel for quantum experiments. Deciding separated high and low values is $\mathrm{PromisePSPACE}$-complete in either succinct model, even with a zero versus constant promise. With explicit dense tables the problem is in logspace-uniform $\mathrm{NC}$.
\end{theorem}

\begin{proof}
\emph{Proof strategy.}
Upper bounds follow by recasting the directed deficiency as an equal-prior discrimination game between a parameter-selecting tester and a postprocessing responder, and assembling the dense payoff tables in logspace-uniform $\mathrm{NC}$. For hardness, we encode a constant-degree arithmetized TQBF consistency chain into binary-output linear tests whose zero-error feasibility is equivalent to formula truth, and then amplify the inverse-polynomial gap to zero versus constant via independent free tuples of parameters.

Zero deficiency means that a common postprocessing reproduces the target exactly, by compactness. A tester submits a classical $x$ and distinguishes $K(A_x)$ from $T_x$ with equal priors. The responder sees only the source sample or state on the live branch. The value is $(1+\delta)/2$ by the trace-distance formula and minimax. Measuring the parameter register and retaining a private copy prevents coherent superpositions from enlarging the parameter set. The fixed-round bounds (\Cref{thm:finite-prec,thm:dense-comb}) apply. In the classical case the given preparation probabilities and the identity wiring also generate the dense payoff tables by parallel arithmetic. Likewise, in the quantum case, the dense payoff tables $(D_i,L)$ of size $\poly(N)$ are assembled in logspace-uniform $\mathrm{NC}$ directly from $\{A_x,T_x\}$ and the unnormalized $\{0,1\}$-valued identity-forwarding Choi matrix $J_{\mathrm{id}}=\sum_{j,k}\ket{j}\bra{k}\otimes\ket{j}\bra{k}$ (using parallel arithmetic for branch combination and header selection per \Cref{thm:dense-comb}).

We give a classical reduction. Use the low-degree chain of the private-question lower bound (\Cref{thm:one-round-hard}), first making the individual degree constant. Replace occurrences of each variable by separate existential copies quantified innermost and conjoin a chain of equalities linking the original to its copies. Every assignment has a unique consistent extension, and each variable occurs only a bounded number of times after expanding the equalities. Linearizations and quantifier elimination therefore give constant individual degree bound $D$. With $m$ steps and a field of polynomial size $q>4mD$ a power of two, the true claims satisfy
\[
 v_s = g_s(p_s),\qquad v_{sr} = p_s(r),\qquad \deg p_s\le D.
\]
The empty claim is the truth bit, and terminal claims at length $m$ are efficiently evaluable. At node $s$ decode any of $L=q^{D+1}$ words $a$ as a polynomial $p_{s,a}$ with claim $c_{s,a}=g_s(p_{s,a})$. At the root replace words claiming anything but one by the constant one, and at the leaves set every claim to the true terminal value.

Seek distributions $z_{s,a}$ at the nodes with equalities, for every edge $s\to sr$ and field element $b$,
\[
 \sum_{a:\,p_{s,a}(r)=b} z_{s,a}
 = \sum_{a:\,c_{sr,a}=b} z_{sr,a}.
\]
A true formula has a deterministic solution. These constraints are tests of a binary-output classical postprocessing. Its probability of one on input $(s,a)$ is $z_{s,a}$. Introduce a complementary input for each variable and a zero input. Test the latter against zero, each uniform complementary pair against $1/2$, and each uniform node against $1/L$. For an edge equality with index sets $I,J$, sample uniformly among $2L$ positions. Use the left variables on $I$, the right complements on $J$, and the zero input elsewhere. Target probability is $|J|/(2L)$. The parameter selects one test. All samplers have polynomial-size circuits.

If every error is at most $\eta$, node masses differ from one by at most $L\eta$, complementary sums from one by $2\eta$, and each edge discrepancy is at most $6L\eta$ by clearing denominators. For $L\eta<1/2$ normalize each node, increasing the last bound to at most $8L\eta$. Let $e_i$ be the mean probability of a false claim at uniform depth-$i$ nodes. A false claim entails a polynomial different from the true one, hence a wrong evaluation on at least $1-D/q$ of the challenges. The equality for $b=v_{sr}$ gives
\[
 e_{i+1} \ge (1-D/q)e_i - 8L\eta.
\]
On a false formula $e_0=1$, $e_m=0$, so $\eta\ge 1/(16mL)$, also valid in the excluded large-error case.

To amplify, take $h$ independent preparations with the \emph{free tuple} of parameters $(x_1,\ldots,x_h)$. Exact postprocessing tensorizes. If the base deficiency is at least $\gamma$, finite minimax applied to the signed testing advantage gives a prior and tests $0\le E_x\le 1$ with ideal mean $\alpha$ and simulated mean at most $\alpha-\gamma$ for every rule. Draw the parameters independently from this prior and threshold the mean test score at $\alpha-\gamma/2$. Under ideal sampling the failure probability is at most $1/(h\gamma^2)$ by variance. For any joint simulator, condition on all source observations. The posterior factors, and conditioning further on the simulated tuple leaves it unchanged. For a fixed output tuple the test coins are then independent. The probability of exceeding the threshold increases in each conditional success probability, so a maximizing tuple can be selected coordinatewise from the local observations. Unconditioning this product rule gives the same variance bound on simulated success. Thus some tuple has distance at least $1-2/(h\gamma^2)$. Polynomial $h$ suffices. Measuring the output of a quantum simulator on these diagonal instances gives a classical rule with no greater error. Conversely every classical rule is a channel. This proves both hardness claims, using closure under complement for either promise orientation.
\end{proof}

\begin{remark}[The single-prover verification boundary]
\label{rem:single-prover-def}
For polynomial $d_B=\dim B$, including binary outputs, large deficiency admits direct single-prover verification.

By minimax a witness consists of a prior $p$ and effects $E_x$ on $B$. Its advantage is $\alpha-\beta$, where
\[
 \alpha = \sum_x p_x\Tr(E_x T_x),\qquad
 H = \sum_x p_x A_x^{\mathsf T}\otimes E_x,\qquad
 \beta = \max_K\langle H,J_K\rangle
 = \min_{Y\otimes I_B\succeq H}\Tr Y.
\]
Strict feasibility gives duality and $0\le\beta\le 1$. The prover declares $t\in[0,1]$ as an upper bound on $\beta$. The verifier keeps a fair coherent control, sending a copy to the prover.
\begin{itemize}
\item In branch zero receive $x$ coherently, keep a copy, prepare $A_x$, and send half a normalized entangled pair on $B$ for a binary reply. With prior $p$ induced by the copied label and conditional reply effect $E_x$, the retained success matrix on $AB$ is $H^{\mathsf T}/d_B$, since the retained half carries $E_x^{\mathsf T}/d_B$.
\item In branch one receive a state $Y_0$ on $A$ before sending half a fresh pair as above. Keep success coherently with probability $t$. The success matrix is bounded by $tY_0\otimes I_B/d_B$.
\end{itemize}
Pad messages and send all purifying work registers except control, success and $AB$ to the prover. Allow a final operation, recover the branch copy and XOR the control into it before testing the control in the sign basis. Include the returned copy in the residual system so even a dishonest return leaves the success marginals unchanged. For branch success vectors $\xi_i$ before the fair amplitudes, the joint probability of success and minus is $p_-=\|\xi_0-\xi_1\|^2/4$. Honest play achieves zero if $t\ge\beta$. Choose $tY_0\succeq Y^{\mathsf T}$ for an optimal dual $Y$, filling any trace slack. For $t>0$ the prover can steer a canonical purification of $R=Y_0\otimes I_B/d_B$ to $Z=H^{\mathsf T}/(td_B)\preceq R$ with effect $(R^{-1/2}ZR^{-1/2})^{\mathsf T}$ on the support. On success the marginals then coincide. Controlled isometries align the purifications and the XOR erases the honest branch copy. At $t=\beta=0$ both success vectors vanish.

A private alternative test uses branch zero with the same initial exchange and sends $T_x$ instead, scoring the reply with mean $\alpha$ for the same $p,E_x$. The success matrices in the coherent test differ in trace norm by at most $4\sqrt{p_-}$. Pairing with $J_K^{\mathsf T}$ and using $J_K\preceq d_B I$ by block Cauchy--Schwarz and $\Tr_B J_K=I$ gives $\beta\le t+4d_B^2\sqrt{p_-}$. Hence
\[
 \alpha - t - \Lambda p_- \le \delta + 4d_B^4/\Lambda.
\]
For promise gap $g$ set $\Lambda_0=\lceil 32d_B^4/g\rceil$, $L=2^{\lceil\log_2(\Lambda_0+2)\rceil}$, and $\Lambda'=L-2\ge\Lambda_0$. Round honest $t$ upward to a dyadic grid of mesh at most $g/8$, implement the branch-one success amplitude $\sqrt{t}$ coherently by a reversible dyadic comparator while retaining the ancilla in the purifying work register for purification alignment, and select among the reply test, a coin of mean $1-t$, and the complement of the minus event using $L$ equiprobable fair-coin slots with counts $1,1,\Lambda'$. Since $4d_B^4/\Lambda'\le g/8$, the resulting promise gap is at least $3g/(4L)$, which remains inverse polynomial for polynomial $d_B$ and $1/g$. For $B$ output bits the cost bound grows exponentially in $B$. This limitation of the direct protocol implies no separation from $\mathrm{QIP}=\mathrm{PSPACE}$.

For polynomially many small-output factors on free tuples, $\max_i\delta_i\le\delta_{\mathrm{joint}}\le\sum_i\delta_i$. Fixing the other parameters, appending their source states and discarding their outputs proves the lower bound. Product simulation and telescoping prove the upper bound. For zero versus constant, the prover can therefore name a factor of inverse-polynomial deficiency, even in the amplified construction above. These inequalities need not resolve general thresholds, and fixing other parameters need not be possible on a diagonal family of repeated identical parameters.
\end{remark}

\begin{theorem}[Transmission and phase estimation]
\label{thm:weyl-phase}
A fixed-round side experiment has a maximizing receiver, a minimizing adversary and a referee retaining a hidden classical label. Both players may influence the experiment through their ports. In each comparison the two games have identical side interfaces, delivery times and observable scheduling information. The receiver can use private systems at the prescribed times in the side experiment and make a final classical guess.

In the transmission experiment let the delivered factors have dimensions $d_j$ with $\prod_j d_j=d$. The guessed label is exactly the full tuple $h=(h_j)_j$ of Weyl basis indices, one $h_j\in\ZZ_{d_j}^2$ per factor. The products $W_h=\bigotimes_j W^{(j)}_{h_j}$ form a Hilbert--Schmidt orthogonal unitary basis of size $d^2$. Unused labels may have probability zero. Each message half comes from a fresh maximally entangled pair independent of the other pairs and of the side experiment before its prescribed error.

In the phase experiment fix the strategies, the initial state and all nonquery operations, including the adversary's instruments, independently of $\theta$. The players may still act adaptively on systems carrying phase information through the side ports. Replacing the queries by private counter operations is allowed in the bit experiment with the same side interfaces and the same opportunity for a final classical guess.
\begin{enumerate}
\item For full-rate transmission a product Weyl error $W_h$ acts on a $d$-dimensional message, half of a maximally entangled state with an inaccessible reference. Each error component is fixed when its subsystem is delivered, possibly adaptively and correlated with the side experiment. The receiver returns a $d$-dimensional output at the end, with no bypass channel. Optimal guaranteed entanglement fidelity equals optimal guaranteed label success in the side experiment alone,
\[
 V_{\mathrm{ent}} = V_{\mathrm{lab}}.
\]
\item Let a hidden bit $b$ give a phase offset $\pi b$. Let $\Delta$ be the optimal guaranteed bias $\E(-1)^{b+\hat b}$ for estimating $b$ from the side experiment alone. The receiver now has $\ell\ge 1$ uses of $\diag(1,(-1)^b e^{i\theta})$, interleavable with its operations, with $b$ fixed before the queries. Only these queries depend explicitly on $\theta$. For the score $(1+\cos(\hat\theta-\theta))/2$, with uniform phase or a worst-case phase, the value is
\[
 V_{\mathrm{ph}} = \tfrac{1}{2} + \tfrac{1}{2}\cos\!\left(\frac{\pi}{\ell+2}\right)\Delta.
\]
\end{enumerate}
Both value problems are $\mathrm{PromisePSPACE}$-complete for succinct experiments and admit dense $\mathrm{NC}$ decision algorithms.
\end{theorem}

\begin{proof}[Proof of \Cref{thm:weyl-phase}, Part~1]
Take $\ket{\Omega}=d^{-1/2}\sum_j\ket{jj}$ and use a Weyl basis with $\Tr(W_h^*W_g)=d\,\1_{h=g}$. Given a label strategy, store the corrupted systems and apply $W_{\hat h}^*$ at the end. Conditional fidelity is $|\Tr(W_{\hat h}^*W_h)/d|^2=\1_{\hat h=h}$.

Conversely, run a transmission strategy with halves of private fresh entangled pairs delivered at the prescribed times, retaining the other halves. At the end measure the output and retained halves in the Bell basis
\[
 \ket{\Omega_h} = (\overline{W_h}\otimes I)\ket{\Omega},
\]
with the reference first. On each classical branch, $(I\otimes W_h)\ket{\Omega}=(W_h^{\mathsf T}\otimes I)\ket{\Omega}$. Each transposed error acts on an untouched reference and commutes past all later operations. Moving it to the final fidelity test gives exactly the Bell projector above. This works on subnormalized branches, including correlations induced by earlier receiver actions.

More explicitly, let $J_h$ denote the open strategy matrix obtained in the private-pair simulation with this final outcome, and $J_*$ the same matrix with the final registers discarded. Weyl twirling gives
\[
 d^{-2}\sum_h W_h X W_h^* = \Tr(X)I/d,\qquad
 \sum_h \ket{\Omega_h}\bra{\Omega_h} = I,\qquad
 \sum_h J_h = J_*.
\]
Average phases then shifts for the first identity, and twirl one half for the second. Linearity in the final effect gives the third on all open indices. The instrument is therefore legal independently of the opposing strategy.
\end{proof}

\begin{proof}[Proof of \Cref{thm:weyl-phase}, Part~2]
Set $c_\ell=\cos(\pi/(\ell+2))$. For the upper bound average uniformly over $\theta$, which also bounds a worst-case guarantee. Simulate any estimation strategy in the bit experiment by replacing each query by a coherent increment of a private counter controlled by its query bit. In a purification the resulting vector has components $\ket{j}\psi_j$, $0\le j\le\ell$. On a fixed $b$ branch the physical vector is $\sum_j e^{ij(\theta+\pi b)}\psi_j$. This follows by induction over the queries, retaining measurement records and all environments. The same expansion holds branchwise with the adversary's operations included, which need no knowledge of the counter.

Perform the original final measurement, obtaining $\phi$, and let $\sigma_{b,d\phi}$ be the subnormalized counter matrix on this branch. For $S=\sum_{j=0}^{\ell-1}\ket{j}\bra{j+1}$, integrating $e^{i(\phi-\theta)}$ selects just the matrix entries $(j+1,j)$. The mean cosine score before the affine rescaling is therefore
\[
 \sum_b (-1)^b \int \Tr\big[\operatorname{Re}(e^{i\phi}S)\,\sigma_{b,d\phi}\big].
\]
The Hermitian part is diagonally unitarily equivalent to $(S+S^*)/2$. The latter has eigenvectors with coordinates proportional to $\sin((j+1)m\pi/(\ell+2))$, $1\le m\le\ell+1$, and eigenvalues $\cos(m\pi/(\ell+2))$. Its norm is $c_\ell$. The two effects $(I\pm\operatorname{Re}(e^{i\phi}S)/c_\ell)/2$ thus give a bit strategy whose bias times $c_\ell$ is exactly the averaged cosine, for every adversary.

For attainability run a bit strategy and independently prepare amplitudes
\[
 s_j = \sqrt{2/(\ell+2)}\sin((j+1)\pi/(\ell+2)).
\]
Encode $j$ by a string of $j$ ones followed by $\ell-j$ zeros and query each position. In the resulting frequency basis use the Fourier POVM $\ket{e_\phi}\bra{e_\phi}\,d\phi/(2\pi)$, where $\ket{e_\phi}=\sum_j e^{ij\phi}\ket{j}$, and report $\phi-\pi\hat b$. Equivalently take an equally spaced grid of more than $\ell+1$ points with reciprocal grid size as weight. Fourier orthogonality gives conditional expected cosine $(-1)^{b+\hat b}\sum_j s_j s_{j+1}=(-1)^{b+\hat b}c_\ell$ at every phase. This independent probe never enters the side ports.

The label and bit games use ordinary final classical answers. For hardness run a private-question game (\Cref{thm:one-round-hard}) of value $v$ and hide its result. After this game, before any queries, choose zero on acceptance and an independent uniform label otherwise, returning no further information. Guessing zero is optimal, so $V_{\mathrm{lab}}=d^{-2}+(1-d^{-2})v$ and the analogous bit bias is $v$. Constant $d\ge 2$ and one query suffice. The identities transfer the upper bounds (\Cref{thm:finite-prec,thm:dense-comb}) since $c_\ell\ge 1/2$ and its scalar value is computable to the required precision $2^{-p}$: when $\ell$ is supplied in binary and $\ell>2^p$, outputting $1$ already achieves error $1-c_\ell\le\pi^2/(2(\ell+2)^2)<2^{-p}$ before range reduction and convergent power series.
\end{proof}

\subsection{Operator-Algebraic \texorpdfstring{$C^*$}{C*}-Subalgebra Towers and Surjective Partial-Trace Rigidity}

We use the ambient, unnormalized matrix trace on every algebra, including its multiplicities on direct summands. A trace-preserving conditional expectation $E:\cB\to\cM$ onto a unital $C^*$-subalgebra is the trace-orthogonal projection. In particular it is completely positive, its trace adjoint is inclusion, and
\[
 E(CZD) = C E(Z) D\qquad (C,D\in\cM).
\]
These facts also follow by averaging conjugations by the unitary group of the commutant in the ambient matrix algebra and restricting to $\cB$.

For each player take $\cB_0=\CC$ and finite-dimensional inclusions $\cM_i\subseteq\cB_i\subseteq\cB(\cH_i)$ with common identity at each level. A prefix satisfies
\[
 P_0 = 1,\qquad P_i\in\cB_i^+,\qquad
 E_i(P_i) = \cL_i(P_{i-1}),
\]
where $\cL_i:\cB_{i-1}\to\cM_i$ is completely positive. Every prefix extends by inclusion. Use a separate tower for $Q$. The causal normalization consists of positive $W_i$ in the product of the two marginal algebras with
\[
 W_0 = 1,\qquad
 (\cL_{i,Y}^*\otimes\cL_{i,N}^*)W_i = W_{i-1},
 \qquad 0\preceq L\preceq W_r.
\]
Let $\Pi_Y,\Pi_N$ be the trace-preserving conditional expectations from the ambient matrix algebras onto the terminal strategy algebras $\cB_{r,Y},\cB_{r,N}$. For an ambient payoff effect use
\[
 L' = (\Pi_Y\otimes\Pi_N)L \in \cB_{r,Y}\otimes\cB_{r,N},
 \qquad 0\preceq L'\preceq W_r.
\]
The product expectation is positive and fixes $W_r$, so it maps the complementary effect to $W_r-L'$. By trace orthogonality it leaves every legal pairing unchanged,
\[
 u(P,Q) = \langle L, P_r\otimes Q_r\rangle
        = \langle L', P_r\otimes Q_r\rangle.
\]
Use $L'$ and $W_r-L'$ at the leaves. Each side has a faithful reference normalization $S_i^{\mathrm{ref}}\in\cM_i$, with $S_0^{\mathrm{ref}}=1$ and $\cL_i^* S_i^{\mathrm{ref}}=S_{i-1}^{\mathrm{ref}}$. The proof also works with the one-sided causal weights below given directly and the same leaf domination. In that case project each ambient leaf coefficient by the corresponding one-sided expectation, which fixes its dominating weight.

\begin{theorem}[Conditional expectations and sharp repair]
\label{thm:cstar-towers}
For $r\ge 1$ and $0<\varepsilon\le 1$, the smooth-sign recursion on these towers has the per-side guarantee of \Cref{thm:quad-mmw} and the iteration count of the quartic alternative in \Cref{rem:quartic-alt}. With zero initial scores in every call, $N_i$ the larger ambient matrix order at level $i$ and $\ell_i=1+\lceil\log N_i\rceil$, take
\[
 a = \frac{\varepsilon}{5r},\qquad
 T_i = \left\lceil 4\ell_i (5r/\varepsilon)^4 \right\rceil.
\]
In exact arithmetic the scalar output $w$ has value error at most $\varepsilon$ and the returned pair has saddle gap at most $2\varepsilon$. The optimal uniform resolvent repair coefficient for equal masses is $1/2$ over this class. For the prescribed sandwich repair by $\sqrt{\rho}\,m^{-1/2}$ with $m\succ 0$, the optimal uniform coefficient is $1$.
\end{theorem}

\begin{proof}
\emph{Proof strategy.}
We first establish both sharp equal-mass repair constants ($1/2$ with an additive marginal slack in $\cM$, and $1$ for the Petz sandwich alone) via the variational formula for the resolvent $f_a$ (\Cref{lem:resolvent}) together with explicit matching families. We then lift the opponent-conditioned causal coordinates, bimodularity of $E_i$, and the smooth-sign regret step directly into the tower $\cM_i\subseteq\cB_i$, verifying that functional calculus and both repair maps remain closed inside $\cB_i$.

We first prove the two repair assertions. Put $m=E(z)$ for $z\in\cB^+$ and let $\rho\in\cM^+$ have the same trace. For $f_a(G)=G(I+aG)^{-1}$ we seek one $\hat z\in\cB^+$ with $E(\hat z)=\rho$ and
\[
 \langle f_a(G),z\rangle \le
 \langle G,\hat z\rangle + \frac{C}{a}\|m-\rho\|_1
 \qquad (G\succeq 0,\ a>0).
\]
If $B\in\cM$ and $\hat z\succeq BzB^*$, the variational formula
\[
 \langle f_a(G),XX^*\rangle
 = \min_Y \big\{\langle G,YY^*\rangle + a^{-1}\|X-Y\|_2^2\big\}
\]
with $X=\sqrt{z}$, $Y=BX$ bounds the cost before division by $a$ by $\|(I-B)\sqrt{m}\|_2^2$. This uses trace preservation and the bimodule identity.

For the additive repair take
\[
 A = \rho+(m-\rho)_+ = m+(\rho-m)_+,\qquad
 B = \sqrt{\rho}\,A^{-1/2},\qquad
 \hat z = BzB^* + (\rho - BmB^*).
\]
Inverses here act on the support. Since $m,\rho\preceq A$, the added element of $\cM$ is positive and the marginal is exact. Moreover
\[
 \|(I-B)\sqrt{m}\|_2^2 \le
 \|(I-B)\sqrt{A}\|_2^2
 = \|\sqrt{A}-\sqrt{\rho}\|_2^2
 \le \Tr(A-\rho) = \tfrac{1}{2}\|m-\rho\|_1.
\]
The inequality uses $\sqrt{A}\succeq\sqrt{\rho}$. For the identity expectation and two orthogonal pure states $z,\rho$, the only repair is $\rho$. Taking $a=1$ and $G=tz$ as $t\to\infty$ proves optimality.

For the usual Petz repair $B=\sqrt{\rho}\,m^{-1/2}$, $m\succ 0$, take $\hat z=BzB^*$. Its cost is at most $\|\sqrt{m}-\sqrt{\rho}\|_2^2\le\|m-\rho\|_1$ by the square-root trace inequality. To see sharpness, take probability vectors
\[
 p = (1-u-u^3, u, u^3),\qquad q = (1-u-u^3, u^3, u)
\]
for small $u>0$. Let $x=\sum_j\sqrt{p_j}\ket{jj}$, $y=\sum_j\sqrt{q_j}\ket{jj}$, $z=xx^*$, and use $E(Z)=\Tr_2(Z)\otimes I/3$ with $\rho=E(yy^*)$. This repair is exactly $yy^*$. For $G=t(I-yy^*)$ and $a=1$ the limiting ratio of the required cost to the marginal error is
\[
 \frac{1-|\langle x,y\rangle|^2}{2(u-u^3)}
 = \frac{1-(1-u-u^3+2u^2)^2}{2(u-u^3)}
 \longrightarrow 1.
\]

We next verify the recursion. On the first side put
\[
 S_i^\circ = W_i\star Q_i,\qquad
 S_i = (S_i^\circ + S_i^{\mathrm{ref}})/2,\qquad
 Z_i(P') = \sqrt{S_i}P'_i\sqrt{S_i}.
\]
Pairing $W_i$ with $Q_i$ uses only $E_{i,N}(Q_i)=\cL_{i,N}(Q_{i-1})$. Consequently $S_i$ belongs to $\cM_i$, is fixed before the current loop, and $\cL_i^* S_i=S_{i-1}$. Thus $\Tr Z_i(P')=1$ for every legal deviation. Define
\[
 \cT_i(Y) = \sqrt{S_i}\cL_i(Y)\sqrt{S_i},
 \qquad \Phi_i(F) = S_{i-1}^{-1/2}\cT_i^*(F)S_{i-1}^{-1/2}.
\]
Bimodularity gives $E_i Z_i(P')=\cT_i(P'_{i-1})$. The map $z\mapsto S_i^{-1/2}zS_i^{-1/2}$ takes the trace-one positive elements of $\cB_i$ with this marginal bijectively onto the legal extensions of that prefix. The map $\Phi_i$ is unital completely positive and
\[
 \langle\Phi_i(F), Z_{i-1}(P')\rangle
 = \langle F, Z_i(P')\rangle \qquad (F\in\cM_i).
\]
At a leaf, contracting $L'$ against $Q_r$ and conjugating by $S_r^{-1/2}$ gives $g_r\in\cB_{r,Y}$ with $0\preceq g_r\preceq 2I$, since the contraction is dominated by $S_r^\circ\preceq 2S_r$. It pairs with $Z_r(P')$ to give $u(P',Q)$. The second side uses $W_r-L'$ in the same way for $1-u$.

At each parent call start the score at zero. Let $\rho=\cT_i(P_{i-1})$, $K=1/a$, $b=2K$, $\eta=a/b^2$, $d=\dim\cH_i$ and $\xi=a/(Kd)$. At each iteration form the normalized exponential $z_t$ of the accumulated score, repair it to $\hat z_t$ and recurse once on the two extensions obtained by inverse conjugation. For returned child certificate $g_{i,t}$ use
\[
 U_t = E_i z_t - \rho,\qquad F_t = U_t(U_t^2+\xi^2 I)^{-1/2},
 \qquad H_t = f_a(g_{i,t}) - K F_t.
\]
The score increment is $\eta H_t$. Starting from the projected leaf coefficients, functional calculus keeps $F_t$ in $\cM_i$ and the scores and Gibbs states in $\cB_i$. Both repairs stay in $\cB_i$ by the inclusion $\cM_i\subseteq\cB_i$. The regret bound for $\|H_t\|\le b$ yields
\[
 D = K\bar F + (\overline{\langle H_t,z_t\rangle} + 2a)I
 \succeq \overline{f_a(g_{i,t})} \succeq 0.
\]
Here $D\in\cM_i$, with the same order in the ambient algebra. Return $g_{i-1}=\Phi_i(D)\in\cB_{i-1}^+$. Since $\langle F_t,U_t\rangle\ge\|U_t\|_1-d\xi$, either repair gives
\[
 \langle D,\rho\rangle \le
 \overline{\langle g_{i,t},\hat z_t\rangle} + 2a + Kd\xi
 = \overline{\langle g_{i,t},\hat z_t\rangle} + 3a.
\]
For every $s\ge 0$, operator Jensen, monotonicity and the resolvent composition law (\Cref{lem:resolvent}) give
\[
 f_s(g_{i-1}) \succeq \Phi_i(f_s(D)),\qquad
 f_s(D) \succeq \overline{f_{s+a}(g_{i,t})}.
\]
Inclusion preserves functional calculus, and $Z_i(P')$ is common to every child. Thus the deviation comparison passes to the parent, averaging extensions separately. Let $\hat P,\hat Q$ be the resulting mean strategies and $w$ the nested mean of the leaf payoffs to the first side. For either side the played-prefix bound incurs $3a$ per level. Starting at $s=0$ at the root, the deviation comparison reaches the leaves at $s=ra$, where $f_{ra}(g_r)\succeq g_r/(1+2ra)$. Since each deviating payoff is at most one, this costs at most $2ra$ additively. Using the same leaf draws for $w$ and $1-w$, the two comparisons give
\[
 \max_{P'} u(P',\hat Q) \le w + 5ra,\qquad
 \min_{Q'} u(\hat P,Q') \ge w - 5ra.
\]
By minimax the value lies between these responses. Thus the value error is at most $\varepsilon=5ra$ and the saddle gap is at most $2\varepsilon$.
\end{proof}

Implementation requires the usual access and conditioning bounds on the maps, adjoints and reference weights. The original repair suffices since $E_i z_t\succeq\lambda_{\min}(z_t)I$ by unitality, even for singular targets.

For adaptive classical-quantum instruments take a direct sum over histories $h$, questions $x$ and answers $a$ of blocks on $\cH_h\otimes X_{h,x}\otimes A_{h,x,a}$. Embed a marginal block by tensoring with every answer identity. The expectation sums answer partial traces over $a$ and divides by $\sum_a\dim A_{h,x,a}$ before embedding. Embed $P_h\otimes I_{X_{h,x}}$ with the same divisor for the parent map. Reference weights extend by a strictly positive question law given $h$ and the normalized question identity. This allows branch-dependent dimensions and includes ordinary combs with single labels. For group-equivariant networks restrict to the fixed-point algebras of the history representations. Equivariant parent maps and invariant marginal algebras ensure that expectations commute with compact group averaging, which preserves pairings against invariant strategies.

\paragraph{Which channels admit a uniform repair?}
For a CPTP map $M:\cB(H)\to\cB(K)$ define $C_*(M)$ as the infimum of constants $C$ such that for every $z\succeq 0$ and every attainable $\rho\in M(\cB(H)^+)$ there is $\hat z\succeq 0$ with $M\hat z=\rho$ and
\[
 \langle f_a(G),z\rangle - \langle G,\hat z\rangle
 \le (C/a)\|Mz-\rho\|_1
 \qquad\text{for all } a>0,\ G\succeq 0.
\]
Masses may differ. The zero target with $G=tI$ at $a=1$ forces $C_*\ge 1$. Common scaling permits subnormalized inputs. Write
\[
 S = M^*(\operatorname{Herm}(K)),\qquad
 \kappa(S) = \sup_{0\ne W\in S,\ W\succeq 0}
 \min\{\lambda:\ P_W\preceq B\preceq \lambda P_W,\ B\in S\},
\]
where $P_W$ is the support projection. Each minimum exists by scaling $W$ and compactness. Finiteness asks for a uniform bound over all occurring supports.

\begin{theorem}[Converse characterization]
\label{thm:converse-repair}
For every finite-dimensional CPTP map,
\[
 C_*(M)<\infty \quad\Longleftrightarrow\quad \kappa(S)<\infty.
\]
The criterion below uses only positivity and trace preservation.
\end{theorem}

\begin{proof}
\emph{Proof strategy.}
By scaling $a$ to $1$ and applying convex separation together with fiber duality and minimax, finiteness of $C_*(M)$ is shown equivalent to sandwiching every $f(W)$ below $W$ by $M^*Y$ of bounded norm $\|Y\|\le C$. Taking $tW$ as $t\to\infty$ immediately forces $\kappa(S)\le C$; conversely, finiteness of $\kappa(S)$ supplies the sandwich by induction on the rank of $W$ via a parallel-sum Schur-complement bound.

Write $f=f_1$. By $a f_a(G)=f(aG)$ it suffices to treat $a=1$. We first show that a finite $C$ works precisely when
\begin{equation}\label{eq:appF-repair-char}
 \forall W\in S,\ W\succeq 0,\quad
 \exists Y=Y^*,\quad \|Y\|\le C,\qquad
 f(W)\preceq M^*Y\preceq W.
\end{equation}
Necessity follows by applying repair to $G=W$ and target $Mw$ with arbitrary $w\succeq 0$. The pairing with $W$ is constant throughout that fiber. Hence for all $z,w\succeq 0$,
\[
 \langle f(W),z\rangle - \langle W,w\rangle
 \le C\|M(z-w)\|_1.
\]
If~\eqref{eq:appF-repair-char} failed, the compact convex set of pairs $(M^*Y-f(W), W-M^*Y)$ for $\|Y\|\le C$ would be strictly separated from the product positive cone. The separating pair must be positive, say $(z,w)$, and maximizing its pairing over $Y$ would contradict this inequality by trace-norm duality.

Conversely, fix $z,\rho$ and $G\succeq 0$. The fiber $\cF_\rho=\{w\succeq 0:Mw=\rho\}$ is compact by trace preservation. Fiber duality gives
\[
 \max_{w\in\cF_\rho}\langle G,w\rangle
 = \inf_{D=D^*,\,M^*D\succeq G}\langle D,\rho\rangle.
\]
Indeed the primal is feasible and $D=tI$ is strictly dual feasible for $t>\|G\|$. For any such dual majorant $W=M^*D$, monotonicity and~\eqref{eq:appF-repair-char} imply
\[
 \langle f(G),z\rangle \le \langle Y,Mz\rangle
 \le C\|Mz-\rho\|_1 + \langle D,\rho\rangle,
\]
using attainability for the final comparison. Take the infimum. To obtain a single repair, apply convex-concave minimax to $\langle f(G),z\rangle-\langle G,w\rangle$ with $w$ minimized over the compact fiber and $0\preceq G\preceq tI$ maximized. Operator concavity supplies concavity in $G$. The nonempty closed sets of repairs for integer $t$ are nested in the fiber and have a common point. This proves~\eqref{eq:appF-repair-char}, also at a finite infimal constant by compactness of the balls for $Y$.

Apply~\eqref{eq:appF-repair-char} to $tW$ and let $t\to\infty$ along a convergent subsequence of witnesses. Since $M^*$ is positive and unital, the limit $B$ of their images satisfies $P_W\preceq B\preceq CI$ and vanishes on $\ker W$. Thus $\kappa(S)\le C$.

Suppose now $\kappa=\kappa(S)<\infty$. It suffices to sandwich $f(W)$ and $W$ by an element of $S$ of uniformly bounded norm. A fixed linear right inverse of $M^*$ on $S$ then supplies $Y$ in~\eqref{eq:appF-repair-char}. We prove the sandwich by rank induction, with norm bounds $L_0=0$ and $L_j=\kappa(1+L_{j-1})$. Work on $P=P_W$ and take $P\preceq B\preceq\kappa P$ in $S$. If $W\succeq B$, use $B$. Otherwise let $t\in(0,1)$ be the least eigenvalue of $B^{-1/2}WB^{-1/2}$ on $P$. Then $R=W-tB$ is positive of smaller rank.

The needed Schur-complement inequality, with $c=1/\kappa$, is
\begin{equation}\label{eq:appF-schur-ineq}
 f(W) \preceq tB + f_c(R).
\end{equation}
Indeed for positive $X$ on $P$ write
\[
 X:B = B - B(X+B)^{-1}B
 = B^{1/2} f(B^{-1/2}XB^{-1/2}) B^{1/2}.
\]
This Schur complement is increasing in the second argument, since its quadratic form at $x$ is the minimum over $y$ of $y^*Xy+(x-y)^*B(x-y)$. Thus $f(W)=W:P\preceq W:B$. Applying the scalar inequality $f(s+t)\le t+f(s)$ in the spectral representation of $B^{-1/2}RB^{-1/2}$ gives $W:B\preceq tB+R:B$. Finally $R:B\preceq R:(\kappa P)=f_{1/\kappa}(R)$. Extending by zero proves~\eqref{eq:appF-schur-ineq} without a loss in $c$.

Apply induction to $cR$ to find $V\in S$ between $f(cR)$ and $cR$ of norm at most $L_{j-1}$. Then $tB+c^{-1}V$ is between $f(W)$ and $W$ and has norm at most $L_j$. The zero matrix starts the induction, and $j\le\dim H$. This proves sufficiency.
\end{proof}

\begin{corollary}[Surjective partial-trace rigidity]
\label{cor:pt-rigidity}
Suppose $M$ is CPTP and linearly surjective onto $\cB(K)$. Then
\[
 C_*(M)=1 \quad\Longleftrightarrow\quad
 M(X) = \Tr_F(U^*XU)
\]
for some finite-dimensional $F$ and unitary $U:K\otimes F\to H$.
\end{corollary}

\begin{proof}
Put $\Psi=M^*$. Surjectivity makes $\Psi$ injective. At constant one the limiting argument above shows that every support projection of a positive element of $S$ belongs to $S$ and has a preimage of norm at most one. Every spectral projection of $A\in S$ belongs to $S$. Indeed for the largest eigenvalue $\lambda$, subtract the support of $\lambda I-A$ from $I$ to obtain the top projection. Subtract a multiple of that projection from $A$ to move this eigenvalue below the original minimum, and continue until all distinct original eigenvalues have been treated. Every projection $P\in S$ is itself a support, as is $I-P$. Consequently
\[
 \|\Psi^{-1}(P)\|\le 1,\qquad \|I-\Psi^{-1}(P)\|\le 1,
\]
so its preimage is an effect. Spectral decomposition now makes the inverse positive on $S$.

The effect interval in $S$ has precisely the projections as extreme points. They are ambient extreme points, and a fractional eigenvalue permits perturbation along its spectral projection in $S$. Hence the order isomorphism preserves projections. In a Stinespring representation $\Psi(A)=V^*(A\otimes I)V$, the identity $\Psi(P^2)=\Psi(P)^2$ gives $(I-VV^*)(P\otimes I)V=0$ for each projection $P$. By linearity the range of $V$ reduces the full matrix algebra acting on the first factor. Its range projection belongs to the commutant $I\otimes\cB(F_0)$, so the range is $K\otimes F$ for a subspace $F\subseteq F_0$. Taking adjoints gives the asserted partial trace. Conversely, for such a map $W=\Psi(D)\succeq 0$ implies $D\succeq 0$ and $\Psi(f(D))=f(W)$. This proves~\eqref{eq:appF-repair-char} with $C=1$, which is minimal.
\end{proof}

All three qualifications in \Cref{cor:pt-rigidity} are necessary. Diagonal pinching in dimension at least two has constant one by~\eqref{eq:appF-repair-char} on diagonal matrices and fails surjectivity. In dimension at least two, transposition is positive, trace preserving and onto, respects scalar functional calculus and has constant one by the same criterion, but its Choi matrix is the flip, negative on the antisymmetric subspace. Finally $M(X)=pX+(1-p)\Tr(X)I/d$ for $0<p<1$, $d\ge 2$, is an invertible channel with full adjoint range and hence finite constant. It sends pure states to mixed states, whereas in equal dimensions the asserted partial trace is a unitary channel. In fact the inverse adjoint applied to a rank-one projection has largest eigenvalue $[1-(1-p)/d]/p>1$, a lower bound on $C_*$ by~\eqref{eq:appF-repair-char} applied to multiples of that projection.

\subsection{Geometric, Boundary-Slope, and Local Round-Compression Obstructions}

The same game can force both a dimension loss in a common causal coordinate system and a steep boundary support; the joint bound below is sharp. The subsequent obstructions govern communication under a local change of schedule and direct competing-prover midpoint reversal.

\begin{theorem}[Geometric and spectral obstructions]
\label{thm:geom-obstr}
The following bounds hold, with $D$ the number of possible forwarded basis states and $\Lambda>0$ a payoff scale. Write
\[
 s_\alpha = \frac{\Lambda^2}{4\alpha} - \alpha,
 \qquad 0<\alpha\le\Lambda/4.
\]
\begin{itemize}
\item \textbf{Common weight.} A single trace-one comparison weight dominating every raw question weight up to a factor $b$ can require $b\ge D$, with equality attainable.
\item \textbf{Boundary slope.} For linear continuation objectives on extensions with a prescribed partial-trace marginal $\cM Z=\rho$, where $\cM=\Tr_A$, the least slope of an additive $\alpha$ upper support at the boundary of a qubit marginal segment can equal $s_\alpha$. In the worst case over Hermitian objectives of operator norm at most $\Lambda$, the least operator norm of such a supporting functional on the marginal state space is $\Theta(\Lambda^2/\alpha)$ in the indicated range.
\item \textbf{Joint bound.} On one family of $D$ branches, let a regularizer of range $R$ be $1$-strongly convex in a single norm. If each branch at the common boundary point admits an additive $\alpha$ upper support of dual norm at most $L$, then
\[
 R L^2 \ge \frac{D}{8} s_\alpha^2.
\]
Equality holds on the branch cube in Euclidean geometry.
\item \textbf{Clock tests.} For an inconsistent identity computation of length $T$, the minimum possible maximum local rejection is $\Theta(T^{-3})$. The sum of the test projectors has condition number $\Theta(T^2)$. Resolving the local gap from the optimal score alone, rounded to nearest on a fixed-point grid, requires at least $3\log T - O(1)$ fractional bits.
\end{itemize}
\end{theorem}

\begin{proof}
\emph{Proof strategy.}
The common-weight bound follows by summing diagonal entries over forwarded basis states. The boundary-slope identity arises from a two-qubit Bell continuation whose square-root singularity at $t=0$ forces slope $s_\alpha$, matched globally by Petz filtering and minimax. Combining $D$ independent copies on an affine branch cube couples strong convexity to dual branch norms via a binary martingale, while the clock bounds follow from a sinusoidal trial state and telescoping purification estimates.

Let No submit a $D$-dimensional system and forward it as the next question to Yes. A basis submission gives $R_i^\circ=\ket{j}\bra{j}$. If $R_i^\circ\preceq bF$ for every $j$ and $\Tr F=1$, summing $1\le b F_{jj}$ gives $b\ge D$. Taking $F=I/D$ suffices even for arbitrary input states. For the actual basis submission the history-dependent $R_i=(R_i^\circ+I/D)/2$ needs only the factor $2D/(D+1)$.

Now let Yes send two qubits successively, with first marginal $\rho_t=\diag(1-t,t)$. Test against $\ket{\phi}=(\ket{00}+\ket{11})/\sqrt{2}$. The optimal scaled continuation is
\[
 h(t) = \max_{Z\succeq 0,\ \Tr_2 Z=\rho_t}
        \Lambda\bra{\phi}Z\ket{\phi}
      = \Lambda\big(\tfrac{1}{2}+\sqrt{t(1-t)}\big).
\]
Indeed the $00,11$ diagonal entries are bounded by $1-t,t$ and the off-diagonal modulus by their geometric mean. The pure state with amplitudes $\sqrt{1-t},\sqrt{t}$ on these two strings attains equality. Repair to $\rho_0$ kills this coherence, forcing trace-norm change at least $2\sqrt{t(1-t)}$ by testing against $\ket{00}\bra{11}+\ket{11}\bra{00}$.

An upper support means $h(t)\le h(0)+\alpha+st$ for all $t\in[0,1]$. Parametrizing the upper semicircle by $(1-2t, 2\sqrt{t(1-t)})$ gives
\[
 \max_t\big\{\Lambda\sqrt{t(1-t)}-st\big\}
 = \tfrac{1}{2}\big(\sqrt{\Lambda^2+s^2}-s\big).
\]
Thus $s\ge s_\alpha$ is necessary and sufficient, and zero slack admits no finite slope. A matrix multiplier $H$ induces slope $H_{11}-H_{00}\le 2\|H\|_{\mathrm{op}}$. Equality in this norm conversion holds for $H=\diag(-s/2,s/2)$ and $s\ge 0$.

For the matching worst-case bound fix the partial trace $\cM=\Tr_A$ from states on $B\otimes A$ to states on $B$. Let $\rho$ be a state on $B$ and $g=g^*$ on $B\otimes A$ with $\|g\|_{\mathrm{op}}\le\Lambda$. Put
\[
 h_g(\rho) = \max_{Z\succeq 0,\ \Tr Z=1,\ \cM Z=\rho}
             \langle g,Z\rangle.
\]
For a full-rank state $Z$, put $m=\cM Z$ and apply the filter $F=\sqrt{\rho}\,m^{-1/2}\otimes I_A$. The state $\hat Z=FZF^*$ has marginal $\rho$. The displacement of the purification represented by $\sqrt{Z}$ satisfies
\[
 \|(I-F)\sqrt{Z}\|_2^2
 = \|\sqrt{m}-\sqrt{\rho}\|_2^2
 \le \|m-\rho\|_1
\]
by the square-root inequality. The trace norm of the difference of the two pure-state projectors is at most twice this displacement, and tracing out the purifier is contractive. Hence
\[
 \langle g,Z\rangle \le h_g(\rho) + 2\Lambda\sqrt{\|\cM Z-\rho\|_1}.
\]
Mixing $Z$ with a vanishing fraction of the maximally mixed state extends this inequality to singular $Z$. For $k>0$, apply bilinear minimax over the compact state space of $Z$ and the full ball of Hermitian operators $H$ on $B$ of operator norm at most $k$. Trace-norm duality gives
\[
 \min_{\|H\|_{\mathrm{op}}\le k}\max_Z
 \big\{\langle g,Z\rangle - \langle H,\cM Z-\rho\rangle\big\}
 \le h_g(\rho) + \max_{e\ge 0}\big(2\Lambda\sqrt{e}-ke\big)
 = h_g(\rho) + \Lambda^2/k.
\]
Take $k=\Lambda^2/\alpha$. One minimizing $H$ gives $h_g(\sigma)\le h_g(\rho)+\alpha+\langle H,\sigma-\rho\rangle$ for every state $\sigma$ on $B$. The qubit example requires $\|H\|_{\mathrm{op}}\ge s_\alpha/2$ even after minimizing over all supporting operators. The lower bound concerns the worst case and grows as $1/\alpha$ for fixed $\Lambda$.

For the joint example, follow the forwarded question by the two submissions just described. Yes may measure the question in the basis and independently prescribe $\rho_{t_j}$ for each outcome $j$. These prefixes form an affine cube $t\in[0,1]^D$, with branch values $h(t_j)$ when No sends $j$. The scale $\Lambda$ multiplies the objective in the estimate. The unscaled Bell test is a legal win measurement. Restricting any common geometry to the cube preserves strong convexity in the induced norm and can only decrease dual norms. At $t=0$ every branch support $g_j$ satisfies
\[
 s_\alpha \le \langle g_j,e_j\rangle \le L\|e_j\|.
\]
Starting at the center, independently set each coordinate to a fair bit in turn. Conditional on the previous choices the two children have the current point as midpoint and differ by $e_j$. Strong convexity raises the conditional expected regularizer by at least $\|e_j\|^2/8$. Summation proves the bound. For $\tfrac{1}{2}\|t-\1/2\|_2^2$ the range is $D/8$ and $g_j=s_\alpha e_j$ suffices. This argument requires a common norm and a linear certificate for each branch. It gives no corresponding lower bound for history-dependent coordinates $S_i$ and the family of weighted resolvents $F_s(G;S_i)$.

Finally require the unchanged data bit to start at zero and end at one. Test the invalid endpoints $(0,1),(T,0)$ and each clock projector onto $(\ket{t+1}-\ket{t})/\sqrt{2}$ tensored with the data identity. Use the globally normalized state throughout. With data one, the amplitudes
\[
 a_t = \sqrt{2/(T+1)}\sin(\pi t/(2T)),\qquad 0\le t\le T,
\]
are normalized by pairing $t$ with $T-t$. The endpoints pass and each edge rejects with probability at most $\pi^2/(4T^2(T+1))$. Conversely purify a state and write $u_t,v_t$ for its coefficient vectors at bits zero and one. If the largest rejection is $p$, then $\|u_T\|,\|v_0\|\le\sqrt{p}$, and each adjacent difference has norm at most $\sqrt{2p}$. Telescoping yields $1\le 2(T+1)(1+\sqrt{2}T)^2 p$. For total rejection $E$, Cauchy--Schwarz instead bounds each vector by $(1+\sqrt{2T})\sqrt{E}$. Thus the sum of the projectors has minimum eigenvalue $\Theta(T^{-2})$ by the same trial state, and maximum eigenvalue between one and three by the squared triangle inequality on the edges. The local score rounds to zero when the rounding half-unit exceeds the displayed upper bound, just as for a consistent computation. This precision requirement concerns that score. Even the largest local violation can be superpolynomially small for a superpolynomial clock.
\end{proof}

\begin{theorem}[Local compression]
\label{thm:local-comp}
Consider a two-round classical question schedule. A payoff-oblivious local compression fixes a one-round question state, answer ports and a decoding measurement producing a classical transcript, independently of the terminal payoff. The two players act locally. Only the final scoring of the decoded transcript uses the payoff. Even with quantum questions, answers and decoding, preserving the value for every Boolean payoff to fixed additive error $\epsilon<1/4$ can require $\Omega_\epsilon(2^m)$ answer qubits for an $m$-bit second question.
\end{theorem}

\begin{proof}
Let No name $i\in[M]$, $M=2^m$, forward $i$ to Yes and collect a sign $a$. All unused ports are trivial. Denote the decoded pair by $(I,A)$. For each string $z\in\{-1,1\}^M$, the payoff $\1\{a=z_i\}$ has value one. Thus some compressed Yes strategy guarantees $\Pr[A=z_I]\ge 1-\epsilon$ against every No strategy. For each $i$ the payoff $\1\{I\ne i\}$ has original value zero. Some compressed No strategy therefore forces $\Pr[I=i]\ge 1-\epsilon$ against every Yes strategy. Pairing the two strategies gives
\[
 \Pr[A=z_i] \ge 1 - 2\epsilon.
\]
The order of the quantifiers is essential. The same encoding of $z$ works for all $i$, and the decoder for $i$ is independent of $z$.

Let $\rho_z$ be the state after Yes acts but before No acts, on the $q$-qubit Yes answer and all systems available to the decoder, including No's question. Locality leaves a fixed marginal $\omega$ outside the answer. With $b=2^q$ we have $\rho_z\preceq b I_b\otimes\omega$. Indeed pinching in an answer basis dominates $\rho_z/b$ by Cauchy--Schwarz, and each diagonal block is bounded by their sum $\omega$. The No operation for $i$ followed by decoding the sign gives a Hermitian contraction $D_i$. Put $D_z=\sum_i z_i D_i$. For independent uniform signs,
\[
 (1-4\epsilon)M \le \E_z \Tr(\rho_z D_z).
\]
The required matrix moment estimate follows by expanding the even power. Only words with every index paired survive. Each word has operator norm at most one, and counting pairings gives at most $(2k-1)!! M^k$ words, allowing overcounting. Jensen's inequality for the spectral measure, followed by the state domination, gives for every positive integer $k$
\[
 \big((1-4\epsilon)M\big)^{2k}
 \le \E_z \Tr(\rho_z D_z^{2k})
 \le b^2 (2kM)^k.
\]
Taking $k=\max(1,q)$ yields $k\ge (1-4\epsilon)^2 M/8$. This moment form of hypercontractivity is independent of the size of the referee's memory.
\end{proof}

\begin{proposition}[Midpoint reversal]
\label{prop:midpoint-rev}
A direct Kitaev--Watrous midpoint test~\cite{KitaevWatrous2000} that delegates the reverse move of a competing player to that player can reduce value one to $1-\beta+\beta/d$ when the backward branch has probability $\beta$.
\end{proposition}

\begin{proof}
Initialize a private $d$-level register $R$ to zero. On receiving $M$ from No, add $M$ into $R$ modulo $d$ in the computational basis, return $M$ to No, and take the midpoint. The remaining verifier accepts unconditionally. In the proposed test Yes supplies the midpoint register $R$. On reversal No returns a register $M$. The referee undoes the addition and tests $R=0$. The accepting projector before subtraction is
\[
 \sum_{i=0}^{d-1} \ket{i}\bra{i}_R \otimes \ket{i}\bra{i}_M.
\]
No can send the maximally mixed state independently and force probability $1/d$. Yes can guarantee the same by supplying the maximally mixed state independently, since No receives no information about $R$. The forward branch always accepts. This example concerns the specified reversal rule, in which a minimizing player controls a consistency check.
\end{proof}

\section*{Acknowledgments}
The research problems, objectives, and overall strategy were formulated and directed by the human authors. During the preparation of this manuscript, AI reasoning and coding models (Google Gemini and OpenAI Codex) were used to assist with proof exploration, LaTeX drafting, multi-instance mathematical verification, and deterministic verification scripts. The problem formulation, main theorem statements and hypotheses, proof architecture, literature comparison, and computational verification outputs were reviewed by the authors.

\end{document}